\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.25in]{geometry}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}

\usepackage[dvipsnames,svgnames,x11names]{xcolor}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,decorations.pathreplacing,patterns,positioning,shapes,fit,intersections}

\colorlet{bindA}{red!70!black}       % primary curve
\colorlet{bindB}{blue!70!black}      % secondary curve
\colorlet{fillA}{red!15}             % primary region fill
\colorlet{fillB}{blue!15}            % secondary region fill
\colorlet{fillC}{orange!20}          % intersection/special fill
\colorlet{hlcol}{cyan!70!blue}       % highlight overlay line
\colorlet{hatchcol}{blue!50}         % hatching pattern color

\usepackage{amsmath,amssymb}
\usepackage{mathrsfs}
\usepackage{stmaryrd}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{float}
\usepackage{xspace}
\usepackage{calc}
\usepackage[colorlinks=true,linkcolor=RoyalBlue,citecolor=Maroon,urlcolor=Maroon]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\counterwithin{figure}{section}
\counterwithin{table}{section}
\counterwithin{equation}{section}

\newenvironment{itemize*}
  {\begin{itemize}[topsep=-\parskip+\jot,itemsep=-\parskip-\jot]}
  {\end{itemize}}
\newenvironment{enumerate*}
  {\begin{enumerate}[label=(\alph*),topsep=-\parskip+\jot,itemsep=-\parskip-\jot]}
  {\end{enumerate}}
\newenvironment{enumerate**}
  {\begin{enumerate}[label=(\roman*),topsep=-\parskip+\jot,itemsep=-\parskip-\jot]}
  {\end{enumerate}}
\newenvironment{enumerate***}
  {\begin{enumerate}[label=(\alph*'),topsep=-\parskip+\jot,itemsep=-\parskip-\jot]}
  {\end{enumerate}}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\br}[1]{\left\{#1\right\}}

\newcommand{\rms}[1]{\mathcal{M}^{k}}

\newcommand{\dist}{\mathbf{dist}}

\newcommand{\eps}{\varepsilon}

\newcommand{\abs}[1]{\left| #1 \right|}

\newcommand{\llrr}[1]{\llbracket #1 \rrbracket}

\newcommand{\spt}{\mathbf{spt}}

\DeclareMathOperator{\Per}{Per}
\newcommand{\mass}{\mathbf{M}}

\begin{document}

\title[Free boundary min-max in complete Riemannian manifolds]{Free Boundary Min-Max Theory in\\ Complete Riemannian Manifolds}

\author{Xinze Li}
\address{Department of Mathematics, University of Toronto, Toronto, ON, Canada}
\email{lixinze@math.utoronto.ca}


\begin{abstract}
Let $M^{n+1}$ be a connected, complete, noncompact Riemannian manifold with smooth nonempty boundary, $2\leq n\leq6$. For every good set $U$ with $\overline U\cap\partial M\ne\varnothing$, we construct a complete free boundary minimal hypersurface meeting $\overline U$ with area at most $W_\partial(U)+\mathbf M(\partial_I U)$, the relative width of $U$ plus the area of its interior face. We combine the good-set method of Chambers and Liokumovich with a local change of metric on compact exhaustion domains. In particular, every such manifold of sublinear volume growth contains a complete free boundary minimal hypersurface of finite area.
\end{abstract}

\maketitle

\section{Introduction}
\label{ch:intro}

Almgren--Pitts min-max theory~\cite{Alm65}\cite[Theorems~7.2 and~7.13]{Pit81}, together with the regularity theorem of Schoen--Simon~\cite[\S6, Theorems~2--3]{SS81}, gives a smooth closed embedded minimal hypersurface in every closed Riemannian manifold of dimension three through seven (see also De Lellis--Tasnady~\cite[Theorem~0.1]{DLT13}). Applications include the Willmore conjecture~\cite[Theorem~A]{MN14}, the existence of infinitely many closed minimal hypersurfaces~\cite[Corollary~1.5]{MN17}\cite[Theorem~1]{Song18}, and the Weyl law for the volume spectrum~\cite[Theorem~1.1]{LMN18}.

On a compact manifold with smooth boundary, Li--Zhou~\cite[Theorem~1.1]{LZ17} obtain an almost properly embedded minimal hypersurface that meets the ambient boundary orthogonally along its own boundary. A mod-two formulation is given by Guang--Li--Wang--Zhou~\cite[Proposition~7.3]{GLWZ20}. On a complete noncompact manifold without boundary, Chambers--Liokumovich~\cite[Theorem~1.1 and Corollary~1.3]{CL20} use a bounded domain of small boundary area relative to its sweepout width to produce a finite-area minimal hypersurface. Such domains exist under sublinear volume growth, in particular when the manifold has finite volume.

We extend this good-set argument to manifolds with boundary. Let $U$ be a bounded, connected, relatively open set with smooth boundary. Its interior face is $\partial_I U=\partial U\cap\operatorname{int}(M)$, where $\partial U$ is the topological boundary in $M$. We write $\partial_F U=\overline U\cap\partial M$ for its closed wall face (Figure~\ref{fig:good-set-intro}). This face agrees with the trace-one set up to its $\mathcal H^n$-null edge. Cutting a sweepout along $U$ adds area only on $\partial_I U$. The relative width $W_\partial(U)$ measures the largest slice area inside $U$, minimized over nested sweepouts in general position. We call $U$ a \emph{good set} when $10\,\mathbf M(\partial_I U)\leq W_\partial(U)$.

\begin{samepage}
\begin{theorem}\label{thm:main}
Let $(M^{n+1},g)$ be connected, complete and noncompact, with smooth nonempty boundary and $2\le n\le6$. Let $U$ be a good set with $\overline U\cap\partial M\ne\varnothing$. There exists a complete, connected, smooth, almost properly embedded minimal hypersurface $(\Sigma,\partial\Sigma)\subset(M,\partial M)$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Sigma$ meets $\partial M$ orthogonally along its possibly empty boundary;
\item $\mathcal H^n_g(\Sigma)\le W_\partial(U)+\mathbf M_g(\partial_I U)$;
\item $\Sigma\cap\overline U\ne\varnothing$.
\end{enumerate}
\end{theorem}
\end{samepage}

In particular every such manifold of sublinear volume growth, including every one of finite volume, contains a complete finite-area free boundary minimal hypersurface (Corollary~\ref{cor:sublinear-existence}). The conclusion allows interior tangencies to the physical boundary in the sense of Definition~\ref{def:almost-proper}.

Proposition~\ref{prop:non-escape} gives a slice in every good sweepout whose total area is at least the good width of $U$ and whose area in $\overline U$ is bounded below by a positive constant. On compact exhaustion models this estimate forces the width of a fixed one-parameter homotopy class to increase when we enlarge the metric near $\overline U$. Appendix~\ref{app:realization} realizes this width with the prescribed endpoint fillings, using relative cycles modulo two. If all realizing components missed the perturbation, the widths on a dense set of parameters would belong to a single closed countable set of areas for the original metric. Continuity would force the width to be constant. We thus obtain an intersecting component with uniform area and index bounds. As that region shrinks to $\overline U$ and the domains exhaust $M$, compactness gives a limiting hypersurface and boundary monotonicity preserves the intersection in (iii).

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[scale=0.8]
  %% (b) 3D symmetric bottle — dM transverse to neck
  \begin{scope}[xshift=3.5cm]
    % Fill body only (no tube fill above ∂_I U)
    \shade[left color=fillB!60, right color=fillB!15]
      (-1.5,0)
      .. controls (-1.5,0.3) and (-2,0.7) .. (-2,1.5)
      .. controls (-2,2.8) and (-0.5,3.2) .. (-0.5,3.5)
      arc (180:360:0.5 and 0.13)
      .. controls (0.5,3.2) and (2,2.8) .. (2,1.5)
      .. controls (2,0.7) and (1.5,0.3) .. (1.5,0)
      arc (0:-180:1.5 and 0.4);

    % Left profile
    \draw[thick] (-1.5,0)
      .. controls (-1.5,0.3) and (-2,0.7) .. (-2,1.5)
      .. controls (-2,2.8) and (-0.5,3.2) .. (-0.5,3.5)
      -- (-0.3,5.5);
    % Right profile
    \draw[thick] (1.5,0)
      .. controls (1.5,0.3) and (2,0.7) .. (2,1.5)
      .. controls (2,2.8) and (0.5,3.2) .. (0.5,3.5)
      -- (0.3,5.5);

    % Base ellipse — front half (solid, ∂M)
    \draw[very thick] (1.5,0) arc (0:-180:1.5 and 0.4);
    % Base ellipse — back half (dashed, light blue = ∂_F U)
    \draw[thick, dashed, bindB!40] (1.5,0) arc (0:180:1.5 and 0.4);
    \node[below] at (0,-0.55) {$\textcolor{bindB!40}{\partial_F U}\subset\partial M$};

    % Neck ellipse (∂_I U) — front half
    \draw[thick, bindB] (0.5,3.5) arc (0:-180:0.5 and 0.13);
    % Neck ellipse — back half (dashed)
    \draw[thick, bindB, dashed] (0.5,3.5) arc (0:180:0.5 and 0.13);
    \node[bindB, right] at (0.65,3.5) {$\partial_I U$};

    % Label U
    \node[bindB] at (0,1.3) {\large $U$};

    % Dots for noncompactness
    \node at (-0.3,5.8) {$\vdots$};
    \node at (0.3,5.8) {$\vdots$};
    \node[above, font=\small] at (0,6.0) {$\to \infty$};

    % Narrow neck annotation
    \draw[<-, >=stealth, thin] (0.5,3.9) -- (1.8,4.5)
      node[right, font=\small] {narrow neck};

    % Closed minimal hypersurface (red ellipse at widest point)
    \draw[thick, bindA] (2,1.5) arc (0:-180:2 and 0.5);
    \draw[thick, bindA, dashed] (2,1.5) arc (0:180:2 and 0.5);
    \node[bindA, right, font=\small] at (2.1,1.5) {$\Sigma$};

    % ∂_F U overlay on front arc (topmost layer, light blue)
    \draw[very thick, bindB!40] (1.5,0) arc (0:-180:1.5 and 0.4);

    % Subcaption
    \node[below, font=\small] at (0,-1.3) {(b)};
  \end{scope}

  %% (a) 3D half-bottle — dM = cut face, parallel to neck
  \begin{scope}[xshift=-3.5cm]
    % Fill body (full cross-section: right profile → neck back arc → back cut face)
    \shade[left color=fillB!60, right color=fillB!15]
      (0,-0.65)
      .. controls (1.5,-0.65) and (2,0.3) .. (2,1.5)
      .. controls (2,2.8) and (0.5,3.2) .. (0.5,3.5)
      arc (0:100:0.5 and 0.13)
      .. controls (-0.087,3.0) and (-0.35,2.2) .. (-0.35,1.523)
      arc (-180:-90:0.35 and 2.173) -- cycle;

    % Right profile (outer surface, from bottom vertex up)
    \draw[thick] (0,-0.65)
      .. controls (1.5,-0.65) and (2,0.3) .. (2,1.5)
      .. controls (2,2.8) and (0.5,3.2) .. (0.5,3.5)
      -- (0.35,5.5);

    % Tube of cut face — front line (from front edge top to infinity)
    \draw[thick] (0.087,3.372) -- (0.06,5.5);
    % Tube of cut face — back line (from back edge top to infinity)
    \draw[thick] (-0.087,3.628) -- (-0.06,5.5);

    % Cut face — front side: bottom arc + top bezier
    \draw[thick] (0,-0.65) arc (-90:0:0.35 and 2.043)
      .. controls (0.35,2.5) and (0.087,3.1) .. (0.087,3.372);

    % Cut face — back side: bottom arc + top bezier
    \draw[thick] (0,-0.65) arc (-90:-180:0.35 and 2.173)
      .. controls (-0.35,2.2) and (-0.087,3.0) .. (-0.087,3.628);

    % Neck (∂_I U) — front arc (solid, slightly shortened)
    \draw[thick, bindB] (0.087,3.372) arc (-80:0:0.5 and 0.13);
    % Neck — back arc (dashed, slightly extended)
    \draw[thick, bindB, dashed] (0.5,3.5) arc (0:100:0.5 and 0.13);
    \node[bindB, right] at (0.65,3.5) {$\partial_I U$};

    % Label U
    \node[bindB] at (1.2,2.3) {\large $U$};

    % Labels for ∂M and ∂_F U
    \node[left, font=\small] at (-0.15,4.8) {$\partial M$};
    \node[bindB!40, below left, font=\small] at (-0.3,-0.65) {$\partial_F U$};

    % Dots for noncompactness (one above each vertical line)
    \node at (-0.06,5.8) {$\vdots$};
    \node at (0.06,5.8) {$\vdots$};
    \node at (0.35,5.8) {$\vdots$};
    \node[above, font=\small] at (0.15,6.0) {$\to \infty$};

    % Narrow neck annotation
    \draw[<-, >=stealth, thin] (-0.5,3.9) -- (-1.8,4.5)
      node[left, font=\small] {narrow neck};

    % Free boundary minimal hypersurface (red ellipse, same size as figure (b))
    % Front solid arc: stop at cut face front surface (θ=-80°, x≈0.35)
    \draw[thick, bindA] (2,1.5) arc (0:-80:2 and 0.5);
    % Back dashed arc: stop at cut face back surface (θ=100°, x≈-0.35)
    \draw[thick, bindA, dashed] (2,1.5) arc (0:100:2 and 0.5);
    \node[bindA, right, font=\small] at (2.1,1.5) {$\Sigma$};

    % ∂_F U overlay on front cut face (topmost layer, light blue)
    \draw[very thick, bindB!40] (0,-0.65) arc (-90:0:0.35 and 2.043)
      .. controls (0.35,2.5) and (0.087,3.1) .. (0.087,3.372);
    % ∂_F U overlay on back cut face (topmost layer, light blue)
    \draw[very thick, bindB!40] (0,-0.65) arc (-90:-180:0.35 and 2.173)
      .. controls (-0.35,2.2) and (-0.087,3.0) .. (-0.087,3.628);

    % Intersection dots with ∂_F U (topmost layer)
    \fill[bindA] ({2*cos(-80)},{1.5+0.5*sin(-80)}) circle (2.5pt);
    \fill[bindA] ({2*cos(100)},{1.5+0.5*sin(100)}) circle (2.5pt);
    % ∂Σ label with arrows to both dots
    \node[bindA, left, font=\small] (dSigma) at (-1.2,1.5) {$\partial\Sigma$};
    \draw[->, >=stealth, bindA, thin, shorten >=4pt] (dSigma) -- ({2*cos(-80)},{1.5+0.5*sin(-80)});
    \draw[->, >=stealth, bindA, thin, shorten >=4pt] (dSigma) -- ({2*cos(100)},{1.5+0.5*sin(100)});

    % Subcaption
    \node[below, font=\small] at (0.5,-1.0) {(a)};
  \end{scope}
\end{tikzpicture}
\caption{Two model geometries for a good set $U$. Blue marks the interior face at the neck and light blue marks the trace of $U$ on the physical boundary. In (a) the illustrated surface meets the wall orthogonally along its boundary. In (b) the illustrated surface is closed and lies in the interior.}
\label{fig:good-set-intro}
\end{figure}

Chambers--Liokumovich prove a quantitative neighborhood estimate in the boundaryless setting \cite[Theorem~8.2]{CL20}. Stryker obtains intersection with the compact span of a prescribed family and an index bound in that setting \cite[Theorems~1.1 and~4.1]{Stryker23}. His area estimate uses the width of that family on its span. Here cutting a sweepout along $U$ creates an interior face of area at most $\mathbf M_g(\partial_IU)$, and the trace on $\partial M$ has zero relative perimeter. This accounts for the upper bound in (ii), which for a good set is at most $11W_\partial(U)/10$.

Sections~\ref{ch:morse-foliation}--\ref{ch:nested-sweepout} establish the interpolation and nested replacement estimates for relative perimeters. Section~\ref{ch:no-escape-to-infinity} uses them to localize a slice of each good sweepout. Section~\ref{ch:convergence-of-min-max} proves Theorem~\ref{thm:main} by applying compact min-max theory on smooth doubles of an exhaustion.

\subsection*{Acknowledgments}
I am grateful to my advisor Yevgeny Liokumovich for introducing me to this problem and for helpful discussions.

\section{Preliminaries}\label{ch:preliminaries}

Let $(M^{n+1}, g)$ be a smooth, connected, complete Riemannian manifold with nonempty smooth boundary $\partial M$. We assume $2\le n\le6$ throughout. The main theorem concerns noncompact $M$. The sweepout arguments through Section~\ref{ch:no-escape-to-infinity} also apply on a compact ambient manifold for a nonempty proper smooth domain $U$. We fix once and for all a smooth $(n+1)$-dimensional Riemannian manifold $(M_{\mathrm{ext}},g_{\mathrm{ext}})$ without boundary which contains $M$ as a closed subset and satisfies $g_{\mathrm{ext}}|_M=g$ (for instance, $M$ with an open collar attached along $\partial M$). We write $\nu_{\partial M}$ for the inward unit normal to $\partial M$. For details on Fermi coordinates near $\partial M$, see \cite[Appendix~A, Definition~A.1 and Lemma~A.2]{LZ17}.

We denote by $\mathcal{H}^k$ the $k$-dimensional Hausdorff measure and by $\mathbf{M}(T)$ the mass of a current $T$. We assume that $M_{\mathrm{ext}}$, and hence $M$, is isometrically embedded in some $\mathbb{R}^L$. For first variations, $\mathfrak X_c(M)$ denotes smooth sections of $TM$ with compact support in $M$. They admit smooth extensions to an ambient neighborhood on which the tangential divergence may equivalently be computed.
The subspace of vector fields additionally tangent to the boundary is
\[
\mathfrak{X}_{\mathrm{tan}}(M) := \{X \in \mathfrak{X}_c(M) : X(p) \in T_p(\partial M) \text{ for all } p \in \partial M\}.
\]

\begin{remark}[Role of the isometric embedding]\label{rem:isometric-embedding}
The embedding furnished by Nash's theorem~\cite{Nash56} lets us use the Euclidean notation for currents of Simon~\cite[\S26--27]{Sim84} and Li--Zhou~\cite[\S3]{LZ17}. We take supports and closures of currents intrinsically in $M_{\mathrm{ext}}$, including for unbounded sets of finite volume.
\end{remark}

We use $A \Subset B$ to denote that $\overline{A}$ is compact and contained in $B$, and we write $N_\varepsilon(A) := \{x \in M : \dist(x, A) < \varepsilon\}$ for the open $\varepsilon$-neighborhood of a subset $A \subset M$; $B_r(x)\subset M$ denotes the open metric ball of $(M,g)$.

\medskip
\noindent\textbf{Conventions on sets and boundaries.}
Subsets of $M$ are also regarded as subsets of $M_{\mathrm{ext}}$. A measurable set $\Omega\subset M$ of finite volume is a \emph{Caccioppoli set} if it has finite perimeter in $M_{\mathrm{ext}}$, and $\partial^*\Omega$ denotes its reduced boundary in $M_{\mathrm{ext}}$. On $\partial M$, its reduced boundary agrees $\mathcal H^n$-almost everywhere with the set where $\mathbf1_\Omega$ has interior trace one. ``Open'' always means relatively open in $M$. For an open set $\Omega\subset M$ we write
\[
\partial\Omega:=\overline\Omega\setminus\Omega
\]
for its topological boundary relative to $M$; in particular $\Omega\cap\partial M$ is \emph{not} part of $\partial\Omega$. A bounded open set $\Omega$ has \emph{smooth boundary} if $\partial\Omega$ is a smooth, compact, embedded hypersurface with boundary $\partial(\partial\Omega)=\partial\Omega\cap\partial M$ which meets $\partial M$ transversally, with $\Omega$ locally on one side of its relative boundary (the empty set and sets with $\partial\Omega\cap\partial M=\varnothing$ are allowed). It has \emph{piecewise smooth boundary} if $\partial\Omega$ is a finite union of compact smooth hypersurfaces with boundary, meeting each other and $\partial M$ transversally along their boundaries (corners), with $\Omega$ occupying exactly one local side of each open face.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Currents and Varifolds}\label{sec:currents-varifolds}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

For relative cycles with coefficients in $\mathbb Z_2$ we use Guang--Li--Wang--Zhou~\cite[\S3.1, Proposition~3.2]{GLWZ20}. We write $\mathcal{R}_k(M;\mathbb{Z}_2)$ for the space of rectifiable mod~$2$ chains of finite mass supported in $M$, with mass norm $\mathbf{M}$ and flat topology.

\begin{remark}[Coefficient group]\label{rmk:Z2}
We use mod~$2$ chains, so a set and its boundary determine currents independently of ambient orientability. The compact realization for these coefficients and prescribed endpoint fillings is proved in Appendix~\ref{app:realization}.
\end{remark}

\begin{definition}[Relative cycles and equivalence classes]\label{def:relative-cycle}
For subsets $A \supset B$ of $M$, the space of \emph{relative cycles} is
\[
\mathcal{Z}_n(A, B;\mathbb{Z}_2) := \{T \in \mathcal{R}_n(M;\mathbb{Z}_2) : \operatorname{spt}(T) \subset A, \ \operatorname{spt}(\partial T) \subset B\},
\]
equipped with the flat topology. The \emph{space of equivalence classes of relative cycles} is the quotient
\[
\mathbf{Z}_n(A, B;\mathbb{Z}_2) := \mathcal{Z}_n(A, B;\mathbb{Z}_2) / \mathcal{Z}_n(B, B;\mathbb{Z}_2).
\]
Two cycles $T_1, T_2 \in \mathcal{Z}_n(A, B;\mathbb{Z}_2)$ represent the same class $\tau \in \mathbf{Z}_n(A, B;\mathbb{Z}_2)$ if and only if $T_1 - T_2 \in \mathcal{Z}_n(B, B;\mathbb{Z}_2)$, i.e., $T_1 - T_2$ is supported in $B$.
\end{definition}

\begin{proposition}[Caccioppoli sets and mod~$2$ cycles]\label{prop:cacc-cycle}
Let $\Omega \subset M$ be a measurable subset of finite volume. Then $\Omega$ is a Caccioppoli set (i.e.\ the total variation $\abs{\mu_\Omega}(M_{\mathrm{ext}})$ of the distributional derivative of $\mathbf{1}_\Omega$ on $M_{\mathrm{ext}}$ is finite) if and only if the integration current $\llrr{\Omega} \in \mathcal{R}_{n + 1}(M; \Z_2)$ satisfies $\mass{(\partial\llrr{\Omega})} < \infty$. In this case,
\begin{equation*}
    \partial\llrr{\Omega} \in \mathcal{Z}_n(M, \partial M;\Z_2)
\end{equation*}
is a mod~$2$ relative cycle with
\begin{equation*}
    \abs{\mu_\Omega}(M_{\mathrm{ext}}) = \mass{(\partial\llrr{\Omega})}.
\end{equation*}
The current $\partial\llrr{\Omega}$ is supported on the reduced boundary: $\partial^*\Omega \subset \operatorname{spt}(\partial\llrr{\Omega})\subset\overline{\partial^*\Omega}$, and the varifold $\abs{\partial^*\Omega}$ induced by the reduced boundary agrees with the varifold $\abs{\partial\llrr{\Omega}}$ induced by the mod~$2$ current. Moreover, $\Omega$ and its complement have the same reduced boundary in the interior of $M$: $\partial^*\Omega\cap\operatorname{int}(M)=\partial^*(M\setminus\Omega)\cap\operatorname{int}(M)$.
\end{proposition}
\begin{proof}
In an oriented coordinate chart the multiplicity-one top-dimensional mod~$2$ chain of $\Omega$ is represented by its characteristic function. On overlaps a change of orientation has no effect modulo~$2$. The finite-perimeter characterization of top-dimensional sets identifies finite boundary mass with bounded variation of this function. For example, in a Euclidean chart the converse follows by slicing in each coordinate direction: the number of jumps of the one-dimensional characteristic functions is bounded in integral by the mass of the corresponding slices of the boundary chain. The BV slicing characterization then gives locally finite perimeter. The forward implication and the mass identity follow from the structure theorem below, which gives multiplicity one almost everywhere and hence the same mass after reduction modulo~$2$. These local identities give the assertion globally by exhaustion.

The chain complex axiom gives $\partial(\partial\llrr{\Omega}) = \partial^2\llrr{\Omega} = 0$, so $\operatorname{spt}(\partial(\partial\llrr{\Omega})) = \varnothing \subset \partial M$ and $\partial\llrr{\Omega} \in \mathcal{Z}_n(M, \partial M; \Z_2)$.

By De~Giorgi's structure theorem (Maggi~\cite[Theorem~15.9]{Mag12}, applied in coordinate charts of $M_{\mathrm{ext}}$), the Gauss--Green measure satisfies $\abs{\mu_\Omega} = \mathcal{H}^n \llcorner \partial^*\Omega$, and the density $\Theta^n(\partial^*\Omega, x) = 1$ for every $x \in \partial^*\Omega$ (Maggi~\cite[Corollary~15.8]{Mag12}). Therefore
\[
\mass{(\partial\llrr{\Omega})} = \abs{\mu_\Omega}(M_{\mathrm{ext}}) = \mathcal{H}^n(\partial^*\Omega),
\]
and $\partial^*\Omega \subset \operatorname{spt}(\partial\llrr{\Omega}) \subset \overline{\partial^*\Omega}$. Note that the current $\partial\llrr{\Omega}$ is defined by first forming the integration current and then applying $\partial$, requiring no a priori knowledge of the reduced boundary. One could alternatively define an $n$-current $\llrr{\partial^*\Omega}$ by integrating directly over $\partial^*\Omega$; De~Giorgi's structure theorem identifies the two: $\partial\llrr{\Omega} = \llrr{\partial^*\Omega}$. Throughout this paper we write $\llbracket\partial\Omega\rrbracket := \partial\llrr{\Omega}$, with the understanding that $\partial\Omega$ refers to the reduced boundary $\partial^*\Omega$ in the context of currents.

Since $\partial\llrr{\Omega}$ is carried by $\partial^*\Omega$ with multiplicity one, the associated varifold $\abs{\partial\llrr{\Omega}}$ acts on $f \in C_c(\mathrm{Gr}_n(M))$ by
\[
\abs{\partial\llrr{\Omega}}(f) = \int_{\partial^*\Omega} f(x, T_x(\partial^*\Omega)) \, d\mathcal{H}^n(x) = \abs{\partial^*\Omega}(f),
\]
where $\mathrm{Gr}_n(M)$ is the Grassmannian bundle of (unoriented) $n$-planes over $M$ and $T_x(\partial^*\Omega)$ is the approximate tangent plane, which exists $\mathcal{H}^n$-a.e.\ by rectifiability.

Finally, $\mathbf{1}_{M\setminus\Omega}=1-\mathbf{1}_\Omega$ on $\operatorname{int}(M)$, so the distributional derivatives of the two indicator functions agree up to sign there, and the two sets have the same reduced boundary in $\operatorname{int}(M)$.
\end{proof}

We use the mass of a relative class when measuring the boundary of a filling.

\begin{definition}[Canonical representative]\label{def:canonical-rep}
For $\tau \in \mathbf{Z}_n(M, \partial M;\mathbb{Z}_2)$, there exists a unique representative $T \in \tau$ satisfying $T \llcorner \partial M = 0$. For any representative $S$ it is $S\llcorner\operatorname{int}(M)$: the difference is carried by the wall, and the difference of two representatives vanishing there must be zero. See Li--Zhou~\cite[Definition~3.2]{LZ17} for the integral convention and Guang--Li--Wang--Zhou~\cite[\S3.1]{GLWZ20} for the mod-two convention. This $T$ is called the \emph{canonical representative} of $\tau$. When no confusion arises, we identify $\tau$ with its canonical representative.
\end{definition}

\begin{definition}[Mass of an equivalence class]\label{def:mass-equivalence-class}
For $\tau \in \mathbf{Z}_n(M, \partial M;\mathbb{Z}_2)$, the \emph{mass} of $\tau$ is defined as $\mathbf{M}(\tau) := \mathbf{M}(T)$, where $T$ is the canonical representative of $\tau$. Every $S\in\tau$ is the sum of $T$ and its wall restriction, whose mass measures are mutually singular. Thus $\mathbf M(\tau)=\inf_{S\in\tau}\mathbf M(S)$, as in Li--Zhou~\cite[Lemma~3.3]{LZ17} and Guang--Li--Wang--Zhou~\cite[\S3.1]{GLWZ20}.
\end{definition}

Given a Caccioppoli set $\Omega$, we refer to the $(n{+}1)$-current $\llrr{\Omega}$ as the \emph{filling} of the relative cycle $\partial\llrr{\Omega}$. For $\tau \in \mathbf{Z}_n(M, \partial M;\mathbb{Z}_2)$ with canonical representative $T$, the mass restricted to an open set $A$ is $\|\tau\|(A) := \mathbf{M}(T \llcorner A)$.

\begin{definition}[Interior boundary and free boundary part]\label{def:boundary-decomposition}
For a measurable set $\Omega \subset M$ with $\mass{(\partial\llrr{\Omega})} < \infty$, the boundary current decomposes as
\[
\partial \llrr{\Omega} = \partial_I \Omega + \partial_F \Omega,
\]
where:
\begin{itemize}
    \item $\partial_I \Omega := \partial \llrr{\Omega} \llcorner \operatorname{int}(M)$ is the \emph{interior boundary}, carried by $\partial^*\Omega\cap\operatorname{int}(M)$ (its support may meet $\partial M$);
    \item $\partial_F \Omega := \partial \llrr{\Omega} \llcorner \partial M$ is the \emph{free boundary part}, supported on $\overline{\partial^*\Omega} \cap \partial M$.
\end{itemize}
\end{definition}

By a slight abuse of notation, when $\Omega$ is an open set with piecewise smooth boundary we use the same symbols for the underlying sets: $\partial_I \Omega=\partial\Omega\cap\operatorname{int}(M)$ also denotes the part of the boundary of $\Omega$ lying in $\operatorname{int}(M)$, and $\partial_F \Omega = \overline{\Omega} \cap \partial M$ the part lying on $\partial M$, as in the Introduction. With this convention
\[
\mathcal{H}^n(\partial\Omega)=\mathcal{H}^n(\partial_I \Omega) = \mathbf{M}(\partial_I \Omega),
\]
because $\partial\Omega\cap\partial M$ is $\mathcal{H}^n$-null.

\begin{definition}[Relative perimeter]\label{def:relative-perimeter}
For a measurable set $\Omega \subset M$ with $\mass{(\partial\llrr{\Omega})} < \infty$, the \emph{(relative) perimeter} of $\Omega$ is
\[
\Per(\Omega) := \mass{(\partial_I \Omega)} = \mass{\bigl(\partial\llrr{\Omega} \llcorner \operatorname{int}(M)\bigr)},
\qquad
\Per(\Omega, A) := \mass{(\partial_I \Omega \llcorner A)} \quad \text{for open } A \subset M.
\]
Equivalently, $\Per(\Omega)$ is the mass (Definition~\ref{def:mass-equivalence-class}) of the equivalence class of $\partial\llrr{\Omega}$ in $\mathbf{Z}_n(M, \partial M; \Z_2)$: indeed, $\partial_I \Omega$ satisfies $\partial_I \Omega \llcorner \partial M = 0$ and differs from $\partial\llrr{\Omega}$ by $\partial_F \Omega \in \mathcal{Z}_n(\partial M, \partial M; \Z_2)$, so it is precisely the canonical representative (Definition~\ref{def:canonical-rep}) of that class.
\end{definition}

\begin{remark}[Free boundaries are cost-free]\label{rem:free-boundary-cost}
Passing to the relative class discards the trace on $\partial M$ by Definition~\ref{def:canonical-rep}. For bounded $\Omega$, this trace has mass at most $\mathcal H^n(\partial M\cap\overline\Omega)<\infty$, so finite relative perimeter is equivalent to finite perimeter for the extension by zero to $M_{\mathrm{ext}}$. Throughout, $\Per(E)$ denotes relative perimeter, and $\Per_b(E)$ specifies the metric $b$ when it varies. We use lower semicontinuity under $L^1$ convergence and the inequality
\[
 \Per(E\cap F,A)+\Per(E\cup F,A)\leq\Per(E,A)+\Per(F,A)
\]
for open $A$ \cite[Proposition~12.15 and Lemma~12.22]{Mag12}.
\end{remark}

When cutting a filling by coordinate balls, we use coarea to choose radii for which the new faces have small area.

\begin{lemma}[Coarea inequality]\label{lem:coarea}
Let $\Omega \subset M$ be a bounded measurable set and $f\colon M \to \mathbb{R}$ a Lipschitz function. Then for almost every $t \in \mathbb{R}$, the level set $f^{-1}(t) \cap \Omega$ has finite $\mathcal{H}^n$-measure, and
\[
\int_{\mathbb{R}} \mathcal{H}^n(f^{-1}(t) \cap \Omega)\, dt \leq \int_\Omega |\nabla f|\, d\mathcal{H}^{n+1}.
\]
\end{lemma}

The relative isoperimetric inequality below counts only perimeter in the open interior of the ambient manifold. It will be used in Section~\ref{ch:no-escape-to-infinity}.

\begin{lemma}[Relative isoperimetric inequality]\label{lem:relative-isoperimetric}
Let $U \subset M$ be a bounded, connected, nonempty open set with smooth boundary. Then there exists $c(U) > 0$ such that for every set of finite perimeter $\Omega \subset M$,
\begin{equation}\label{eq:rel-isoperimetric}
\min\bigl\{\mathcal{H}^{n+1}(\Omega \cap U),\ \mathcal{H}^{n+1}(U \setminus \Omega)\bigr\}^{\frac{n}{n+1}}
\;\leq\; c(U)\, \mass{\bigl(\partial_I \Omega \llcorner U\bigr)}.
\end{equation}
\end{lemma}

\begin{proof}
Cover $U\cap\operatorname{int}(M)$ by finitely many connected coordinate patches $U_i$, each bi-Lipschitz to an open Euclidean ball. Such a cover is obtained by taking interior balls and boundary charts of $\overline U$: a smooth face gives a half-ball, and its transverse intersection with the physical boundary gives a quarter-ball. Their interiors are bi-Lipschitz to balls. The connected interior has a connected overlap graph. Indeed paths in $U$ can be moved off the physical wall in local collars. Maggi's Euclidean ball inequality~\cite[Proposition~12.37]{Mag12}, transported by the charts, gives
\[
 \min\{|U_i\cap\Omega|,|U_i\setminus\Omega|\}^{n/(n+1)}
       \le C_i\,\Per(\Omega,U_i).
\]
All patches here are open in the interior, so this estimate charges neither a wall face nor a chart face.

Choose $\delta>0$ less than half the volume of every nonempty overlap and every patch. If $\Per(\Omega,U)$ is sufficiently small, the minority phase in each patch has volume less than $\delta$. Adjacent patches then have the same majority phase, since their overlap cannot be covered by two minorities. Summing the minority volumes and using $(\sum_i v_i)^{n/(n+1)}\le\sum_i v_i^{n/(n+1)}$ gives~\eqref{eq:rel-isoperimetric}. For perimeters above this fixed threshold the bound follows by increasing $c(U)$, since the left side is at most $(|U|/2)^{n/(n+1)}$.
\end{proof}

A varifold records area and unoriented tangent planes and has a weak topology suited to limits of sweepout slices. Section~\ref{sec:pull-tight} tightens minimizing sequences, and Section~\ref{sec:compact-detection} uses compact realizations to obtain a smooth hypersurface. We use the conventions of Pitts~\cite{Pit81}, Simon~\cite{Sim84}, Colding--De Lellis~\cite{CL03}, and De Lellis--Tasnady~\cite{DLT13}.

\begin{definition}[Varifolds]\label{def:varifold}
Let $\mathrm{Gr}_n(M)$ denote the Grassmannian bundle of (unoriented) $n$-planes over $M$. An \emph{$n$-varifold} on $M$ is a Radon measure on $\mathrm{Gr}_n(M)$. The space of all $n$-varifolds is denoted $\mathcal{V}_n(M)$, equipped with the weak-$*$ topology.

For $V \in \mathcal{V}_n(M)$, the \emph{mass measure} $\|V\|$ is the pushforward of $V$ under the projection $\mathrm{Gr}_n(M) \to M$. The \emph{total mass} is $\|V\|(M)$, and the \emph{support} is $\operatorname{spt}\|V\|$. For an open set $A \subset M$, the \emph{restriction} $V \llcorner A$ is the varifold defined by $V \llcorner A(E) := V(E \cap \mathrm{Gr}_n(A))$.
\end{definition}

\begin{definition}[First variation]\label{def:first-variation}
The \emph{first variation} of $V \in \mathcal{V}_n(M)$ is the linear functional on smooth vector fields defined by
\[
\delta V(X) := \int_{\mathrm{Gr}_n(M)} \operatorname{div}_S X(x) \, dV(x, S),
\]
where $\operatorname{div}_S X(x) := \sum_{i=1}^n \langle \nabla_{e_i} X, e_i \rangle$ for any orthonormal basis $\{e_i\}$ of $S$.
\end{definition}

\begin{definition}[Stationarity]\label{def:stationary}
A varifold $V \in \mathcal{V}_n(M)$ is:
\begin{enumerate}[label=\textup{(\roman*)}]
    \item \emph{stationary in $\operatorname{int}(M)$} if $\delta V(X) = 0$ for all $X \in \mathfrak{X}_c(\operatorname{int}(M))$;
    \item \emph{stationary with free boundary} if $\delta V(X) = 0$ for all $X \in \mathfrak{X}_{\mathrm{tan}}(M)$.
\end{enumerate}
\end{definition}

On each sweepout the fillings have a common compact support. We use the following distance on the corresponding boundary varifolds.

\begin{definition}[Bounded Lipschitz distance on compact supports]\label{def:F-metric}
For $V,V'\in\mathcal V_n(M)$ set
\[
\mathbf{F}(V, V') := \sup\biggl\{\int f \, dV - \int f \, dV' : f \in C_c(\mathrm{Gr}_n(M)),\ |f| \leq 1,\ \operatorname{Lip}(f) \leq 1\biggr\}.
\]
This quantity can be infinite on $\mathcal V_n(M)$. On sets of varifolds of uniformly bounded mass supported in a fixed compact set, $\mathbf{F}$ metrizes the weak-$*$ topology \cite[2.1(19)]{Pit81}. For an open set $A \subset M$, the \emph{localized quantity} $\mathbf{F}_A(V, V')$ is defined by the same formula, with the supremum restricted to functions $f\in C_c(\mathrm{Gr}_n(A))$; it depends only on $V\llcorner A$ and $V'\llcorner A$, and $\mathbf{F}_A\leq\mathbf{F}$. For a set $\mathcal{K}\subset\mathcal{V}_n(M)$ we write $\mathbf{F}_A(V,\mathcal{K}):=\inf_{V'\in\mathcal{K}}\mathbf{F}_A(V,V')$. See \cite[Section~2]{LZ17}.
\end{definition}

Finally, we recall the class of hypersurfaces produced by the min-max theorem, introduced by Li--Zhou~\cite{LZ17}.

\begin{definition}[Almost properly embedded hypersurface {\cite{LZ17}}]\label{def:almost-proper}
Let $(\Sigma, \partial\Sigma)$ be a smooth $n$-dimensional manifold with (possibly empty) boundary, embedded in $M$ with $\partial\Sigma \subset \partial M$. We say $\Sigma$ is \emph{almost properly embedded} in $(M, \partial M)$, written $(\Sigma, \partial\Sigma) \subset (M, \partial M)$, if at every point $p \in (\Sigma \setminus \partial\Sigma) \cap \partial M$ the tangent plane of $\Sigma$ coincides with that of $\partial M$ and $\Sigma$ touches $\partial M$ from the interior of $M$. Such points are called \emph{false boundary points}. We call $\Sigma$ \emph{properly embedded} when its inclusion is proper (inverse images of compact sets are compact) and $\Sigma\cap\partial M=\partial\Sigma$. For compact $\Sigma$ the inclusion is automatically proper.
\end{definition}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Sweepouts, Width, and Good Sets}\label{sec:sweepouts}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

We describe the cut-and-paste operations by families of Caccioppoli sets, following Chambers--Liokumovich~\cite{CL20} and De Lellis--Tasnady~\cite{DLT13}. Their interior boundaries give relative cycles as in Proposition~\ref{prop:sweepout-cycle}. The same topology on fillings and their interior boundary varifolds is used in Appendix~\ref{app:realization}.

\begin{definition}[Sweepout]\label{def:sweepout}
Let $U \subset M$ be a bounded open set. A \emph{sweepout of $U$} (more precisely, of the pair $(U, \partial_F U)$) is a family $\{\Omega_t\}_{t \in [0,1]}$ of Caccioppoli sets, all contained in a fixed compact subset of $M$, satisfying:
\begin{enumerate}[label=\textup{(sw\arabic*)}]
    \item\label{sw:boundary} \textbf{Boundary condition}: $\Omega_0$ and $\Omega_1$ are open sets with smooth boundary (possibly empty), $\Omega_0 \cap U = \varnothing$ and $U \subset \Omega_1$;
    \item\label{sw:continuity} \textbf{Continuity}: the map $t \mapsto \mathbf{1}_{\Omega_t}$ is continuous in $L^1(M)$, and the map $t\mapsto|\partial_I\Omega_t|\in\mathcal{V}_n(M)$ is continuous with respect to the $\mathbf{F}$-metric.
\end{enumerate}
By Lemma~\ref{lem:sweepout-consequences} below, every sweepout also has the following two properties:
\begin{enumerate}[label=\textup{(sw\arabic*)},resume]
    \item\label{sw:finite-mass} \textbf{Continuity of mass}: $t\mapsto\Per(\Omega_t)$ is continuous; in particular $\max_{t \in [0,1]} \Per(\Omega_t) < \infty$;
    \item\label{sw:no-concentration} \textbf{No mass concentration}: for every $x \in M$,
    \[
    \lim_{r \to 0} \sup_{t \in [0,1]} \Per(\Omega_t, B_r(x)) = 0.
    \]
\end{enumerate}
The \emph{height} of the sweepout is $F(\{\Omega_t\}) := \max_{t \in [0,1]} \Per(\Omega_t)$.
\end{definition}

\begin{lemma}\label{lem:sweepout-consequences}
Let $\{\Omega_t\}_{t\in[0,1]}$ be a family of Caccioppoli sets contained in a fixed compact set $K\subset M$ and satisfying~\ref{sw:continuity}. Then~\ref{sw:finite-mass} and~\ref{sw:no-concentration} hold.
\end{lemma}
\begin{proof}
Write $V_t:=|\partial_I\Omega_t|$, so that $\|V_t\|=\mathcal{H}^n\llcorner(\partial^*\Omega_t\cap\operatorname{int}(M))$ and $\|V_t\|(M)=\Per(\Omega_t)$. Testing~\ref{sw:continuity} against a Lipschitz function $f\in C_c(\mathrm{Gr}_n(M))$ with $0\leq f\leq1$ which equals $1$ over $K$ shows that $t\mapsto\|V_t\|(M)$ is continuous, which is~\ref{sw:finite-mass}. Suppose~\ref{sw:no-concentration} fails at some $x$: there are $\eta>0$, $r_j\to0$ and $t_j\in[0,1]$ with $\|V_{t_j}\|(B_{r_j}(x))\geq\eta$. Passing to a subsequence, $t_j\to t$. Since mass is upper semicontinuous on compact sets under varifold convergence, $\|V_t\|(\overline{B_r(x)})\geq\limsup_j\|V_{t_j}\|(\overline{B_r(x)})\geq\eta$ for every $r>0$, hence $\|V_t\|(\{x\})\geq\eta$. This is impossible, because $\mathcal{H}^n\llcorner\partial^*\Omega_t$ has no atoms.
\end{proof}

\begin{definition}[Width]\label{def:width}
The \emph{width} of $U$ is
\[
W(U) := \inf\bigl\{ F(\{\Omega_t\}) : \{\Omega_t\} \text{ is a sweepout of } U \bigr\}.
\]
\end{definition}

\medskip
\noindent\textbf{Notation for slices.}
We denote by $\mathcal{S}(U)$ the collection of all sweepouts of $U$. For a sweepout $\{\Omega_t\}$, or more generally for any family of Caccioppoli sets, we write
\[
\Gamma_t := \partial^*\Omega_t \cap \operatorname{int}(M)
\]
for its \emph{slices}, so that $|\Gamma_t|=|\partial_I\Omega_t|$ and $\mathcal{H}^n(\Gamma_t) = \mathbf{M}(\partial_I \Omega_t) = \Per(\Omega_t)$ by Proposition~\ref{prop:cacc-cycle}; when $\Omega_t$ is open with smooth boundary, $\Gamma_t$ agrees with $\partial\Omega_t$ up to an $\mathcal{H}^n$-null set. We refer to both $\{\Omega_t\}$ and $\{\Gamma_t\}$ as the sweepout, and set $F(\{\Gamma_t\}) := F(\{\Omega_t\})$. Families of sets decorated with an accent or an index carry slices decorated in the same way ($\widehat\Omega_t$ has slices $\widehat\Gamma_t$, and so on).

The following proposition provides the bridge between the Caccioppoli sweepout framework and the mod-two cycle-valued maps of Guang--Li--Wang--Zhou~\cite[\S3.1]{GLWZ20}.

\begin{proposition}[From Caccioppoli sweepouts to cycle-valued maps]\label{prop:sweepout-cycle}
Let $\{\Omega_t\}_{t \in [0,1]}$ be a sweepout of $U$. Then the map
\[
\Phi: [0,1] \to \mathcal{Z}_n(M, \partial M;\mathbb{Z}_2), \quad t \mapsto \partial\llrr{\Omega_t}
\]
is continuous in the flat topology $\mathcal{F}$, and its equivalence class $[\Phi(t)] \in \mathbf{Z}_n(M, \partial M;\mathbb{Z}_2)$ satisfies $\mathbf{M}([\Phi(t)]) = \Per(\Omega_t)$ for all $t$, since by Definition~\ref{def:relative-perimeter} the canonical representative of $[\Phi(t)]$ is $\partial_I \Omega_t$. Moreover, $t\mapsto\mathbf{M}([\Phi(t)])$ is continuous, and $\Phi$ satisfies the no mass concentration condition
\[
\lim_{r \to 0} \sup_{t \in [0,1]} \|[\Phi(t)]\|(B_r(x)) = 0 \quad \text{for every } x \in M.
\]
\end{proposition}

\begin{proof}
The mass identity is immediate from Definitions~\ref{def:mass-equivalence-class} and~\ref{def:relative-perimeter}, and the last two assertions are~\ref{sw:finite-mass} and~\ref{sw:no-concentration}. For $\mathcal{F}$-continuity, $\llrr{\Omega_t} - \llrr{\Omega_s}$ is a filling of $\Phi(t) - \Phi(s)$, so $\mathcal{F}(\Phi(t) - \Phi(s)) \leq \mathcal{H}^{n+1}(\Omega_t \triangle \Omega_s) \to 0$ by~\ref{sw:continuity}.
\end{proof}

\begin{definition}[Good sweepout]\label{def:good-sweepout}
A sweepout $\{\Omega_t\}$ of $U$ is a \emph{good sweepout} if there exists $\theta > 0$ such that
\[
\Per(\Omega_t) \leq 5\,\mathbf{M}(\partial_I U) \quad \text{for all } t \in [0, \theta) \cup (1-\theta, 1].
\]
We write $W_{\mathrm{good}}(U)$ for the infimum of the heights of all good sweepouts of $U$ (the \emph{good width}).
\end{definition}

\begin{definition}[Nested families and nested sweepouts]\label{def:nested-sweepout}
A family of open sets $\{\Omega_t\}_{t\in[a,b]}$ is \emph{monotone} if $\Omega_s \subset \Omega_t$ for all $a \leq s \leq t \leq b$. It is \emph{nested} if there exists a proper $\partial$-transverse Morse function $f: M \to \mathbb{R}$ (Definition~\ref{def:boundary-transverse}), bounded below, such that $a$ and $b$ are regular values of $f$ and of $f|_{\partial M}$ and
\[
\Omega_t = f^{-1}((-\infty, t))\qquad\text{for all } t\in[a,b].
\]
The reduced interior boundary $\Gamma_t$ agrees with $f^{-1}(t)\cap\operatorname{int}(M)$ up to an $\mathcal H^n$-null set. The sets $\Omega_a$ and $\Omega_b$ have smooth boundary, and a nested family is continuous in the sense of~\ref{sw:continuity} (see Section~\ref{ch:morse-foliation}). A \emph{nested sweepout} of $U$ is a sweepout of $U$ which is a nested family on $[0,1]$. We denote the collection of nested sweepouts of $U$ by $\mathcal{S}_{\mathrm{nest}}(U)$, and write $W_{\mathrm{nest}}(U) := \inf_{S \in \mathcal{S}_{\mathrm{nest}}(U)} F(S)$.

Increasing affine reparametrization preserves nestedness. At a common regular endpoint of two nested families one can join them with arbitrarily small height error. Indeed in an adapted collar of the common face the two defining functions, after shifting their common value to zero, are $s a_-(y,s)$ and $s a_+(y,s)$ with $a_\pm>0$. Replace each by $cs$ very near zero and interpolate to the original function farther out on its own side. A cutoff in $\log|s|$ can have $|s\chi'(s)|$ arbitrarily small, ensuring that the normal derivative stays positive. The tangential derivatives are $O(|s|)$, so these levels are graphs tending in $C^1$ to the common face. Their areas are uniformly within any prescribed error of its area. The collar respects the physical boundary and no critical level is introduced.
\end{definition}

\begin{definition}[Relative width]\label{def:relative-sweepout}
Let $U\subset M$ be a bounded open set with smooth boundary. A nested sweepout $\{\Omega_t\}=\{f<t\}$ of $U$ is \emph{in general position} (with respect to $\partial U$) if $f|_{\partial U}$ is a Morse function; then $\mathcal{H}^n(\Gamma_t\cap\partial U)=0$ for every $t$, and $t\mapsto\mathcal{H}^n(\Gamma_t\cap U)$ is continuous. The family $\{\Gamma_t\cap U\}$ of the slices restricted to $U$ is called a \emph{relative sweepout} of $U$, and the \emph{relative width} of $U$ is
\[
W_\partial(U) := \inf\Bigl\{\max_{t\in[0,1]}\mathcal{H}^n(\Gamma_t\cap U) : \{\Omega_t\}\in\mathcal{S}_{\mathrm{nest}}(U) \text{ in general position}\Bigr\}.
\]
\end{definition}

The height defining $W_\partial(U)$ counts $\Per(\Omega_t,U)$ inside $U$. The heights defining $W(U)$, $W_{\mathrm{nest}}(U)$ and $W_{\mathrm{good}}(U)$ count $\Per(\Omega_t)$ in all of $M$. When the metric varies, we write it as a second argument, for example $W_\partial(U;b)$ and $W_{\mathrm{good}}(U;b)$.

\begin{proposition}[Width inequalities]\label{prop:width-inequalities}
Let $U\subset M$ be a nonempty proper bounded open set with smooth boundary. Then
\begin{enumerate}[label=\textup{(\roman*)}]
    \item $W_\partial(U) \leq W(U) \leq W_\partial(U) + \mathbf{M}(\partial_I U)$;
    \item $W_{\mathrm{nest}}(U) = W(U)$;
    \item $W_{\mathrm{good}}(U)=W(U)$.
\end{enumerate}
Moreover $0<W_\partial(U)$ and $W(U)<\infty$ whenever $U$ is nonempty and connected.
\end{proposition}

\begin{proof}
Write $P_U=\mathbf M(\partial_IU)$. We first prove the upper bound directly for good sweepouts. Choose a nested sweepout in general position with defining function $f$ and relative height at most $W_\partial(U)+\eta$. Put $E_t=U\cap\{f<t\}$. These sets have endpoints $\varnothing$ and $U$. Up to an $\mathcal H^n$-null set their interior boundaries consist of the moving face $U\cap\{f=t\}\cap\operatorname{int}(M)$ and the fixed face $\partial_I U\cap\{f<t\}$. Indeed the intersection of the faces has zero $n$-measure at every level by general position. The perimeters thus satisfy
\[
 \Per(E_t)\leq W_\partial(U)+\eta+P_U .
\]
The sets vary continuously in $L^1$. On the moving face, varifold continuity follows from continuity of the full Morse levels and restriction to a set whose boundary has zero measure for the limiting level. On the fixed face it follows by dominated convergence, since $f|_{\partial U}$ has level sets of zero $n$-measure. The same assertions hold at the endpoints. Inserting constant intervals there gives a good sweepout, with endpoint perimeters $0$ and $P_U$. Letting $\eta\downarrow0$ proves
\begin{equation}\label{eq:direct-good-upper}
 W(U)\le W_{\mathrm{good}}(U)\le W_\partial(U)+P_U .
\end{equation}
This estimate uses neither monotonization nor a comparison of different min-max homotopy classes.

The lower comparison in~\textup{(i)} and the identity in~\textup{(ii)} use the nested replacement of Proposition~\ref{prop:nested-sweepout}. A nested sweepout can be put in general position by a small perturbation of its function. First enlarge its parameter interval slightly at both regular endpoints, so that the endpoint containments persist under perturbation. Continuity of the Morse levels controls the height on the added intervals. It follows that $W_\partial(U)\le W_{\mathrm{nest}}(U)$, and Proposition~\ref{prop:nested-sweepout} gives $W_{\mathrm{nest}}(U)=W(U)$.

For the good-width identity, take a nested sweepout in general position of height at most $W(U)+\eta$, using (ii). A slight extension at both regular endpoints before the general-position perturbation ensures $\overline{\Omega_0}\cap\overline U=\varnothing$ and $\overline U\subset\Omega_1$, with an arbitrarily small error included in $\eta$. There is an interior regular time $t_*$, also regular on $\partial U$ and its edge, with $\mathcal H^n(\Gamma_{t_*}\cap U)>W_\partial(U)-\eta$, by the definition of relative width, continuity and Sard's theorem. Thus $\mathcal H^n(\Gamma_{t_*}\setminus U)\le P_U+2\eta$ by \eqref{eq:direct-good-upper}. The sets
\[
 B_0=\Omega_{t_*}\setminus\overline U,\qquad B_1=\Omega_{t_*}\cup U
\]
each have relative perimeter at most $2P_U+2\eta$. Use Lemma~\ref{lem:smooth-obstacles} to take smooth $\eta/4$-minimizers $G_0$ between $\Omega_0,B_0$ and $G_1$ between $B_1,\Omega_1$. In both cases the two obstacle faces are separated. In particular $\Per(G_i)\le 2P_U+3\eta$. First apply Lemma~\ref{lem:extension} II to $G_0$, preserving the final filling since $\overline{G_0}\subset\Omega_1$. Then apply I to $G_1$. The resulting family starts in $G_0$, ends at $G_1$, has height at most $W(U)+3\eta$ and initial perimeter at most $\Per(G_0)+\eta$. Each obstacle inequality follows since all its competitors lie between the original obstacles. For $4\eta<P_U$ the endpoint perimeters are below $5P_U$, and inserting constant end intervals gives a good sweepout. Thus $W_{\mathrm{good}}(U)\le W(U)$ on letting $\eta$ decrease to zero. The reverse inequality follows from inclusion of sweepout classes.

Finally, let $U$ be nonempty and connected. If $\{\Omega_t\}$ is any sweepout of $U$, then $t\mapsto\mathcal{H}^{n+1}(\Omega_t\cap U)$ is continuous and takes the values $0$ and $\mathcal{H}^{n+1}(U)$, so for some $t$ it equals $\frac12\mathcal{H}^{n+1}(U)$, and Lemma~\ref{lem:relative-isoperimetric} gives $\mathcal{H}^n(\Gamma_t\cap U)\geq c(U)^{-1}(\frac12\mathcal{H}^{n+1}(U))^{\frac{n}{n+1}}>0$; hence $W_\partial(U)>0$. For finiteness of $W(U)$, let $f$ be a proper $\partial$-transverse Morse function on $M$ which is bounded below. For suitable regular values $c_0<\inf f$ and $c_1$ with $\overline U\subset\{f<c_1\}$, the sets $\{f<c_0+t(c_1-c_0)\}$, $t\in[0,1]$, form a nested sweepout of $U$, whose height is finite.
\end{proof}

\begin{definition}[Good set]\label{def:good-set}
A bounded, connected, nonempty open set $U \subset M$ with smooth boundary is a \emph{good set} if
\[
\mathbf{M}(\partial_I U) \leq \frac{1}{10}\, W_\partial(U).
\]
\end{definition}

Here connectedness is required so that the relative isoperimetric inequality (Lemma~\ref{lem:relative-isoperimetric}) applies to $U$. Since $M$ is connected and noncompact, a bounded open set $U\neq\varnothing$ with smooth boundary has $\partial U\neq\varnothing$, hence $\mathbf{M}(\partial_IU)=\mathcal{H}^n(\partial U)>0$. By Proposition~\ref{prop:width-inequalities}, every good set satisfies
\[
0<10\,\mathbf{M}(\partial_IU)\leq W_\partial(U)\leq W(U)=W_{\mathrm{good}}(U)\leq W_\partial(U)+\mathbf{M}(\partial_IU)<\infty.
\]

\begin{lemma}[Existence of good sets]\label{lem:good-set-existence}
Suppose that $(M^{n+1}, g)$ is noncompact and has sublinear volume growth, i.e.\
\[
\liminf_{R \to \infty} \frac{\mathcal{H}^{n+1}(B_R(x))}{R} = 0 \qquad \text{for some } x \in M,
\]
where $B_R(x)\subset M$ is the metric ball. Then there exists a good set $U \subset M$ with $\overline U\cap\partial M\neq\varnothing$.
\end{lemma}

\begin{proof}
We may assume $x\in\operatorname{int}(M)$, since the hypothesis does not depend on the base point. Fix a geodesic ball $D=B_{\rho_0}(x)\Subset\operatorname{int}(M)$ of radius smaller than the injectivity radius at $x$. By Lemma~\ref{lem:relative-isoperimetric} applied to $D$,
\[
C_I := \inf\bigl\{\Per(E,D) : E \subset M \text{ a Caccioppoli set},\ \mathcal{H}^{n+1}(E\cap D) = \tfrac{1}{2}\,\mathcal{H}^{n+1}(D)\bigr\} > 0.
\]
Let $d_x$ be the distance function from $x$, and let $\varrho\colon M\to\mathbb{R}$ be a smooth function with $|\varrho-d_x|\leq1$ and $|\nabla\varrho|\leq2$, obtained by a standard smoothing of $d_x$. Applying the coarea inequality (Lemma~\ref{lem:coarea}) to $\varrho$ on $\{\varrho<S\}\subset B_{S+1}(x)$, we obtain
\[
\int_0^S \mathcal{H}^n\bigl(\varrho^{-1}(R) \cap \operatorname{int}(M)\bigr)\, dR \leq 2\,\mathcal{H}^{n+1}(B_{S+1}(x))
\]
for every $S > 0$. By the sublinear growth assumption there are arbitrarily large $S$ with $\mathcal{H}^{n+1}(B_{S+1}(x))\leq\frac{C_I}{40}S$; for such $S$ the average of the integrand over $(S/2,S)$ is at most $C_I/10$, so by Sard's theorem we can pick $R\in(S/2,S)$ which is a regular value of $\varrho$ and of $\varrho|_{\partial M}$ and satisfies
\[
\mathcal{H}^n\bigl(\varrho^{-1}(R) \cap \operatorname{int}(M)\bigr) \leq \frac{C_I}{10}.
\]
We take $S$ so large that $R-1>\rho_0+\dist(x,\partial M)$. Let $U$ be the connected component of $\{\varrho<R\}$ containing $x$. Then $U$ is bounded, connected and open, its boundary is smooth and contained in $\varrho^{-1}(R)$, so $\mathbf{M}(\partial_I U) \leq C_I/10$; and $U$ contains the metric ball $B_{R-1}(x)$, which is connected and contained in $\{\varrho<R\}$, so $D\subset U$ and $\overline U\cap\partial M\neq\varnothing$.

It remains to show $W_\partial(U)\geq C_I$. Let $\{\Omega_t\}$ be a sweepout of $U$. The function $t\mapsto\mathcal{H}^{n+1}(\Omega_t\cap D)$ is continuous and takes the values $0$ and $\mathcal{H}^{n+1}(D)$, so for some $t$ the set $\Omega_t$ bisects $D$, and then $\mathcal{H}^n(\Gamma_t\cap U)\geq\Per(\Omega_t,D)\geq C_I$. Hence $\mathbf{M}(\partial_I U) \leq \frac{1}{10} W_\partial(U)$, and $U$ is a good set.
\end{proof}

\section{Morse Foliations with Controlled Area of Fibers}\label{ch:morse-foliation}

To replace a sweepout by a nested family, we need Morse levels that end on a prescribed face and have controlled area. We adapt the collar constructions of Chambers--Liokumovich~\cite[\S4]{CL20} by choosing collar flows tangent to the physical boundary. The boundary of each moving face can then slide along $\partial M$.

\subsection{Morse functions on manifolds with boundary}

\begin{definition}[$\partial$-transverse Morse function]\label{def:boundary-transverse}
A smooth function $f\colon M \to \mathbb{R}$ is a \emph{$\partial$-transverse Morse function} if
\begin{enumerate}[label=\textup{(\alph*)}]
    \item $f$ is a Morse function on $M$ with no critical points on $\partial M$, and
    \item the restriction $f|_{\partial M}$ is a Morse function on $\partial M$.
\end{enumerate}
On a relative domain $\overline\Omega$ these conditions refer to the ambient and physical strata in a neighborhood of the domain. Its artificial faces may be regular level sets on which the function is constant. Any further conditions on restrictions to artificial faces will be stated separately. For a function on a hypersurface $\Sigma$ with boundary we use $\partial\Sigma$ as its boundary stratum. A value $t$ is \emph{singular} for $f$ if it is a critical value of $f$ or of $f|_{\partial M}$.
\end{definition}

The $\partial$-transverse Morse functions form an open dense set in the strong Whitney topology. Apply Hirsch's jet transversality theorem and Morse density theorem~\cite[Ch.~3, \S2, Theorem~2.8 and Ch.~6, \S1, Theorem~1.2]{Hir76} on the interior and on the wall, extending wall perturbations through a collar. Vanishing of the full differential along the wall has codimension $n+1$ over an $n$-dimensional stratum, so a transverse jet avoids it. On each fixed compact support the conditions persist under sufficiently small $C^2$ perturbations. Wall critical points are precisely the tangencies of the ambient levels to $\partial M$. They occur on every compact wall component by the extreme value theorem.

\begin{enumerate}[label=\textup{(\roman*)}]
    \item Away from the critical points of both strata, $f^{-1}(t)$ is a smooth hypersurface in $M$ transverse to the wall. The exceptional points are discrete, and $\mathcal H^n(f^{-1}(t)\cap\partial M)=0$. In the interior the reduced boundary of $\Omega_t=\{f<t\}$ agrees with the level away from the critical points of $f$, hence up to an $\mathcal H^n$-null set. Thus $\mathcal H^n(\Gamma_t)=\mathcal H^n(f^{-1}(t))$. If $t$ is nonsingular and $\{f\le t\}$ is compact, $\Omega_t$ has smooth boundary.
    \item If $f$ is proper and bounded below, its strict sublevels vary continuously in the sense of~\ref{sw:continuity}. On a compact band, level sets have zero volume, giving $L^1$ continuity. Near an interior Morse critical point diagonalize the Hessian at its center. In a small chart each pure second derivative has a fixed strict sign, so each coordinate line meets a level in at most two points. Partition the regular part of a level by the largest component of its unit normal and project along that coordinate. In a ball of radius $r$ this bounds the area by $Cr^n$, uniformly in the level and under small $C^2$ perturbations. Outside these balls the level graphs converge smoothly for fixed $f$, and in $C^1$ for $C^2$-convergent defining functions. At the wall use regular ambient graphs in an extended chart and restrict to $M$: their limit meets the wall in zero $n$-area. Letting $r$ decrease to zero gives varifold convergence on the band.
    \item If $h$ is a $C^2$-small function supported in a fixed compact set, then the areas of the level sets of $f+h$ are uniformly close to those of $f$; more precisely, $\sup_t\bigl|\mathcal{H}^n((f+h)^{-1}(t)\cap A)-\mathcal{H}^n(f^{-1}(t)\cap A)\bigr|\to0$ as $h\to0$ in $C^2$, for every bounded open set $A$ such that $\mathcal{H}^n(f^{-1}(t)\cap\partial A)=0$ for all $t$.
    \item If $S\subset M$ is a compact hypersurface with $\partial S = S\cap\partial M$ and $f|_S$ is a Morse function, then $\mathcal{H}^n(f^{-1}(t)\cap S)=0$ for every $t$, and $t\mapsto\mathcal{H}^n(S\cap\{f\leq t\})$ is continuous. For a given $S$, this holds for a generic $f$.
\end{enumerate}

\medskip
\noindent\textbf{Collars adapted to $\partial M$.}
Let $\Sigma\subset M$ be a compact, two-sided hypersurface with boundary $\partial\Sigma=\Sigma\cap\partial M$, meeting $\partial M$ transversally. Then there is a vector field $X\in\mathfrak{X}_{\mathrm{tan}}(M)$ which is transverse to $\Sigma$, and its flow defines an embedding
\[
\Psi_\Sigma\colon\Sigma\times(-s_0,s_0)\to M,\qquad \Psi_\Sigma(y,0)=y,
\]
which maps $(\Sigma\cap\partial M)\times(-s_0,s_0)$ into $\partial M$. We call $\Psi_\Sigma$ a \emph{collar} of $\Sigma$ and the second coordinate $s$ the \emph{collar coordinate}. We call the curves $s\mapsto\Psi_\Sigma(y,s)$ the \emph{fibers} of the collar and $\pi_\Sigma\colon\Psi_\Sigma(y,s)\mapsto y$ its projection. The hypersurfaces $\Sigma^s:=\Psi_\Sigma(\Sigma\times\{s\})$ meet $\partial M$ transversally. Away from $\partial M$ we take $X$ to be the unit normal field of $\Sigma$; near $\Sigma\cap\partial M$ this is in general impossible, because $X$ must be tangent to $\partial M$, but the region where $X$ is not normal can be confined to an arbitrarily small neighborhood of $\Sigma\cap\partial M$. Consequently, for every $\eps'>0$ the collar can be chosen so that, for all $|s|<s_0$,
\begin{equation}\label{eq:collar-distortion}
    (1+\eps')^{-1}\mathcal{H}^n(E)\leq\mathcal{H}^n\bigl(\Psi_\Sigma(E\times\{s\})\bigr)\leq(1+\eps')\,\mathcal{H}^n(E)
    \qquad\text{for all Borel sets } E\subset\Sigma,
\end{equation}
and so that the projection does not increase areas by more than a small error:
\begin{equation}\label{eq:collar-projection}
    \mathcal{H}^n\bigl(\pi_\Sigma(E)\bigr)\leq(1+\eps')\,\mathcal{H}^n(E)+\eps'
    \qquad\text{for all $\mathcal{H}^n$-rectifiable sets $E$ in the image of $\Psi_\Sigma$}.
\end{equation}
Indeed, take an edge strip of base area less than $\eps'/2$. Outside that strip use the normal collar, whose projection has $n$-Jacobian at most $1+\eps'$ after shortening the collar. The image of the exceptional fibers lies in the edge strip, so its area is at most $\eps'/2$ independently of the area or multiplicity in those fibers. The parallel maps in \eqref{eq:collar-distortion} converge to the identity in $C^1$ on the compact base. We call these the collar distortion bounds. When $\Sigma=\partial\Omega$ for a bounded open set $\Omega$ with smooth boundary, we orient the collar so that $s>0$ inside $\Omega$. All ``parallel hypersurfaces'' and ``tubular neighborhoods'' below are understood in terms of such collars; this replaces the normal exponential map used in~\cite{CL20}, which is not compatible with $\partial M$.

\subsection{Pulling a foliation onto a boundary hypersurface}

\begin{lemma}[cf.\ {\cite[Lemma~4.1]{CL20}}]\label{lem:morse-foliation-1}
    Let $N=\overline{\Omega}$, where $\Omega \subset M$ is a bounded open set with smooth boundary, and let $\Sigma$ be a union of connected components of $\partial\Omega$. Let $f\colon N \to [a, b)$ be the restriction of a $\partial$-transverse Morse function such that $f|_\Sigma$ is a Morse function.

    Then for every $\eps > 0$ there exists a $\partial$-transverse Morse function $g\colon N \to [a, b]$ such that:
    \begin{enumerate}
        \item[(1)] $g^{-1}(b) = \Sigma$, and $b$ is a regular value of $g$;
        \item[(2)] $\{f<t\}\setminus N_\eps(\Sigma) \subset \{g<t\} \subset \{f<t\}$ for all $t\in[a,b]$;
        \item[(3)] $\mathcal{H}^n(g^{-1}(t)) \leq \mathcal{H}^n(f^{-1}(t)) + \mathcal{H}^n\bigl(\Sigma\cap\{f\leq t\}\bigr) + \eps$ for all $t\in[a,b]$;
        \item[(4)] $g=f$ on $N\setminus N_\eps(\Sigma)$.
    \end{enumerate}
\end{lemma}

The construction removes a collar from each sublevel of $f$. Its width decreases as the parameter increases until the last level coincides with $\Sigma$. The second area term in (3) counts the portion of $\Sigma$ reached by the original sublevel.

\begin{proof}
    Let $\Psi=\Psi_\Sigma$ be a collar of $\Sigma$ with $s\geq0$ in $N$, and let $s\colon\Psi(\Sigma\times[0,s_0))\to[0,s_0)$ be the collar coordinate. Since $f|_\Sigma$ is a Morse function, $t\mapsto\mathcal{H}^n(\Sigma\cap\{f\leq t\})$ is continuous, hence uniformly continuous, and there is $\theta>0$ such that $\mathcal{H}^n(\Sigma\cap\{t<f\leq t+\theta\})<\eps/8$ for all $t$. Choose $s_0$ so small that the collar is contained in $N_\eps(\Sigma)$ and is disjoint from the other components of $\partial\Omega$, that $|f(\Psi(y,s))-f(y)|<\theta$ on the collar, and that the distortion $\eps'$ of the collar satisfies $\eps'\,(\mathcal{H}^n(\Sigma)+1)<\eps/8$.

    Fix a smooth function $\varphi\colon[0,s_0]\to\mathbb{R}$ with $\varphi(0)=b$, $\varphi'<0$ and $\varphi(s)<a-1$ for $s\geq s_0/2$, and define
    \[
    g_0:=\max\{f,\ \varphi\circ s\}\ \text{ on the collar},\qquad g_0:=f\ \text{ elsewhere on } N .
    \]
    Then $g_0$ is continuous, $g_0\geq f$, $g_0=f$ outside the collar, and
    \[
    \{g_0<t\}=\{f<t\}\setminus\{s\leq\varphi^{-1}(t)\},
    \]
    so $g_0$ satisfies (2) and (4); moreover $g_0^{-1}(b)=\Sigma$ because $f<b$. The level set $g_0^{-1}(t)$ is contained in the union of $f^{-1}(t)$ and of the part of the parallel hypersurface $\Sigma^{\varphi^{-1}(t)}$ on which $f\leq t$. By the choice of $s_0$, the latter is contained in $\Psi\bigl((\Sigma\cap\{f\leq t+\theta\})\times\{\varphi^{-1}(t)\}\bigr)$, whose area is at most $(1+\eps')\bigl(\mathcal{H}^n(\Sigma\cap\{f\leq t\})+\eps/8\bigr)$. Hence $g_0$ satisfies (3) with $\eps/2$ in place of $\eps$.

    We give the uniform area estimate for smoothing the maximum. We may first replace $f$ by a function $u\geq f$ which agrees with $f$ off a thin collar of $\Sigma$, for which both $u$ and $u|_{\partial M}$ are submersions near $\Sigma$ on their respective strata, and $u|_\Sigma$ is Morse with no critical point on its edge and with Morse restriction to the edge. Indeed there are finitely many critical points on each compact band, and transversality gives these conditions by an arbitrarily small $C^2$ perturbation after adding a positive bump in the smaller collar. The transition of the bump is also taken $C^2$-small. This costs arbitrarily little in the level-area estimate: the full Morse levels of $f$ vary continuously as varifolds and give zero measure to $\Sigma$, so their areas in a shrinking closed collar tend uniformly to zero. This remains true, to any fixed tolerance, for sufficiently $C^2$-close functions by the Morse lemma in neighborhoods of the finitely many critical points and smooth convergence off them. Work locally in an extension across the artificial face for this estimate. Uniform continuity of the distribution function of $f|_\Sigma$ controls the change in the fixed-face term. Take all these errors below $\eps/16$ each. If the edge is empty omit its stratum.

Choose the thinner collar so that the unsmoothed estimate above holds for $u$, using its distribution on $\Sigma$ and the remaining error budget. Keep $\sup_N u<b$. Use $\varphi(s)=b-Ds$ on the entire transition range, with $D$ large. Write $z=u(y,s)-\varphi(s)$. Then $\partial_s z=D+\partial_su>0$. For $|z|$ small the coordinates $(y,z)$ cover a neighborhood of the joining hypersurface. Set $h(y,z)=\varphi(s(y,z))$. As $D$ increases, $h(\cdot,0)$ tends in $C^2(\Sigma)$ to $u|_\Sigma$, by implicit differentiation of $Ds=b-u(y,s)$; the same Morse conditions hold for all sufficiently small $|z|$. Keep $D$ fixed henceforth. Let $q$ be a smooth convex regularization of $v\mapsto\max(v,0)$, equal to it off $(-1,1)$, above it everywhere, with $q''>0$ on $(-1,1)$. Such a $q$ is obtained by convolution with an even positive mollifier. In the joining region use
\[
 g_\kappa(y,z)=h(y,z)+\kappa q(z/\kappa).
\]
It agrees to all orders with the original maximum outside $|z|<\kappa$, equals $b-Ds$ near $\Sigma$, and dominates $u$.

We claim the area of the part of any level in $|z|<\kappa$ tends to zero uniformly in its value $t$. Off fixed small neighborhoods of the critical points of $h(\cdot,0)$, a tangential coordinate derivative of $h$ is bounded away from zero in each of finitely many charts. The level is a graph in that coordinate over the remaining coordinates and $z$, with bounded derivatives since $0\le q'\le1$. Its area there is $O(\kappa)$. At a critical point of $h(\cdot,0)$, $\partial_su\ne0$ since $u$ is a submersion. In a smaller chart $h_z=-D/(D+\partial_su)$ is therefore bounded away from $-1$ and from $0$. For fixed $y$, every zero of $(g_\kappa)_z$ in that chart either does not occur or has $q'(z/\kappa)$ in a fixed compact subinterval of $(0,1)$. At each such zero $(g_\kappa)_{zz}=h_{zz}+q''(z/\kappa)/\kappa>0$ for small $\kappa$. Thus each vertical line meets a level at most twice. Its projection to $\Sigma$ lies in $\{|h(y,0)-t|\le C\kappa\}$, whose area tends uniformly to zero since $h(\cdot,0)$ has no level of positive measure. The horizontal slices at fixed $z$ have uniformly bounded $(n-1)$-area by the Morse lemma with parameter applied to $h(\cdot,z)$ (in a Morse chart, a quadric in a fixed ball has uniformly bounded area, by coordinate projection). The area formula for projection to $\Sigma$ and coarea for $z$ now bound the area of the level in the product chart by a constant times the sum of twice this projected area and the integral of the horizontal slice areas over $|z|<\kappa$. Indeed the horizontal Jacobian and the length of the tangential gradient of $z$ have sum at least one in the product metric. The smooth collar metric is uniformly equivalent to that metric. This proves the claim.

At a critical point of $g_\kappa$ the tangential Hessian $h_{yy}$ is nondegenerate, the mixed derivatives are bounded, and $(g_\kappa)_{zz}$ tends uniformly to $+\infty$ at possible normal critical points. The block Hessian is therefore nonsingular. The same argument applies to the restriction to the physical boundary: there one uses $y\in\partial\Sigma$ and the submersion property of $u|_{\partial M}$. The full tangential $y$-differential does not vanish at the edge at these restricted critical points. Thus no full critical point lies on the physical boundary. Outside the joining strip the two functions are already Morse on the required strata. The fixed-face estimate for the unsmoothed maximum, the uniform strip estimate, and the initial choice of perturbation give (3). Domination and agreement off the collar give (1), (2) and (4).
\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Splitting and Extension Lemmas}\label{ch:splitting-and-extension}
The extension lemma changes one endpoint of a nested family while controlling its height. The interpolation lemma constructs levels between two prescribed faces. We apply it both to a single coordinate chart and to the successive replacements in Section~\ref{ch:nested-sweepout}.

\subsection{The Extension Lemma}\label{sec:extension-lemma}
In part I we intersect the fillings with a prescribed terminal set. In part II we take their union with a prescribed initial set. Perimeter comparison with competitors between the obstacles controls the cost of each cut.

        \begin{figure}[htbp]
            \centering
            \begin{tikzpicture}[scale=0.55]
              % === LEFT PANEL: Case I (Omega not subset Omega_0) ===

              % Intersection of Omega and Omega_0 (orange shading = tilde Omega_0)
              \begin{scope}
                \clip (0,0)
                  .. controls (0,0.8) and (0.2,2) .. (1,3)
                  .. controls (1.8,3.8) and (2.8,3) .. (2.8,1.5)
                  .. controls (2.8,0.5) and (2.5,0) .. (2.5,0) -- cycle;
                \fill[fillC] (-3,0)
                  .. controls (-3,1.2) and (-2.8,3.2) .. (-1,4.3)
                  .. controls (0.5,5) and (1.8,3.8) .. (1.8,2)
                  .. controls (1.8,0.8) and (1.5,0) .. (1.5,0) -- cycle;
              \end{scope}

              % Omega_1 boundary (large arc)
              \draw[thick, bindB] (-4,0)
                .. controls (-4.1,2.5) and (-3,5.5) .. (-0.3,6.5)
                .. controls (2.5,6) and (3.8,3) .. (3.5,0);

              % Omega_0 boundary (larger blob on the left)
              \draw[thick, bindB] (-3,0)
                .. controls (-3,1.2) and (-2.8,3.2) .. (-1,4.3)
                .. controls (0.5,5) and (1.8,3.8) .. (1.8,2)
                .. controls (1.8,0.8) and (1.5,0) .. (1.5,0);

              % Omega boundary = Gamma (smaller blob on the right)
              \draw[thick, bindA] (0,0)
                .. controls (0,0.8) and (0.2,2) .. (1,3)
                .. controls (1.8,3.8) and (2.8,3) .. (2.8,1.5)
                .. controls (2.8,0.5) and (2.5,0) .. (2.5,0);

              % partial M (bottom boundary)
              \draw[very thick] (-4.5,0) -- (4,0);

              % Labels
              \node[bindB] at (-1.5,3) {\large $\Omega_0$};
              \node[bindA] at (2.2,2.5) {$\Omega$};
              \node[bindB, right] at (3.6,1.5) {$\Omega_1$};
              \node[fillC!70!black] at (0.8,1.2) {$\tilde{\Omega}_0$};
              \node[below] at (3.5,-0.15) {$\partial M$};

              % === RIGHT PANEL: Case II ===
              \begin{scope}[xshift=10.5cm]

              % Fill Omega_1 region (orange)
              \fill[fillC] (-4,0)
                .. controls (-4.1,2.5) and (-3,5.5) .. (-0.3,6.5)
                .. controls (2.5,6) and (3.8,3) .. (3.5,0) -- cycle;

              % Fill Omega region (orange, union with Omega_1)
              \fill[fillC] (-3.5,0)
                .. controls (-3.5,2) and (-3,5.5) .. (-0.5,7.5)
                .. controls (1.5,8) and (2.5,4) .. (2.5,1.5)
                .. controls (2.5,0.5) and (2.2,0) .. (2,0) -- cycle;

              % Omega_1 boundary (solid arc)
              \draw[thick, bindB] (-4,0)
                .. controls (-4.1,2.5) and (-3,5.5) .. (-0.3,6.5)
                .. controls (2.5,6) and (3.8,3) .. (3.5,0);

              % Omega_0 boundary
              \draw[thick, bindB] (-3,0)
                .. controls (-3,1.2) and (-2.8,3.2) .. (-1,4.3)
                .. controls (0.5,5) and (1.8,3.8) .. (1.8,2)
                .. controls (1.8,0.8) and (1.5,0) .. (1.5,0);

              % Omega boundary = Gamma
              \draw[thick, bindA] (-3.5,0)
                .. controls (-3.5,2) and (-3,5.5) .. (-0.5,7.5)
                .. controls (1.5,8) and (2.5,4) .. (2.5,1.5)
                .. controls (2.5,0.5) and (2.2,0) .. (2,0);

              % partial M (bottom boundary)
              \draw[very thick] (-4.5,0) -- (4,0);

              % Labels
              \node[bindB] at (-1.5,3) {\large $\Omega_0$};
              \node[bindA, left] at (-3.5,4) {\large $\Omega$};
              \node[bindB, right] at (3.6,1.5) {$\Omega_1$};
              \node[fillC!70!black] at (2.8,4) {$\tilde{\Omega}_1$};
              \node[below] at (3.5,-0.15) {$\partial M$};

              \end{scope}
            \end{tikzpicture}
            \caption{The two cuts in Lemma~\ref{lem:extension}. Intersecting with $\Omega$ in part I gives the model initial filling (left). Taking the union with $\Omega$ in part II gives the model final filling (right). The proof smooths the corresponding levels.}
            \label{fig:2674}
        \end{figure}
\begin{lemma}\label{lem:extension}
Let $\Omega_t=\{f<t\}$, $0\leq t\leq1$, be a nested family of height $A$. Let $\Omega$ be a bounded open set with smooth relative boundary $\Gamma$. In the following obstacle inequalities all competitors are sets of finite perimeter and inclusions of measurable competitors are up to zero volume.
\begin{enumerate}
\item[I.] Suppose $\Omega\subset\Omega_1$ and $\Per(\Omega)\leq \Per(G)+\eps/4$ whenever $\Omega\subset G\subset\Omega_1$. There is a nested family of height at most $A+\eps$ starting at a subset of $\Omega_0$ and ending at $\Omega$. Its initial perimeter is at most $\Per(\Omega_0)+\eps$.
\item[II.] Suppose $\Omega_0\subset\Omega$ and $\Per(\Omega)\leq \Per(G)+\eps/4$ whenever $\Omega_0\subset G\subset\Omega$. There is a nested family of height at most $A+\eps$ starting at $\Omega$ and ending at a superset of $\Omega_1$. If $\overline\Omega\subset\Omega_1$, its final set can be taken equal to $\Omega_1$.
\end{enumerate}
\end{lemma}
\begin{proof}
A useful observation about the obstacles is the following. If $A_j\to A_0$ and $B_j\to B_0$ in $L^1$, all sets are in a fixed compact region, and $A_j\subset G_j\subset B_j$, then every $L^1$ limit of $G_j$ satisfies the limiting obstacles. Hence a lower perimeter bound $p$ for all competitors between $A_0$ and $B_0$ gives a lower bound $p-o(1)$ for the infima between $A_j$ and $B_j$. Otherwise a sequence of bounded perimeters would have a convergent subsequence by BV compactness, and relative lower semicontinuity would contradict the original bound. BV compactness here can be applied in a finite cover by interior and boundary charts.

For I, choose $\eta_j\downarrow0$ and $\partial$-transverse Morse functions $f_j$ converging to $f$ in $C^2$ on the compact band in question, with $f\leq f_j\leq f+\eta_j$ there and $f_j|_\Gamma$ Morse. A small positive shift permits the generic perturbation. Write $E_t^j=\{f_j<t\}$ and $b_j=1+2\eta_j$. For $-\eta_j\leq t\leq b_j$ the perimeter of $\Omega\cup E_t^j$ is at least $\Per(\Omega)-\eps/3$ for large $j$, uniformly in $t$: the upper obstacle is contained in $\{f<1+3\eta_j\}$, which converges in volume to $\Omega_1$, and the lower obstacle is $\Omega$. The faces of $\Omega\cup E_t^j$ overlap only in an $n$-null set since $f_j|_\Gamma$ is Morse. Cancellation of the complementary portion of $\Gamma$ gives
\[
 \mathcal H^n(\Gamma\cap\{f_j\le t\})
 \leq \mathcal H^n(\{f_j=t\}\setminus\Omega)+\eps/3 .
\]
Apply Lemma~\ref{lem:morse-foliation-1} on $\overline\Omega$ to $f_j$ with terminal value $b_j$ and error $\eps/4$. The resulting levels have area at most $\Per(E_t^j)+\eps/3+\eps/4$. Their initial set at a common regular value $a_j\in(-\eta_j,0)$ is contained in $\Omega_0$, since the new function is at least $f_j\ge f$. The terminal set is $\Omega$. Uniform area continuity of the perturbed Morse levels on the compact band gives $\sup_{[a_j,b_j]}\Per(E_t^j)\le A+o(1)$ and $\Per(E_{a_j}^j)=\Per(\Omega_0)+o(1)$. These are the two asserted estimates.

For II choose $f-\eta_j\le f_j\le f$ with the same transversality. Take a large regular $c$ with $\overline\Omega\cup\overline{\Omega_1}\subset\{f_j<c\}$, and apply Lemma~\ref{lem:morse-foliation-1} to $-f_j$ on the compact domain $\{f_j\le c\}\setminus\Omega$ with distinguished face $\Gamma$ and terminal value $b_j=2\eta_j$. Outside $\Omega$ we have $f\ge0$, so $-f_j<b_j$. For $-b_j\le t\le 1+\eta_j$, the sets $\Omega\cap E_t^j$ contain $\{f<-3\eta_j\}$ and lie in $\Omega$. The same compactness argument with lower obstacle tending to $\Omega_0$ gives
\[
 \mathcal H^n(\Gamma\cap\{f_j\ge t\})
 \leq \mathcal H^n(\{f_j=t\}\cap\Omega)+\eps/3 .
\]
Negate the new function and extend it across $\Gamma$ with values below $-b_j$ inside $\Omega$. This starts the family at $\Omega$. Outside $\Omega$ the function is at most $f_j$, so at a final common regular value in $(1,1+\eta_j)$ the sublevel contains $\Omega_1$. The displayed inequality and the area estimate of Lemma~\ref{lem:morse-foliation-1} again bound its height by $A+\eps$. If $\overline\Omega\subset\Omega_1$, choose the perturbation and the collar of $\Gamma$ disjoint from a neighborhood of $\{f=1\}$, with $f_j=f$ there. The final parameter can then be exactly $1$, and the final set is $\Omega_1$.

In I the terminal regular level can be continued to larger values outside $\Omega$. In II the outer face $\{f_j=c\}$ lies above the entire parameter interval after negation. In both cases extend in regular collars first, continue on the remaining regions with values outside the working interval (using a proper exhaustion on the unbounded region), and perturb away from the collars to make the extension Morse on both strata. No additional levels in the working interval are introduced. An empty target in I is realized by levels below the minimum of an exhaustion. An empty initial target in II already coincides with $\Omega_0$. On a compact ambient manifold a full target in I coincides with $\Omega_1$, so the original family suffices. A full target in II is realized by a constant full family.
\end{proof}

\begin{lemma}[Smooth competitors between separated obstacles]\label{lem:smooth-obstacles}
Let $L,H$ be bounded open obstacles with $\overline L\subset H$. Suppose their faces are smooth or form transverse corners obtained by intersections or unions of smooth domains, also transverse on the physical boundary. For every $\eta>0$ there is a smooth $G$ with $\overline L\subset G$, $\overline G\subset H$ and $\Per(G)$ within $\eta$ of the infimum over finite-perimeter competitors $L\subset E\subset H$.
\end{lemma}
\begin{proof}
Start with a competitor within $\eta/3$ of the infimum. In disjoint neighborhoods of the obstacles' relative boundaries take a field pointing strictly out of $L$ on all its faces and strictly into $H$ on all its faces. At a transverse corner solve the finitely many strict linear inequalities in a corner chart; at the physical boundary solve them in the tangent space to that boundary. A partition of unity preserves these inequalities. A short flow gives buffers on both sides of the image of $E$ and increases its perimeter by less than $\eta/3$ by the area formula. Smooth that image strictly in BV inside the buffers. For this last step, reflect the characteristic function in boundary charts across the physical wall, mollify in a finite atlas and use a partition of unity. Reflection matches the two traces and creates no perimeter measure on the wall. The smooth functions converge in $L^1$ with convergence of relative total variation (the partition terms cancel in the limit). They are identically one and zero on smaller buffers. Coarea and lower semicontinuity give regular superlevels converging in volume and perimeter, with the required inclusions. Regular values on both strata give smooth relative boundary.
\end{proof}

\subsection{The Splitting Lemma}\label{sec:splitting-lemma}

We use the following Euclidean slicing result of Falconer~\cite{Fal80}, in the form of Chambers--Liokumovich~\cite[Theorem~5.2]{CL20}.

\begin{theorem}[Falconer]\label{thm:falconer}
    There exists a constant $C(n)$ so that the following is true. Let $U \subset \R^{n + 1}$ be a nonempty bounded open set with smooth boundary. There exists a line $l \subset \R^{n + 1}$ so that the projection $p_l$ onto $l$ satisfies
    \begin{equation*}
        \mathcal{H}^n(U\cap p^{-1}_l(t)) < C(n)\,\mathcal{H}^{n + 1}(U)^{\frac{n}{n + 1}}
    \end{equation*}
    for all $t \in l$. Moreover, we can assume that $p_l$ restricted to $\partial U$ is a Morse function.
\end{theorem}
\begin{lemma}[Interpolation between two separated faces]\label{lem:ring-interpolation}
Suppose $A,B$ are bounded smooth open sets with $\overline A\subset B$, and put $R=\overline B\setminus A$. Let $h$ be a smooth Morse function on a neighborhood of $R$, in general position on the physical boundary, both relative faces, and their edges. For any finite list of smooth weights $0\leq\psi\leq1$, including $1$, and any $\eta>0$, there is a nested family from $A$ to $B$ such that at parameter $t$ its weighted area is bounded by
\[
 \int_{\{h=t\}\cap R}\psi\,d\mathcal H^n+
 \int_{\partial_I A\cap\{h\geq t\}}\psi\,d\mathcal H^n+
 \int_{\partial_I B\cap\{h\leq t\}}\psi\,d\mathcal H^n+\eta .
\]
Here the interval ranges from a value below $\min_R h$ to a value above $\max_R h$. Empty faces are allowed.
\end{lemma}
\begin{proof}
The estimate of Lemma~\ref{lem:morse-foliation-1} also holds with the same weight on all three areas. On a collar of sufficiently small width the weight differs from its value at the projection by its modulus of continuity, and the joining strip contributes at most its unweighted area. The choices work simultaneously for finitely many weights. Apply this construction first to $h$ on $R$, pulling the last level onto $\partial B$ above $\max h$. Write $u$ for the output. Apply it to $-u$ at the other face $\partial A$ with terminal value above $\max(-u)$. Choose disjoint collars. Near the second face $u=h$, so its added term at the reversed parameter $t$ is the stated integral over $\partial_I A\cap\{h\geq t\}$. Negating again gives the desired levels. Extensions across the two regular faces, as in Lemma~\ref{lem:extension}, give the sublevels on $M$. Each construction uses half the error budget. For $A=\varnothing$ the first construction alone suffices; if $B$ is the whole compact ambient manifold omit the first modification and run the second at $\partial A$. Constant empty or full families are obtained at levels outside the range.
\end{proof}

\begin{lemma}[Splitting estimate]\label{lem:existence-nested-between-sets}
Let $A\subset B$ be bounded smooth open sets and $D=B\setminus\overline A$. Assume $\overline D$ lies in a chart of bilipschitz constant $K$ taking values in Euclidean space or a Euclidean half-space. Suppose $\partial D$ has zero $(n+1)$-volume. For arbitrarily close smooth inward parallel sets $A^-$ of $A$ there is a nested family from $A^-$ to $B$ of height at most
\[
 \Per(A)+\Per(D)+C(n)K^{2n}|D|^{n/(n+1)}+\eta ,
\]
Here $|D|$ denotes the volume of $D$ and $\eta>0$ is arbitrary.
\end{lemma}
\begin{proof}
Cover the image of $\overline D$ in the chart by a bounded smooth Euclidean open set of volume at most $K^{n+1}|D|+\alpha$, with $\alpha>0$ arbitrary. At a physical face the open set may extend into the other half-space. Apply Theorem~\ref{thm:falconer} to this enlargement. With slightly more slack the projection direction may be chosen generic on the relevant faces: a small rotation takes the slices of the original compact set into slices of the enlarged open set after inverse rotation, using its positive buffer. Extend the coordinate height smoothly off a neighborhood of $\overline D$, generically on the compact region where it is needed. The pullback of a slice costs a further factor $K^n$. This accounts for both powers of $K^n$.

Apply Lemma~\ref{lem:ring-interpolation} between $A^-$ and $B$, writing $h$ for this height. Outside $\overline D$ the extra region is in a shrinking collar of $\partial A$. The areas of the $h$-levels in that collar tend uniformly to zero, by varifold continuity on a compact band and $\mathcal H^n(\{h=t\}\cap\partial A)=0$ for every $t$. The same argument, or convergence of the parallel graphs, gives uniform convergence of the areas of the truncated inner faces to those for $\partial A$. Parallel levels may be perturbed generically, with smaller errors, to ensure general position. As measures in the relative convention, $|D\mathbf1_B|\leq |D\mathbf1_A|+|D\mathbf1_D|$ because $\mathbf1_B=\mathbf1_A+\mathbf1_D$ almost everywhere. Thus the two truncated face terms together are at most $\Per(A)+\Per(D)+o(1)$, since no level carries positive $\partial A$ area. Choosing first $\alpha$, then the inward displacement and interpolation error sufficiently small proves the claim. If $D$ is empty the ordinary parallel collar suffices.
\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Nested Sweepouts}\label{ch:nested-sweepout}

We first replace the continuous path of fillings by finitely many monotone pieces, controlling both total area and area near a prescribed compact set. The extension lemma then permits us to join increasing pieces at common smooth fillings. This gives the following relative version of the nested replacement of Chambers--Liokumovich~\cite[\S6]{CL20}.

\begin{proposition}\label{prop:nested-sweepout}
Let $\{\Omega_t\}_{0\leq t\leq1}$ be a family of fillings supported in a common compact set and continuous in the sense of~\ref{sw:continuity}. Suppose its endpoints are open sets with smooth boundary and its height is $A$. For each $\eps>0$ there is a nested family $\{\widetilde\Omega_t\}_{0\leq t\leq1}$ of height at most $A+\eps$ with $\widetilde\Omega_0\subset\Omega_0$ and $\Omega_1\subset\widetilde\Omega_1$. In particular $W_{\mathrm{nest}}(U)=W(U)$.
\end{proposition}

\subsection{Preliminary modification}

\begin{lemma}[Preliminary modification]\label{lem:preliminary-modification}
Given a family as in Proposition~\ref{prop:nested-sweepout}, let $C$ be compact, $\sigma,\eta>0$, and $S$ be a compact smooth relative hypersurface. There is a family with the same endpoint fillings, consisting of finitely many nested pieces run forwards or backwards. For each new slice $\Gamma'$ there is a single original parameter $s$ with
\[
 \mathcal H^n(\Gamma')\leq \mathcal H^n(\Gamma_s)+\eta,\qquad
 \mathcal H^n(\Gamma'\cap C)\leq\mathcal H^n(\Gamma_s\cap N_\sigma(C))+\eta .
\]
The interior junctions may be taken transverse to $S$. On the open parameter interval every slice gives $S$ zero $n$-area, and regular times transverse to $S$ are dense on each nonconstant piece.
\end{lemma}
\begin{proof}
Choose a smooth cutoff $0\leq\psi\leq1$ equal to one on $C$ and supported in $N_\sigma(C)$. Write $\mu_t=\|\partial_I\Omega_t\|$. We control the integrals against both $1$ and $\psi$. Fix $\beta>0$, to be taken below $\eta/100$. Cover a compact neighborhood of all fillings by the concentric half-radius subballs of finitely many coordinate balls $B_i$, $1\leq i\leq k$, in interior charts or boundary-centered half-charts. The charts can be taken with distortion at most two. Choose their radii so small that every $\mu_t$ assigns less than $\beta$ to each doubled ball, and the $n$-area of any coordinate plane in a doubled ball is less than $\beta$. Uniform smallness follows from compactness of the support and parameter interval and the absence of atoms, as in Lemma~\ref{lem:sweepout-consequences}.

Fix a reference time $s$. In each ball choose an intermediate radius between half and full radius whose coordinate sphere is $\mu_s$-null. Around the chosen radii take small open bands such that the union of their closed spherical shells has $\mu_s$-mass less than $\beta/(10k)$. The ordered balls at the reference radii partition the covered region into the disjoint cells assigned to the first ball containing each point. Their boundaries are $\mu_s$-null. By weak continuity and compact-set upper semicontinuity, for all times sufficiently close to $s$ and both weights, integrals over each reference cell differ from those at $s$ by less than $\beta/(10k)$, and the total shell mass is less than $\beta/(5k)$. Varying any radii within the bands changes a cell only in the shells. Thus for either weight the sum of the errors over all cells is less than $\beta$. These strict estimates persist for sufficiently close smooth approximations of the time slices.

Choose a finite parameter subdivision fine enough that each pair of adjacent samples lies in one such time neighborhood. This is possible by a Lebesgue number after taking a finite subcover. By further subdividing and using $L^1$ continuity, the volume difference of each adjacent pair can be made arbitrarily small relative to the least band width and $1/k$ for this finite subcover. Replace the finitely many interior samples by smooth domains strictly approximating them in relative BV, keeping the endpoint sets fixed. The construction in Lemma~\ref{lem:smooth-obstacles} without obstacles gives such domains. Strict BV convergence gives weak convergence of the perimeter measures by lower semicontinuity and convergence of total mass. A small ambient perturbation puts successive smooth faces in transverse position on both strata and puts each interior sample in general position with respect to $S$. Use at least one interior sample between the prescribed endpoints. All the strict bounds above persist.

Denote an adjacent pair of smooth samples by $E,F$. By coarea applied to $E\triangle F$, choose one radius in each prescribed band so that the total $n$-area of the cutting spheres inside $E\triangle F$ is less than $\beta$. Here the coordinate radius has Lipschitz constant at most two and the volume tolerance was chosen before sampling. The radii may also be chosen transverse to all earlier faces and their intersections. Let $G_i$ agree with $F$ on the first $i$ balls and with $E$ elsewhere, as sets up to volume zero. Then $G_0=E$ and $G_k=F$. Insert $H_i=G_{i-1}\cap G_i$ between consecutive sets. Write $B_i'$ for the ball with the selected radius. Both changes are confined to $B_i'$ (Figure~\ref{fig:2670}). For either weight $w=1,\psi$,
\[
 \int w\,d\|\partial_I G_i\|\leq\int w\,d\mu_s+3\beta .
\]
Indeed the open cells contribute the appropriate samples' boundary measures and the new faces on the cutting spheres contribute at most $\beta$. The two sample measures in any active ball are each at most $2\beta$ after approximation. Each of the three boundaries of $G_{i-1},H_i,G_i$ in that ball therefore has area at most $5\beta$: its faces lie in the two sample faces or in the cutting spheres on the symmetric difference.

        \begin{figure}[htbp]
            \centering
            \begin{tikzpicture}[scale=0.5]
              % Curve definitions (shared across panels):
              % Gamma_sj upper: (0.5,9) .. controls (0.8,7) and (1.8,5.5) .. (2.5,4.5)
              % Gamma_sj lower: (2.5,4.5) .. controls (3.2,3.5) and (3.8,1.5) .. (3.5,0)
              % Gamma_sj+1 upper: (3.5,9) .. controls (3.2,7) and (3,5.5) .. (2.5,4.5)
              % Gamma_sj+1 lower: (2.5,4.5) .. controls (1.8,3.5) and (0.2,1.5) .. (0.5,0)
              % B_1': circle at (2.5,4.5), radius 1.3

              % === PANEL 1: Omega_{s_j^0}' ===

              % Fill E{\setminus}F (peach)
              \fill[fillA]
                (0.5,9) .. controls (0.8,7) and (1.8,5.5) .. (2.5,4.5)
                .. controls (3,5.5) and (3.2,7) .. (3.5,9) -- cycle;

              % Fill F{\setminus}E (sage green)
              \fill[fillB]
                (2.5,4.5) .. controls (1.8,3.5) and (0.2,1.5) .. (0.5,0)
                -- (3.5,0) .. controls (3.8,1.5) and (3.2,3.5) .. (2.5,4.5) -- cycle;

              % Hatching for interior of Omega_{s_j^0}'
              \fill[pattern=north east lines, pattern color=hatchcol]
                (0.5,9) .. controls (0.8,7) and (1.8,5.5) .. (2.5,4.5)
                .. controls (3.2,3.5) and (3.8,1.5) .. (3.5,0)
                -- (5,0) -- (5,9) -- cycle;

              % Draw Gamma_sj (red)
              \draw[very thick, bindA]
                (0.5,9) .. controls (0.8,7) and (1.8,5.5) .. (2.5,4.5)
                .. controls (3.2,3.5) and (3.8,1.5) .. (3.5,0);

              % Draw Gamma_sj+1 (dark green)
              \draw[very thick, bindB]
                (3.5,9) .. controls (3.2,7) and (3,5.5) .. (2.5,4.5)
                .. controls (1.8,3.5) and (0.2,1.5) .. (0.5,0);

              % Circle B_1'
              \draw[thick, black] (2.5,4.5) circle (1.3);

              % Blue highlight on Gamma_sj (top layer)
              \draw[line width=2pt, hlcol]
                (0.5,9) .. controls (0.8,7) and (1.8,5.5) .. (2.5,4.5)
                .. controls (3.2,3.5) and (3.8,1.5) .. (3.5,0);

              % Labels
              \node[bindA] at (1.8,7) {\large $E{\setminus}F$};
              \node[bindB] at (2,2) {\large $F{\setminus}E$};
              \node[bindA, left] at (0.3,8.5) {$\partial E$};
              \node[bindB, left] at (0.3,0.5) {$\partial F$};
              \node[black, left] at (1.2,5) {$B_1'$};
              \node[hlcol, below] at (2,-0.3) {\large $G_0$};

              % === PANEL 2: Omega_{s_j^1}' (remove B_1' cap E{\setminus}F) ===
              \begin{scope}[xshift=7cm]

              % Fill E{\setminus}F (peach)
              \fill[fillA]
                (0.5,9) .. controls (0.8,7) and (1.8,5.5) .. (2.5,4.5)
                .. controls (3,5.5) and (3.2,7) .. (3.5,9) -- cycle;

              % Fill F{\setminus}E (sage green)
              \fill[fillB]
                (2.5,4.5) .. controls (1.8,3.5) and (0.2,1.5) .. (0.5,0)
                -- (3.5,0) .. controls (3.8,1.5) and (3.2,3.5) .. (2.5,4.5) -- cycle;

              % Hatching for interior of Omega_{s_j^1}' (right of Gamma_sj)
              \fill[pattern=north east lines, pattern color=hatchcol]
                (0.5,9) .. controls (0.8,7) and (1.8,5.5) .. (2.5,4.5)
                .. controls (3.2,3.5) and (3.8,1.5) .. (3.5,0)
                -- (5,0) -- (5,9) -- cycle;
              % Remove hatching from B_1' cap E{\setminus}F
              \begin{scope}
                \clip (2.5,4.5) circle (1.3);
                \fill[white]
                  (0.5,9) .. controls (0.8,7) and (1.8,5.5) .. (2.5,4.5)
                  .. controls (3,5.5) and (3.2,7) .. (3.5,9) -- cycle;
                \fill[fillA]
                  (0.5,9) .. controls (0.8,7) and (1.8,5.5) .. (2.5,4.5)
                  .. controls (3,5.5) and (3.2,7) .. (3.5,9) -- cycle;
              \end{scope}

              % Draw Gamma_sj (red)
              \draw[very thick, bindA]
                (0.5,9) .. controls (0.8,7) and (1.8,5.5) .. (2.5,4.5)
                .. controls (3.2,3.5) and (3.8,1.5) .. (3.5,0);

              % Draw Gamma_sj+1 (dark green)
              \draw[very thick, bindB]
                (3.5,9) .. controls (3.2,7) and (3,5.5) .. (2.5,4.5)
                .. controls (1.8,3.5) and (0.2,1.5) .. (0.5,0);

              % Circle B_1'
              \draw[thick, black] (2.5,4.5) circle (1.3);

              % Blue highlights (top layer)
              % Gamma_sj outside circle
              \begin{scope}
                \pgfseteorule
                \clip (-1,-1) rectangle (5,10) (2.5,4.5) circle (1.3);
                \draw[line width=2pt, hlcol]
                  (0.5,9) .. controls (0.8,7) and (1.8,5.5) .. (2.5,4.5)
                  .. controls (3.2,3.5) and (3.8,1.5) .. (3.5,0);
              \end{scope}
              % Arc of B_1' inside E{\setminus}F
              \draw[line width=2pt, hlcol]
                (2.92,5.73) arc (71:123:1.3);
              % Upper green curve inside circle
              \begin{scope}
                \clip (2.5,4.5) circle (1.3);
                \draw[line width=2pt, hlcol]
                  (3.5,9) .. controls (3.2,7) and (3,5.5) .. (2.5,4.5);
              \end{scope}
              % Lower red curve inside circle
              \begin{scope}
                \clip (2.5,4.5) circle (1.3);
                \draw[line width=2pt, hlcol]
                  (2.5,4.5) .. controls (3.2,3.5) and (3.8,1.5) .. (3.5,0);
              \end{scope}

              % Labels
              \node[bindA] at (1.8,7) {\large $E{\setminus}F$};
              \node[bindB] at (2,2) {\large $F{\setminus}E$};
              \node[bindA, left] at (0.3,8.5) {$\partial E$};
              \node[bindB, left] at (0.3,0.5) {$\partial F$};
              \node[black, left] at (1.2,5) {$B_1'$};
              \node[hlcol, below] at (2,-0.3) {\large $H_1$};

              \end{scope}

              % === PANEL 3: Omega_{s_j^2}' (add B_1' cap F{\setminus}E) ===
              \begin{scope}[xshift=14cm]

              % Fill E{\setminus}F (peach)
              \fill[fillA]
                (0.5,9) .. controls (0.8,7) and (1.8,5.5) .. (2.5,4.5)
                .. controls (3,5.5) and (3.2,7) .. (3.5,9) -- cycle;

              % Fill F{\setminus}E (sage green)
              \fill[fillB]
                (2.5,4.5) .. controls (1.8,3.5) and (0.2,1.5) .. (0.5,0)
                -- (3.5,0) .. controls (3.8,1.5) and (3.2,3.5) .. (2.5,4.5) -- cycle;

              % Hatching for interior of Omega_{s_j^2}' (right of Gamma_sj)
              \fill[pattern=north east lines, pattern color=hatchcol]
                (0.5,9) .. controls (0.8,7) and (1.8,5.5) .. (2.5,4.5)
                .. controls (3.2,3.5) and (3.8,1.5) .. (3.5,0)
                -- (5,0) -- (5,9) -- cycle;
              % Remove hatching from B_1' cap E{\setminus}F
              \begin{scope}
                \clip (2.5,4.5) circle (1.3);
                \fill[white]
                  (0.5,9) .. controls (0.8,7) and (1.8,5.5) .. (2.5,4.5)
                  .. controls (3,5.5) and (3.2,7) .. (3.5,9) -- cycle;
                \fill[fillA]
                  (0.5,9) .. controls (0.8,7) and (1.8,5.5) .. (2.5,4.5)
                  .. controls (3,5.5) and (3.2,7) .. (3.5,9) -- cycle;
              \end{scope}
              % Add hatching in B_1' cap F{\setminus}E
              \begin{scope}
                \clip (2.5,4.5) circle (1.3);
                \fill[pattern=north east lines, pattern color=hatchcol]
                  (2.5,4.5) .. controls (1.8,3.5) and (0.2,1.5) .. (0.5,0)
                  -- (3.5,0) .. controls (3.8,1.5) and (3.2,3.5) .. (2.5,4.5) -- cycle;
              \end{scope}

              % Draw Gamma_sj (red)
              \draw[very thick, bindA]
                (0.5,9) .. controls (0.8,7) and (1.8,5.5) .. (2.5,4.5)
                .. controls (3.2,3.5) and (3.8,1.5) .. (3.5,0);

              % Draw Gamma_sj+1 (dark green)
              \draw[very thick, bindB]
                (3.5,9) .. controls (3.2,7) and (3,5.5) .. (2.5,4.5)
                .. controls (1.8,3.5) and (0.2,1.5) .. (0.5,0);

              % Circle B_1'
              \draw[thick, black] (2.5,4.5) circle (1.3);

              % Blue highlights (top layer)
              % Gamma_sj outside circle
              \begin{scope}
                \pgfseteorule
                \clip (-1,-1) rectangle (5,10) (2.5,4.5) circle (1.3);
                \draw[line width=2pt, hlcol]
                  (0.5,9) .. controls (0.8,7) and (1.8,5.5) .. (2.5,4.5)
                  .. controls (3.2,3.5) and (3.8,1.5) .. (3.5,0);
              \end{scope}
              % Arc of B_1' inside E{\setminus}F
              \draw[line width=2pt, hlcol]
                (2.92,5.73) arc (71:123:1.3);
              % Upper green curve inside circle
              \begin{scope}
                \clip (2.5,4.5) circle (1.3);
                \draw[line width=2pt, hlcol]
                  (3.5,9) .. controls (3.2,7) and (3,5.5) .. (2.5,4.5);
              \end{scope}
              % Lower green curve inside circle
              \begin{scope}
                \clip (2.5,4.5) circle (1.3);
                \draw[line width=2pt, hlcol]
                  (2.5,4.5) .. controls (1.8,3.5) and (0.2,1.5) .. (0.5,0);
              \end{scope}
              % Arc of B_1' inside F{\setminus}E
              \draw[line width=2pt, hlcol]
                (1.75,3.44) arc (235:297:1.3);

              % Labels
              \node[bindA] at (1.8,7) {\large $E{\setminus}F$};
              \node[bindB] at (2,2) {\large $F{\setminus}E$};
              \node[bindA, left] at (0.3,8.5) {$\partial E$};
              \node[bindB, left] at (0.3,0.5) {$\partial F$};
              \node[black, left] at (1.2,5) {$B_1'$};
              \node[hlcol, below] at (2,-0.3) {\large $G_1$};

              \end{scope}
            \end{tikzpicture}
            \caption{The first ball replacement for two successive smooth fillings $E$ and $F$. Starting from $G_0=E$ (left), remove $B_1'\cap(E\setminus F)$ to obtain $H_1$ (middle), then add $B_1'\cap(F\setminus E)$ to obtain $G_1$ (right). Thus $G_1$ agrees with $F$ in $B_1'$ and with $E$ outside.}
            \label{fig:2670}
        \end{figure}

Approximate each $H_i$ from the inside and each intermediate $G_i$ from the outside by smooth sets. Keep $E$ and $F$ fixed and use the same approximation on both sides of each junction. The smoothed lower set has closure in each neighboring upper set. We choose these approximations to converge in volume and relative perimeter and to agree with the original sets outside shrinking neighborhoods of their faces.

To see that these choices are possible, use regular open representatives for the finite unions and intersections defining the sets. Away from the edges their faces admit smooth parallel approximations. In a transverse corner chart, rounding at scale $r$ over a stratum of codimension $d\geq 2$ contributes $O(r^{d-1})$ area per unit stratum area. The same estimate holds in a half-chart at the physical boundary. At multiple crossings take $K$ to be the region being approximated. For an outer approximation use the distance to $\overline K$, and for an inner one the distance to its complement. On either side the layer of thickness $r$ has volume $r\Per(K)+O(r^2)$. Normal coordinates give the leading term along the faces, and transversality bounds the volume within distance $O(r)$ of the edges by $O(r^2)$. Smooth the distance on a compact collar to uniform error $o(r^2)$ with gradient bound $1+o(1)$ in charts of shrinking distortion. Coarea on $(r^2,r)$ and lower semicontinuity give regular levels on the required side with perimeter tending to $\Per(K)$. Choose values regular on the wall as well. Small perturbations within the strict inclusions put the interior junctions in transverse position with respect to $S$.

For one transition write $H\subset G$ for the two sets before smoothing. Choose $h$ to agree with a generic linear coordinate on the active ball $B_i'$ and extend it over the common compact support. Perturb it to be Morse and in general position on the faces. On the ball the perturbed levels are graphs of area at most $2\beta$. Every level of $h$ has zero $n$-area on the original faces. By countable transversality we can also impose general position on a sequence of approximating faces.

Apply Lemma~\ref{lem:ring-interpolation} to the smoothed sets, reversing the parameter on a decreasing piece. For $w=1$ or $w=\psi$, the two weighted face integrals converge uniformly in the level parameter to those on the original faces. Indeed the weighted perimeter measures converge weakly, and their limiting distributions under $h$ have no atoms. Outside $\overline{B_i'}$ the faces of $H$ and $G$ coincide, so their complementary truncated portions contribute exactly the weighted perimeter of $G$ there. Inside $\overline{B_i'}$ the two faces together contribute at most $10\beta$, including the cuts on the sphere. The moving level contributes at most $2\beta$ in $B_i'$. Outside this ball it lies in a shrinking neighborhood of the original faces. Its area there tends uniformly to zero by varifold continuity of the levels on a compact band, since each level gives the faces zero area.

The bound for $G$ was $\int w\,d\mu_s+3\beta$. Taking the smoothing and interpolation errors below $\beta$ each therefore bounds every new slice in this transition by $\int w\,d\mu_s+20\beta$ for each of the two weights. Both estimates use the original parameter $s$ chosen before the balls were cut.

Finally perturb the defining function of each piece in the open band between its endpoint levels so its restriction to $S$ is Morse there. Relative transversality gives such perturbations with arbitrarily small $C^2$ norm, flat at the two endpoint faces. The global bound for each of the two weights persists by uniform Morse-level area continuity. Thus every non-endpoint level in the band gives $S$ zero area, including critical levels. Sard's theorem on the strata gives the density assertion. All junction fillings match exactly. Taking $21\beta<\eta$ proves both estimates.
\end{proof}

\begin{lemma}[Connecting nearby endpoint fillings]\label{lem:endpoint-connector}
Let $X$ be a compact smooth manifold with boundary. If $E_i\to E$ in the topology of $L^1$ convergence of the fillings and varifold convergence of their relative boundaries, then there are continuous paths in that topology from $E$ to $E_i$ of maximal perimeter at most $\Per(E)+o(1)$.
\end{lemma}
\begin{proof}
For two smooth samples tending to the same $E$, use the two-sample construction in the preceding proof with reference measure $|\partial_I E|$ and weight one. For a fixed tolerance the cover, the null spheres and the bands are chosen for $E$ first. The volume and measure estimates then hold for any two sufficiently close samples. No preexisting path between the samples is used. A small preliminary isotopy of one sample, joined back by its inverse, gives the required transverse position. The paths can also be kept arbitrarily close in $L^1$ to $E$: the raw intermediate fillings lie between the intersection and the union of the samples, the finitely many approximating domains can be taken arbitrarily close in volume, and each interpolation lies between its two endpoints.

For a nonsmooth endpoint take smooth strict BV approximations by the reflection and coarea construction in Lemma~\ref{lem:smooth-obstacles}. They converge also as boundary varifolds: the distributional derivatives converge weakly with convergence of their total variations, hence their unoriented tangent-plane measures converge by the continuity theorem for strict BV convergence (in charts apply it to continuous even functions of the unit polar vector). No boundary mass is lost because the relative total masses converge to the interior perimeter. Join consecutive approximations on intervals accumulating at the endpoint, choosing the approximations sufficiently close at each step for tolerances tending to zero. Their maximal excesses tend to zero and their fillings converge uniformly in $L^1$ to that endpoint. Lower semicontinuity then gives strict BV convergence for every sequence of such intermediate slices approaching the endpoint, hence varifold continuity there as well. Use this construction at both ends of the first smooth two-sample path. For each tolerance it applies to all sufficiently large $i$; decreasing the tolerances diagonally gives the assertion.
\end{proof}

\subsection{Local monotonization}\label{sec:local-monotonization}
Apply the preliminary modification with a fraction of the allowed height error. On an increasing piece take the piece itself. On a decreasing piece from $E$ to $F\subset E$, use an increasing thin adapted collar ending at $F$ and starting strictly inside it; if $F$ is empty or is the entire compact ambient manifold use the constant family given by levels outside the range of an exhaustion. Its height is at most $\Per(F)$ plus an arbitrarily small error. Each increasing family so obtained starts in the original initial filling on its piece and ends in a superset of the original final filling. Slightly extend each regular parameter interval at both ends. Sublevels at the new initial time are compactly contained in the old initial filling, and the new final filling contains the closure of the old final one. Heights change by arbitrarily little. In particular, for successive families $a,b$ we have $\overline{\Omega_0^b}\subset\Omega_1^a$.

\subsection{Gluing nested families}
\begin{proposition}\label{prop:gluing-two-nested}
If two nested families $a,b$ have heights at most $A$ and $\overline{\Omega_0^b}\subset\Omega_1^a$, then for every $\eta>0$ a nested family of height at most $A+\eta$ starts in $\Omega_0^a$ and ends in a superset of $\Omega_1^b$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:smooth-obstacles}, choose a smooth $G$ between these obstacles with perimeter within $\eta/8$ of their finite-perimeter infimum. Every competitor between $G$ and $\Omega_1^a$, and every competitor between $\Omega_0^b$ and $G$, belongs to this same obstacle class. Apply Lemma~\ref{lem:extension} I to $a$ and II to $b$, each with tolerance $\eta/2$. Their new filling at the common endpoint is exactly $G$. If $G$ is empty or full, the piece on the empty or full side is constant and can be dropped. Glue the defining functions at this regular face with the remaining $\eta/2$ of height error as in Definition~\ref{def:nested-sweepout}.
\end{proof}

For Proposition~\ref{prop:nested-sweepout} first use height error less than $\eps/2$ in the preliminary modification, collars and interval extensions together. If there are $N$ pieces, use $\eta=\eps/(2N)$ at each gluing. The final filling of each glued family contains the preceding final filling, so the compact containment required at the next junction persists. At most $N-1$ gluings give the stated height and the two exterior endpoint inclusions. Taking infima over sweepouts gives the width identity.

\section{No Escape to Infinity}\label{ch:no-escape-to-infinity}

A good sweepout must reach the good width of $U$, and a slice that bisects $U$ must have positive relative perimeter in $U$. These observations can give different parameter values. Following Chambers--Liokumovich~\cite[\S7]{CL20}, we show that one slice satisfies both a width bound and a local area bound. The argument counts only the interior faces created by cutting and pasting.

\begin{proposition}\label{prop:non-escape}
    For every good set $U$ there exists a constant $\eps(U) > 0$, depending only on $U$, such that every good sweepout $\br{\Omega_t}$ of $U$ has a slice $\Gamma_{t'}$, $t' \in [0, 1]$, with
    \begin{equation*}
        \mathcal{H}^n(\Gamma_{t'}) \geq W_{\mathrm{good}}(U)
        \qquad\text{and}\qquad
        \mathcal{H}^n(\Gamma_{t'}\cap \overline{U}) \geq \eps(U).
    \end{equation*}
\end{proposition}

Throughout this section, fix a good set $U$ and write $P_U=\Per(U)=\mathbf M(\partial_I U)>0$ and $\omega=W_{\mathrm{good}}(U)$. Proposition~\ref{prop:width-inequalities} and Definition~\ref{def:good-set} give
\begin{equation}\label{eq:width-chain}
    \omega = W(U) \geq W_\partial(U) \geq 10\,P_U.
\end{equation}
The proof of Proposition~\ref{prop:non-escape} is by contradiction: assuming that every slice of area at least $\omega$ has little area in $\overline{U}$, we use the nested sweepouts of Section~\ref{ch:nested-sweepout} to construct a good sweepout of $U$ all of whose slices have area strictly less than $\omega$.

\subsection{Constants attached to a good set}

The first ingredient provides the constant $\eps(U)$ together with two auxiliary constants, and allows us to push a set which occupies very little (or almost all) of the volume of $U$ entirely out of (respectively, over) $U$, with controlled area.

\begin{lemma}\label{lem:nested-sweepout-small-intersection}
    There exist constants $\eps = \eps(U) > 0$, $\eps_0 = \eps_0(U) > 0$ and $\eps_1 = \eps_1(U) > 0$, with $\eps_0 < \frac14\mathcal{H}^{n+1}(U)$, such that the following holds.
    \begin{enumerate}
        \item[(1)] $\max\br{\eps, \eps_1} < P_U/10$.
        \item[(2)] If $\Omega' \subset M$ is a Caccioppoli set with $\eps_0 \leq \mathcal{H}^{n+1}(\Omega'\cap U) \leq \mathcal{H}^{n+1}(U) - \eps_0$, then $\mathbf{M}(\partial_I\Omega'\llcorner U) > 2\eps$.
        \item[(3)] Let $\Omega'$ be a bounded open set with smooth boundary.
        \begin{enumerate}
            \item[(A)] If $\mathcal{H}^{n+1}(\Omega'\cap U) < 2\eps_0$, then there exists a family of open sets $\br{\Xi_t}_{t\in[0,1]}$, continuous in the sense of~\ref{sw:continuity}, such that $\Xi_0 = \Omega'$, $\Xi_1$ has smooth boundary, $\Xi_1\cap U = \varnothing$, and for all $t\in[0,1]$
            \begin{equation*}
                \Xi_t\,\triangle\,\Omega' \subset N_{\eps_1}(U),
                \qquad
                \mathbf{M}(\partial_I\Xi_t) < \mathbf{M}(\partial_I\Omega') + P_U + \eps_1.
            \end{equation*}
            \item[(B)] If $\mathcal{H}^{n+1}(\Omega'\cap U) > \mathcal{H}^{n+1}(U) - 2\eps_0$, then there exists a family $\br{\Xi_t}_{t\in[0,1]}$ with the same properties, except that $\Xi_1\cap U = \varnothing$ is replaced by $U \subset \Xi_1$.
        \end{enumerate}
    \end{enumerate}
\end{lemma}
\begin{proof}
    We choose the constants in the order $\eps_1$, $\eps_0$, $\eps$. Fix any $\eps_1 \in (0, P_U/10)$.

    \smallskip\noindent\emph{Choice of the cover and of $\eps_0$.} Cover a fixed compact neighborhood of $\overline U$ by smaller concentric halves of finitely many coordinate balls $B_i$ of radii $r_i$ in interior charts or boundary-centered half-balls in boundary charts. Use charts with bilipschitz constants at most two. Take the radii small enough that every affine hyperplane cuts each chart ball in $n$-area less than $\eps_1/10$ in the Riemannian metric. Let $k$ be the number of balls and choose
    \begin{equation}\label{eq:value-of-eps0}
       0<\eps_0<\min\{\mathcal H^{n+1}(U)/8,\ \eps_1\min_i r_i/(100k)\}.
    \end{equation}

    \smallskip\noindent\emph{Choice of $\eps$ and proof of \textup{(1)} and \textup{(2)}.} Since $U$ is bounded and connected with smooth boundary, the relative isoperimetric inequality (Lemma~\ref{lem:relative-isoperimetric}) applies to $U$. Set
    \[
    \eps := \min\Bigl\{ \tfrac{1}{4}\, c(U)^{-1} \eps_0^{\frac{n}{n+1}},\ \tfrac{1}{20}\,P_U \Bigr\}.
    \]
    Then (1) holds. If $\eps_0 \leq \mathcal{H}^{n+1}(\Omega'\cap U) \leq \mathcal{H}^{n+1}(U) - \eps_0$, then $\min\bigl\{\mathcal{H}^{n+1}(\Omega'\cap U),\ \mathcal{H}^{n+1}(U\setminus\Omega')\bigr\} \geq \eps_0$, and Lemma~\ref{lem:relative-isoperimetric} gives
    \[
    \mathbf{M}(\partial_I\Omega'\llcorner U) \;\geq\; c(U)^{-1} \eps_0^{\frac{n}{n+1}} \;\geq\; 4\eps \;>\; 2\eps,
    \]
    which is (2).

    \smallskip\noindent\emph{Proof of (3).} Use the adapted collar to take a slightly larger smooth set $U^+$ containing $\overline U$ and contained in $N_{\eps_1/2}(U)$ and in the covered neighborhood. Choose its boundary transverse to $\partial\Omega'$ on both strata, with $\Per(U^+)<\Per(U)+\eps_1/10$. The enlargement can be small enough that $D=\Omega'\cap U^+$ in case (A), or $D=U^+\setminus\overline{\Omega'}$ in case (B), still has volume less than $2\eps_0$. By coarea for the coordinate radius (of Lipschitz constant at most two), there are radii $\rho_i\in(r_i/2,r_i)$ such that the smaller balls $B_i'$ cover $\overline{U^+}$ and
\begin{equation}\label{eq:area-of-Bi}
 \sum_{i=1}^k\mathcal H^n(\partial B_i'\cap D\cap\operatorname{int}(M))<\eps_1/10 .
\end{equation}
Choose regular radii successively on the finitely many smooth strata already present. Put $W_i=\bigcup_{l\leq i}B_l'$ and $W_0=\varnothing$.
    During stage $i$ sweep $B_i'$ by parallel coordinate hyperplanes $\{h_i=t\}$. In the formula below the sublevel ranges from the empty set to all of $B_i'$. Set
\[
 Q_{i,t}=U^+\cap\bigl(W_{i-1}\cup(B_i'\cap\{h_i<t\})\bigr).
\]
Use $\Omega'\setminus Q_{i,t}$ in case (A) and $\Omega'\cup Q_{i,t}$ in case (B), up to null sets. All their interior boundary faces are portions of $\partial\Omega'$, $\partial U^+$, the cutting spheres inside $D$, or the one moving plane inside $B_i'$. Their total area is therefore at most $\Per(\Omega')+\Per(U)+3\eps_1/10$. Choose the direction of each plane so that its restrictions to the fixed faces have no level of positive $n$-measure. The indicator functions vary in $L^1$. The varifolds of the fixed faces vary continuously by dominated convergence. For the moving plane use translation in its coordinate chart and dominated convergence: its intersections with the boundaries of its truncating regions have zero $n$-measure at every level. Thus the stages join with continuity in the sense of~\ref{sw:continuity}. Figure~\ref{fig:2675} shows one of the cuts.

        \begin{figure}[tbp]
            \centering
            \begin{tikzpicture}[scale=0.7]
              % U region (pink/salmon, hill shape on the right)
              \fill[fillA]
                (2,0) .. controls (2,1.5) and (3,2.5) .. (4,3)
                .. controls (6,4) and (8,5) .. (10,4)
                .. controls (11,3.5) and (11,1) .. (11,0) -- cycle;

              % Omega' region (sage green, left block, semi-transparent so red shows through)
              \fill[fillB, fill opacity=0.5]
                (-1,0) -- (-1,6) -- (3,6)
                .. controls (3,5) and (3.5,4) .. (4,3)
                .. controls (4.5,2) and (5,1) .. (5,0) -- cycle;

              % Hatching: Omega' outside circle (left side of blue line)
              \begin{scope}
                \clip (-1,0) -- (-1,6) -- (3,6)
                  .. controls (3,5) and (3.5,4) .. (4,3)
                  .. controls (4.5,2) and (5,1) .. (5,0) -- cycle;
                \begin{scope}
                  \pgfseteorule
                  \clip (-2,-1) rectangle (12,7) (4,3) circle (1.2);
                  \fill[pattern=north east lines, pattern color=hatchcol]
                    (-2,-1) rectangle (12,7);
                \end{scope}
              \end{scope}

              % Hatching: inside circle, inside Omega', outside U
              \begin{scope}
                \clip (4,3) circle (1.2);
                \clip (-1,0) -- (-1,6) -- (3,6)
                  .. controls (3,5) and (3.5,4) .. (4,3)
                  .. controls (4.5,2) and (5,1) .. (5,0) -- cycle;
                \begin{scope}
                  \pgfseteorule
                  \clip (-2,-1) rectangle (12,7)
                    (2,0) .. controls (2,1.5) and (3,2.5) .. (4,3)
                    .. controls (6,4) and (8,5) .. (10,4)
                    .. controls (11,3.5) and (11,1) .. (11,0) -- cycle;
                  \fill[pattern=north east lines, pattern color=hatchcol]
                    (-2,-1) rectangle (12,7);
                \end{scope}
              \end{scope}

              % Boundary of U (red)
              \draw[very thick, bindA]
                (2,0) .. controls (2,1.5) and (3,2.5) .. (4,3)
                .. controls (6,4) and (8,5) .. (10,4)
                .. controls (11,3.5) and (11,1) .. (11,0);

              % Boundary of Omega' - lower part (green)
              \draw[very thick, bindB]
                (4,3) .. controls (4.5,2) and (5,1) .. (5,0);

              % Boundary of Omega' - upper part (blue, to intersection point)
              \draw[ultra thick, hlcol]
                (3,6) .. controls (3,5) and (3.5,4) .. (4,3);

              % Omega' lower part outside circle (blue overdraw)
              \begin{scope}
                \pgfseteorule
                \clip (-2,-1) rectangle (12,7) (4,3) circle (1.2);
                \draw[ultra thick, hlcol]
                  (4,3) .. controls (4.5,2) and (5,1) .. (5,0);
              \end{scope}

              % U boundary left part inside circle (blue)
              \begin{scope}
                \clip (4,3) circle (1.2);
                \draw[ultra thick, hlcol]
                  (2,0) .. controls (2,1.5) and (3,2.5) .. (4,3);
              \end{scope}

              % Circle B_1' (brown)
              \draw[thick, black] (4,3) circle (1.2);

              % Circle arc inside intersection of Omega' and U (blue)
              \begin{scope}
                \clip (2,0) .. controls (2,1.5) and (3,2.5) .. (4,3)
                  .. controls (6,4) and (8,5) .. (10,4)
                  .. controls (11,3.5) and (11,1) .. (11,0) -- cycle;
                \clip (-1,0) -- (-1,6) -- (3,6)
                  .. controls (3,5) and (3.5,4) .. (4,3)
                  .. controls (4.5,2) and (5,1) .. (5,0) -- cycle;
                \draw[ultra thick, hlcol] (4,3) circle (1.2);
              \end{scope}
              \node[black, above right] at (4.8,3.8) {$B_1'$};

              % Bottom line (partial M)
              \draw[very thick, black] (-1,0) -- (11,0);

              % Labels
              \node[bindB, font=\large] at (1.5,3.5) {$\Omega'$};
              \node[bindA, font=\large] at (7.5,3) {$U^+$};
              \node[hlcol, above] at (1.5,6) {$\Omega'\setminus(B_1'\cap U^+)$};
              \node[black, right] at (11,-0.4) {\color{black}$\partial M$};
            \end{tikzpicture}
            \caption{The first cut in case (A). Sweeping the ball $B_1'$ removes $\Omega'\cap B_1'\cap U^+$ from the filling. The new interior faces lie on the sphere and on the interior face of $U^+$.}
            \label{fig:2675}
        \end{figure}

The terminal set is $\Omega'\setminus\overline{U^+}$ or $\Omega'\cup U^+$ up to null sets. Its only possible corners are transverse intersections of $\partial\Omega'$ with $\partial U^+$. Round these inward in (A) or outward in (B), in an arbitrarily small neighborhood of the intersection. In local coordinates for the two transverse defining functions this replaces a planar right angle by a smooth arc of length $O(\lambda)$ at scale $\lambda$. The edge is compact of codimension two, including in half-charts at the physical boundary. The changed area is $O(\lambda)$ and the changed volume tends to zero. Varying the rounding scale from zero gives the required continuous last segment. It ends outside $U$ in (A) and contains $U$ in (B). The entire change of filling is supported in $N_{\eps_1}(U)$ and the remaining perimeter slack absorbs the rounding.
\end{proof}

\subsection{Regularization of a good sweepout}

For a sweepout $\br{\Omega_t}$ of $U$ we consider the two functions
\begin{equation*}
    a_U(t) := \mathcal{H}^n(\Gamma_t\cap U) = \Per(\Omega_t,U),
    \qquad
    v_U(t) := \mathcal{H}^{n+1}(\Omega_t\cap U),\qquad t\in[0,1].
\end{equation*}
By~\ref{sw:continuity}, $v_U$ is continuous with $v_U(0)=0$ and $v_U(1)=\mathcal{H}^{n+1}(U)$, while $a_U$ is lower semicontinuous (because $U$ is open) and is continuous at every $t$ with $\mathcal{H}^n(\Gamma_t\cap\partial U)=0$. Moreover $a_U(0)=a_U(1)=0$, since $\Omega_0$ and $\Omega_1$ are open with $\Omega_0\cap U=\varnothing$ and $U\subset\Omega_1$. The fillings $\Omega_t$ are Caccioppoli sets and the slices $\Gamma_t$ are their reduced interior boundaries. The next lemma replaces the middle of the sweepout by finitely many Morse pieces, with smooth slices at regular times. Its area estimates allow an additive $\eta$ and compare the new area in $\overline U$ with the old area in $N_\sigma(U)$ at the same comparison time.

\begin{lemma}[Regularization]\label{lem:regularized-sweepout}
    Let $\br{\Omega_t}$ be a good sweepout of $U$ and let $\eta>0$, $\sigma>0$. Then there exist a good sweepout $\br{\Omega_t'}$ of $U$ and $\theta\in(0,\frac12)$ such that:
    \begin{enumerate}
        \item[(a)] $\Omega_t'=\Omega_0$ for $t\in[0,\theta]$ and $\Omega_t'=\Omega_1$ for $t\in[1-\theta,1]$; on $[\theta,1-\theta]$ the family is piecewise nested, i.e.\ there is a partition of $[\theta,1-\theta]$ on each interval of which $\br{\Omega_t'}$ or its time reversal is a nested family; and $\mathcal{H}^n(\Gamma_t'\cap\partial U)=0$ for all $t\in(\theta,1-\theta)$;
        \item[(b)] for every $t\in[0,1]$ there exists $s\in[0,1]$ such that
        \begin{equation*}
            \mathcal{H}^n(\Gamma_t') \leq \mathcal{H}^n(\Gamma_s)+\eta
            \qquad\text{and}\qquad
            \mathcal{H}^n(\Gamma_t'\cap\overline U) \leq \mathcal{H}^n\bigl(\Gamma_s\cap N_\sigma(U)\bigr)+\eta.
        \end{equation*}
    \end{enumerate}
\end{lemma}
\begin{proof}
    Apply Lemma~\ref{lem:preliminary-modification} to $\br{\Omega_t}$ with tolerance $\eta$, $C=\overline U$, the given $\sigma$, and $S=\partial U$, and denote the resulting family by $\br{\Omega_t''}_{t\in[0,1]}$. It is piecewise nested, $\Omega_0''=\Omega_0$, $\Omega_1''=\Omega_1$, its two estimates give (b), and $\mathcal{H}^n(\Gamma_t''\cap\partial U)=0$ for $t\in(0,1)$. Fix $\theta\in(0,\frac12)$ and let $\Omega_t':=\Omega_0$ on $[0,\theta]$, $\Omega_t':=\Omega_1$ on $[1-\theta,1]$, and $\Omega'_t:=\Omega''_{(t-\theta)/(1-2\theta)}$ on $[\theta,1-\theta]$. This is a sweepout of $U$, and it is good because it is constant near $t=0$ and $t=1$ and $\Per(\Omega_0),\Per(\Omega_1)\leq 5\,P_U$. Property~(b) holds on the two constant intervals with $s=0$ and $s=1$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:non-escape}}

Let $\eps=\eps(U)$, $\eps_0$, $\eps_1$ be the constants of Lemma~\ref{lem:nested-sweepout-small-intersection}, and suppose that Proposition~\ref{prop:non-escape} fails for this $\eps$: there is a good sweepout $\br{\Omega_t^\flat}$ of $U$, with slices $\Gamma_t^\flat$, such that
\begin{equation}\label{eq:contradiction-hyp}
    \mathcal{H}^n(\Gamma_t^\flat) \geq \omega \quad\Longrightarrow\quad \mathcal{H}^n(\Gamma_t^\flat\cap \overline{U}) < \eps .
\end{equation}
We shall construct a good sweepout of $U$ whose slices all have area at most $\omega-\delta$ for some $\delta>0$, contradicting the definition of $\omega$. The construction occupies Steps~0--6 below.

\medskip\noindent\textbf{Step 0: a tolerance version of~\eqref{eq:contradiction-hyp}.}
We claim that there exist $\delta_0>0$ and $\sigma_0>0$ such that
\begin{equation}\label{eq:contradiction-hyp-tol}
    \mathcal{H}^n(\Gamma_t^\flat) \geq \omega-2\delta_0 \quad\Longrightarrow\quad \mathcal{H}^n\bigl(\Gamma_t^\flat\cap N_{\sigma_0}(U)\bigr) < \eps-2\delta_0 .
\end{equation}
Otherwise there are $t_k\in[0,1]$ with $\mathcal{H}^n(\Gamma_{t_k}^\flat)\geq \omega-\frac1k$ and $\mathcal{H}^n(\Gamma_{t_k}^\flat\cap N_{1/k}(U))\geq\eps-\frac1k$. Passing to a subsequence, $t_k\to t$. By~\ref{sw:continuity} the varifolds $|\Gamma^\flat_{t_k}|$ converge to $|\Gamma_t^\flat|$ and the masses converge, so $\mathcal{H}^n(\Gamma_t^\flat)\geq \omega$; and since mass is upper semicontinuous on compact sets under varifold convergence, for every $\rho>0$
\[
\mathcal{H}^n\bigl(\Gamma_t^\flat\cap\overline{N_\rho(U)}\bigr) \geq \limsup_{k\to\infty}\mathcal{H}^n\bigl(\Gamma_{t_k}^\flat\cap\overline{N_\rho(U)}\bigr)\geq\eps .
\]
Letting $\rho\to0$ gives $\mathcal{H}^n(\Gamma_t^\flat\cap\overline U)\geq\eps$, contradicting~\eqref{eq:contradiction-hyp}.

Now apply Lemma~\ref{lem:regularized-sweepout} to $\br{\Omega_t^\flat}$ with $\eta=\delta_0$ and $\sigma=\sigma_0$, and denote the resulting good sweepout by $\br{\Omega_t}$, with slices $\Gamma_t$. If $\mathcal{H}^n(\Gamma_t)\geq \omega-\delta_0$, then the parameter $s$ of Lemma~\ref{lem:regularized-sweepout}(b) satisfies $\mathcal{H}^n(\Gamma_s^\flat)\geq \omega-2\delta_0$, and~\eqref{eq:contradiction-hyp-tol} gives
\begin{equation}\label{eq:large-slices-small-inside}
    \mathcal{H}^n(\Gamma_t) \geq \omega-\delta_0 \quad\Longrightarrow\quad a_U(t)\leq\mathcal{H}^n(\Gamma_t\cap\overline U) < \eps .
\end{equation}

\medskip\noindent\textbf{Step 1: choice of the interval $[t_0,t_1]$.}
Consider the set of times at which the slice has little area inside $U$,
\[
S := \bigl\{t\in[0,1] : a_U(t) < \tfrac32\eps\bigr\}\ni 0,1 .
\]
By the contrapositive of Lemma~\ref{lem:nested-sweepout-small-intersection}(2), applied to $\Omega'=\Omega_t$, for $t\in S$ the volume $v_U(t)$ does not lie in $[\eps_0,\mathcal{H}^{n+1}(U)-\eps_0]$. Hence $S=S_-\sqcup S_+$, where
\[
S_- := \br{t\in S : v_U(t)<\eps_0}\ni 0,
\qquad
S_+ := \br{t\in S : v_U(t)>\mathcal{H}^{n+1}(U)-\eps_0}\ni 1 .
\]
Let
\[
t_1 := \inf S_+,\qquad t_0 := \sup\bigl(S_-\cap[0,t_1]\bigr).
\]
Since $t_0\in\overline{S_-}$ and $t_1\in\overline{S_+}$, continuity of $v_U$ and lower semicontinuity of $a_U$ give
\begin{equation}\label{eq:end-of-gt-i}
    v_U(t_0)\le \eps_0,\qquad v_U(t_1)\ge \mathcal{H}^{n+1}(U)-\eps_0,\qquad a_U(t_0),\,a_U(t_1)\leq\tfrac32\eps .
\end{equation}
In particular $t_0<t_1$, because $\eps_0<\frac12\mathcal{H}^{n+1}(U)$. By construction the open interval $(t_0,t_1)$ contains no point of $S$, that is, $a_U\geq\frac32\eps$ on $(t_0,t_1)$; by~\eqref{eq:large-slices-small-inside} this forces $\mathcal{H}^n(\Gamma_t)<\omega-\delta_0$ for $t\in(t_0,t_1)$, and by continuity of $t\mapsto\mathcal{H}^n(\Gamma_t)$,
\begin{equation}\label{eq:gap-on-I}
    \max_{t\in[t_0,t_1]}\mathcal{H}^n(\Gamma_t)\leq \omega-\delta_0 .
\end{equation}
See Figure~\ref{fig:time-axis-schematic}.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[y=1cm]
    % --- Background bands (below axis) ---
    % B bands (green, matching Omega' color scheme)
    \fill[fillB] (0.3,-0.4) rectangle (1.2,0.4);
    \fill[fillB] (2.0,-0.4) rectangle (3.2,0.4);
    \fill[fillB] (5.5,-0.4) rectangle (8.5,0.4);

    % A band (red, matching U color scheme)
    \fill[fillA] (3.8,-0.4) rectangle (4.8,0.4);

    % --- Axis ---
    \draw[-{Stealth}] (-0.3,0) -- (10.5,0) node[below=3pt] {$t$};
    \draw (0,0.1) -- (0,-0.1) node[below=4pt] {$0$};
    \draw (10,0.1) -- (10,-0.1) node[below=4pt] {$1$};
    \draw (5.0,0.1) -- (5.0,-0.1) node[below=4pt] {$t_0$};
    \draw (9.0,0.1) -- (9.0,-0.1) node[below=4pt] {$t_1$};

    % --- I = [t0,t1] ---
    \draw[line width=2.5pt, hlcol, opacity=0.5] (5.0,0) -- (9.0,0);
    % Dashed lines from t0, t1 down to brace
    \draw[dashed, gray] (5.0,-0.1) -- (5.0,-1.0);
    \draw[dashed, gray] (9.0,-0.1) -- (9.0,-1.0);
    \draw[decorate, decoration={brace, amplitude=5pt, mirror}]
      (5.0,-1.1) -- (9.0,-1.1) node[midway, below=6pt] {$I=[t_0,t_1]$};

    % --- I' (connected component of B inside I) ---
    \draw[line width=2pt, hlcol] (5.5,0) -- (8.5,0);
    \node[hlcol] at (7.0,0.55) {$I'$};

    % --- Conditions with arrows ---
    \node at (3.0,1.6) {$v_U(t_0)\le \varepsilon_0$};
    \draw[-{Stealth}, thick] (4.0,1.4) -- (5.0,0.15);

    \node at (9.0,1.6) {$v_U(t_1)\ge \mathcal{H}^{n+1}(U)-\varepsilon_0$};
    \draw[-{Stealth}, thick] (9.0,1.3) -- (9.0,0.15);

    % --- Legend ---
    \fill[fillB] (0.3,-2.5) rectangle (0.7,-2.2);
    \node[anchor=west, bindB, font=\small] at (0.8,-2.35)
      {$B=\{t: v_U(t)\in[\varepsilon_0,\,\mathcal{H}^{n+1}(U)-\varepsilon_0]\}$};
    \fill[fillA] (7.3,-2.5) rectangle (7.7,-2.2);
    \node[anchor=west, bindA, font=\small] at (7.8,-2.35)
      {$A=\{\mathcal{H}^n(\Gamma_t)\ge \omega-\delta_0\}$};
  \end{tikzpicture}
  \caption{Time-axis schematic for Step~1. The blue bands show $B=\{t:\ v_U(t)\in[\varepsilon_0,\ \mathcal{H}^{n+1}(U)-\varepsilon_0]\}$, on which $a_U>2\varepsilon$; the red band shows $A=\{t:\ \mathcal{H}^n(\Gamma_t)\ge \omega-\delta_0\}$, on which $a_U<\varepsilon$, so that $A\cap B=\varnothing$. The interval $I=[t_0,t_1]$ satisfies $v_U(t_0)\le\varepsilon_0$, $v_U(t_1)\ge \mathcal{H}^{n+1}(U)-\varepsilon_0$ and $a_U\geq\frac32\varepsilon$ in its interior; it contains a component $I'$ of $B$ along which $v_U$ crosses from $\varepsilon_0$ to $\mathcal{H}^{n+1}(U)-\varepsilon_0$, and its interior is disjoint from $A$.}
  \label{fig:time-axis-schematic}
\end{figure}

The two endpoint cuts can be taken in transverse position. Let $\theta$ be as in Lemma~\ref{lem:regularized-sweepout}. If $t_0\leq\theta$, keep the initial filling, which is disjoint from $U$. Otherwise $a_U$ is continuous at $t_0$, and \eqref{eq:end-of-gt-i} and Lemma~\ref{lem:nested-sweepout-small-intersection}(2) imply $v_U(t_0)<\eps_0$. Move $t_0$ slightly to the right inside the interval, retaining $v_U<\eps_0$ and $a_U<2\eps$, and choose a regular level transverse to the relative face of $U$ and its edge. At the other end retain the final filling if $t_1\geq1-\theta$. Otherwise move $t_1$ slightly to the left in the same way. Sard's theorem applied also to the restrictions of the second defining function to all strata of the first cut and the face of $U$ makes all active cuts mutually transverse, including on the physical wall. A cut from a constant endpoint is redundant inside $U$ and is omitted there. Thus \eqref{eq:gap-on-I} still holds and
\begin{equation}\label{eq:endpoints-final}
    v_U(t_0)<\eps_0,\qquad v_U(t_1)>\mathcal{H}^{n+1}(U)-\eps_0,\qquad a_U(t_0),\,a_U(t_1)<2\eps .
\end{equation}

\medskip\noindent\textbf{Step 2: nested replacement.}
Fix
\begin{equation}\label{eq:choice-of-delta}
    0<\delta<\min\br{\tfrac14\delta_0,\ \tfrac1{10}P_U} .
\end{equation}
Applying Proposition~\ref{prop:nested-sweepout} to the family $\br{\Omega_t}_{t\in[t_0,t_1]}$ (reparametrized by $[0,1]$), whose endpoints have smooth boundary, with error $\delta$, and using~\eqref{eq:gap-on-I}, we obtain a nested family $\{\widehat{\Omega}_t\}_{t\in[0,1]}$, $\widehat\Omega_t=\{\hat f<t\}$, with slices $\widehat\Gamma_t$, such that
\begin{equation}\label{eq:nested-replacement}
  \max_{t\in[0,1]}\mathcal{H}^n(\widehat{\Gamma}_t)\ \le\ \omega-3\delta,
  \qquad
  \widehat{\Omega}_0\subset \Omega_{t_0},\qquad \Omega_{t_1}\subset \widehat{\Omega}_1 .
\end{equation}

\medskip\noindent\textbf{Step 3: the shrunken set $\widehat U$.}
Set $D=(U\cap\Omega_{t_1})\setminus\overline{\Omega_{t_0}}$. If an endpoint cut is redundant, its omission gives the same open set inside $U$. By \eqref{eq:endpoints-final}, $|U\setminus D|<2\eps_0$. The relative faces of $D$ lie on those of $U$ or on one of the two cuts in $U$, so $\Per(D)\leq \Per(U)+a_U(t_0)+a_U(t_1)<\Per(U)+4\eps$. Round the transverse corners inward, including in half-charts at the physical wall, to obtain $\overline{\widehat U}\subset D$. Choose this approximation close in volume and perimeter, and in general position for $\hat f$ on its relative face and edge. Then
\begin{enumerate}
  \item[(U1)] $\mathcal{H}^{n+1}(U\setminus\widehat U)<2\eps_0$;
  \item[(U2)] $\mathbf{M}(\partial_I\widehat U)\leq P_U+4\eps+\delta\leq\frac32\,P_U$, by Lemma~\ref{lem:nested-sweepout-small-intersection}(1) and~\eqref{eq:choice-of-delta};
  \item[(U3)] $\overline{\widehat\Omega_0}\cap\overline{\widehat U}=\varnothing$ and $\overline{\widehat U}\subset\widehat\Omega_1$.
\end{enumerate}
Indeed $\overline{\widehat\Omega_0}\subset\overline{\Omega_{t_0}}$ and $\overline{\widehat U}\subset D\subset\Omega_{t_1}\subset\widehat\Omega_1$. Hence $\{\widehat\Omega_t\}$ sweeps out $\widehat U$.

\medskip\noindent\textbf{Step 4: a slice with little area outside $\widehat U$.}

\begin{lemma}[cf.\ {\cite[Lemma~7.4]{CL20}}]\label{lem:barU-slice-outside}
There exists $t_*\in(0,1)$, which is not a singular time of $\hat f$ and is a regular value of $\hat f|_{\partial\widehat U}$, such that
\begin{equation*}
  \mathcal{H}^n(\widehat{\Gamma}_{t_*}\setminus \widehat U)\leq 2\,P_U.
\end{equation*}
\end{lemma}
\begin{proof}
    Let $A_{\widehat U}:=\sup_{t\in[0,1]}\mathcal{H}^n(\widehat{\Gamma}_t\cap \widehat U)$. We first show that
    \begin{equation}\label{eq:Wg-vs-L}
        \omega\leq A_{\widehat U}+\tfrac32\,P_U+\delta .
    \end{equation}
    Use the clipped family $\widehat U\cap\{\hat f<t\}$. By (U3) it goes from the empty set to $\widehat U$. The argument of \eqref{eq:direct-good-upper} gives continuity of the fillings and boundary varifolds and bounds every perimeter by $A_{\widehat U}+\Per(\widehat U)\leq A_{\widehat U}+3P_U/2$. By (U1) we may apply Lemma~\ref{lem:nested-sweepout-small-intersection}(3)(B) to $\Omega'=\widehat U$: there is a continuous family from $\widehat U$ to a set $\Xi_1\supset U$ with smooth boundary, through sets of relative perimeter less than
    \[
    \mathbf{M}(\partial_I\widehat U)+P_U+\eps_1\leq\tfrac{13}{5}\,P_U.
    \]
    Concatenating the two families, and making the result constant near the two endpoints, we obtain a sweepout of $U$ from $\varnothing$ to $\Xi_1$. It is good, since $\Per(\varnothing)=0$ and $\Per(\Xi_1)<5\,P_U$. Therefore
    \[
    \omega\leq\max\bigl\{A_{\widehat U}+\tfrac32\,P_U+\delta,\ \tfrac{13}{5}\,P_U\bigr\},
    \]
    and since $\omega\geq10\,P_U$ by~\eqref{eq:width-chain}, the maximum must be the first term. This proves~\eqref{eq:Wg-vs-L}.

    The function $t\mapsto\mathcal{H}^n(\widehat\Gamma_t\cap\widehat U)$ is lower semicontinuous, so $\{t : \mathcal{H}^n(\widehat\Gamma_t\cap\widehat U)>A_{\widehat U}-\delta\}$ is a nonempty relatively open subset of $[0,1]$, and we may choose in it a time $t_*\in(0,1)$ which is not singular and is a regular value of $\hat f|_{\partial\widehat U}$ and of its restriction to the edge (Sard's theorem on each stratum). By~\eqref{eq:nested-replacement} and~\eqref{eq:Wg-vs-L},
    \[
    \mathcal{H}^n(\widehat\Gamma_{t_*}\setminus\widehat U)
    =\mathcal{H}^n(\widehat\Gamma_{t_*})-\mathcal{H}^n(\widehat\Gamma_{t_*}\cap\widehat U)
    <\bigl(\omega-3\delta\bigr)-(A_{\widehat U}-\delta)\leq\tfrac32\,P_U-\delta ,
    \]
    which is stronger than the claim.
\end{proof}

\medskip\noindent\textbf{Step 5: caps of small area.}
Let $t_*$ be as in Lemma~\ref{lem:barU-slice-outside}, and consider the two classes of finite-perimeter competitors below. Inclusions in these classes are understood up to volume zero.
\begin{equation*}
    \begin{split}
        &\mathcal{O}_0:=\br{\Omega': \widehat{\Omega}_0\subset \Omega'\subset \widehat{\Omega}_{t_*}\setminus \overline{\widehat{U}}},\\
        &\mathcal{O}_1:=\br{\Omega': \widehat{\Omega}_{t_*}\cup \widehat{U}\subset \Omega'\subset \widehat{\Omega}_1},
    \end{split}
    \qquad
    A_i:=\inf\br{\mathbf{M}(\partial_I\Omega') : \Omega'\in\mathcal{O}_i},\quad i=0,1.
\end{equation*}
By (U3) and nestedness, $X_0:=\widehat\Omega_{t_*}\setminus\overline{\widehat U}$ belongs to $\mathcal{O}_0$ and $X_1:=\widehat\Omega_{t_*}\cup\widehat U$ belongs to $\mathcal{O}_1$. The interior boundary of either obstacle is carried, up to $\mathcal H^n$-null sets, by $(\widehat\Gamma_{t_*}\setminus\widehat U)\cup\partial_I\widehat U$. The true wall edges have zero $n$-area, so by Lemma~\ref{lem:barU-slice-outside} and (U2),
\begin{equation*}
  A_i\ \le\ 2\,P_U+\tfrac32\,P_U=\tfrac72\,P_U,\qquad i=0,1.
\end{equation*}
The lower obstacle in each class has closure in the upper obstacle, by (U3) and the strict ordering of the regular levels $0,t_*,1$. The obstacles have transverse corner faces also on the wall. Lemma~\ref{lem:smooth-obstacles} therefore supplies $\Xi_i$ strictly between the corresponding obstacles with smooth boundary $\Sigma_i=\partial\Xi_i$ such that
\begin{equation}\label{eq:caps}
  \mathcal{H}^n(\Sigma_i)\ <\ A_i+\delta/4,\qquad i=0,1.
\end{equation}
Note that $\Xi_0\subset\Xi_1$, that $\Xi_0\cap\overline{\widehat U}=\varnothing$ and $\widehat U\subset\Xi_1$, and that $\overline{\Xi_0}\subset\{\hat f\leq t_*\}\subset\widehat\Omega_1$ because $t_*<1$.

\medskip\noindent\textbf{Step 6: a good sweepout of small height.}
We apply the extension lemma (Lemma~\ref{lem:extension}) twice, with $\eps=\delta$.

First, part~II applies to the nested family $\{\widehat\Omega_t\}$ and $\Omega=\Xi_0$: indeed $\widehat\Omega_0\subset\Xi_0$, and every $\Omega'$ with $\widehat\Omega_0\subset\Omega'\subset\Xi_0$ belongs to $\mathcal{O}_0$, so $\mathcal{H}^n(\Sigma_0)<\mathbf{M}(\partial_I\Omega')+\delta/4$ by~\eqref{eq:caps}. Since $\overline{\Xi_0}\subset\widehat\Omega_1$, we obtain a nested family $\{\widetilde\Omega_t\}_{t\in[0,1]}$ with
\[
\widetilde\Omega_0=\Xi_0,\qquad\widetilde\Omega_1=\widehat\Omega_1,\qquad\max_t\mathcal{H}^n(\widetilde\Gamma_t)\leq \omega-2\delta .
\]
Second, part~I applies to $\{\widetilde\Omega_t\}$ and $\Omega=\Xi_1$: indeed $\Xi_1\subset\widehat\Omega_1=\widetilde\Omega_1$, and every $\Omega'$ with $\Xi_1\subset\Omega'\subset\widehat\Omega_1$ belongs to $\mathcal{O}_1$. Since moreover $\widetilde\Omega_0=\Xi_0\subset\Xi_1$, we obtain a nested family $\{\check\Omega_t\}_{t\in[0,1]}$ with
\[
\check\Omega_0\subset\Xi_0,\qquad\check\Omega_1=\Xi_1,\qquad\max_t\mathcal{H}^n(\check\Gamma_t)\leq \omega-\delta,\qquad\mathcal{H}^n(\check\Gamma_0)\leq\mathcal{H}^n(\Sigma_0)+\delta .
\]
In particular $\check\Omega_0\cap\widehat U=\varnothing$ and $\widehat U\subset\check\Omega_1$, and by~\eqref{eq:caps} both $\mathcal{H}^n(\check\Gamma_0)$ and $\mathcal{H}^n(\check\Gamma_1)$ are at most $\frac72\,P_U+2\delta$.

It remains to turn $\{\check\Omega_t\}$ into a sweepout of $U$. By (U1), $\mathcal{H}^{n+1}(\check\Omega_0\cap U)\leq\mathcal{H}^{n+1}(U\setminus\widehat U)<2\eps_0$ and $\mathcal{H}^{n+1}(\check\Omega_1\cap U)>\mathcal{H}^{n+1}(U)-2\eps_0$. Lemma~\ref{lem:nested-sweepout-small-intersection}(3)(A), applied to $\Omega'=\check\Omega_0$, gives a continuous family from $\check\Omega_0$ to a set $\Xi^-$ with smooth boundary and $\Xi^-\cap U=\varnothing$, and Lemma~\ref{lem:nested-sweepout-small-intersection}(3)(B), applied to $\Omega'=\check\Omega_1$, gives a continuous family from $\check\Omega_1$ to a set $\Xi^+\supset U$ with smooth boundary; by Lemma~\ref{lem:nested-sweepout-small-intersection}(1) and~\eqref{eq:choice-of-delta}, all the sets in these two families have relative perimeter less than
\[
\tfrac72\,P_U+2\delta+P_U+\eps_1<5\,P_U.
\]
Running the first family backwards, then $\{\check\Omega_t\}$, then the second family, and making the result constant near the two endpoints, we obtain a sweepout of $U$ from $\Xi^-$ to $\Xi^+$. It is a good sweepout, and all of its slices have area at most
\[
\max\bigl\{\omega-\delta,\ 5\,P_U\bigr\}=\omega-\delta ,
\]
where we used $\omega\geq10\,P_U$ from~\eqref{eq:width-chain} and~\eqref{eq:choice-of-delta}. This contradicts the definition of $\omega$ and completes the proof of Proposition~\ref{prop:non-escape}. \qed

\section{Localization and Passage to the Complete Manifold}\label{ch:convergence-of-min-max}

Proposition~\ref{prop:non-escape} localizes a slice of every good sweepout. On compact exhaustion models this estimate detects a change in width under a perturbation of the metric near $\overline U$. We first give the tightening used for compact realization in Appendix~\ref{app:realization}.

\subsection{Pull-tight with possible loss of mass at infinity}\label{sec:pull-tight}

Write $\omega=W_{\mathrm{good}}(U)$ and $P_U=\Per(U)$. Stationarity with free boundary is tested against compactly supported vector fields tangent to $\partial M$.

\begin{proposition}[Tightening good sweepouts]\label{prop:pt-minimizing}
If $5P_U<\omega<\infty$, there are good sweepouts of heights tending to $\omega$ such that every local varifold limit of slices whose total masses tend to $\omega$ is stationary with free boundary.
\end{proposition}
\begin{proof}
Fix $C>\omega$ and consider
\[
 \mathcal{K}=\{(V,m):0\leq \|V\|(M)\leq m\leq C\}.
\]
Use local weak varifold convergence in the first coordinate and the usual topology in the second. For a metric $d$ on $\mathcal K$, take the sum of $|m-m^\prime|$ and a metric for local weak convergence on measures of mass at most $C$. The latter is obtained by summing $2^{-i}\min(1,|(V-V^\prime)(f_i)|)$ over a countable dense family in the unit ball of $C_0(\mathrm{Gr}_n(M))$. Bounded-mass weak compactness and lower semicontinuity of total mass make $\mathcal K$ compact. A slice gives the pair $(V,\|V\|(M))$. The auxiliary coordinate records total mass even when mass escapes in the local limit. The set
\[
 \mathcal{S}=\{(V,m)\in\mathcal{K}:m\leq 5P_U\text{ or }V\text{ is stationary with free boundary}\}
\]
is closed. Write $\rho(q)=d(q,\mathcal{S})$.

For each $q=(V,m)\notin\mathcal{S}$ choose a smooth compactly supported field tangent to $\partial M$ with negative first variation at $V$. Its first variation remains negative on a neighborhood of $q$, since its tangential divergence is a continuous test of compact support. A locally finite partition of unity on the complement of the closed set gives a convex combination $X(q)$ of such fields. Near each $q$ they have common compact support. Rescale by a positive continuous factor so that $\sup_M(|X(q)|+|\nabla X(q)|)\leq\min(1,\rho(q))$. The first variation remains negative.

Let $F^q_s$ be the flow of $X(q)$. The mass change is
\[
 D(q,s)=\int_{\mathrm{Gr}_n(M)}(J_S F^q_s(x)-1)\,dV(x,S).
\]
Its time derivative is continuous, by locally common compact support, and $\partial_sD(q,0)<0$. Thus on a neighborhood of each $q$ there is a common positive time up to which the mass decreases. A partition-of-unity average of these times gives a continuous $0<T(q)\leq1$ with $D(q,s)<0$ for $0<s\leq T(q)$: each contributing time is admissible at $q$. On each compact subset of the complement the loss $-D(q,T(q))$ has a positive minimum.

Take good sweepouts with heights tending to $\omega$ and less than $C$. For family $j$ use a continuous cutoff $\chi_j$ equal to zero for $\rho\leq1/(2j)$ and one for $\rho\geq1/j$. Flow the slice and its filling for time $\chi_j(q)T(q)$, using the identity on the zero region. For fixed $j$ the active fields have common compact support by compactness of $\{\rho\geq1/(2j)\}$. The diffeomorphisms depend continuously in $C^1$ on the slice parameter. Pushforward thus preserves $L^1$ continuity of the fillings and varifold continuity of their interior boundaries. The low-mass endpoint intervals are fixed. The result is a good sweepout of no greater height.

If deformed slices have masses tending to $\omega$, so do the original slices, and the mass losses tend to zero. The original pairs must approach the closed set of inactive or stationary pairs, by uniform loss on each $\{\rho\geq a\}$, $a>0$. Since $\omega>5P_U$, every limit pair has stationary first coordinate. The fields tend to zero in $C^1$ on compact sets and uniformly in norm on $M$. The flows converge locally in $C^1$ to the identity and cannot bring distant mass into a fixed compact set. The original and deformed slices therefore have the same local limits.
\end{proof}

\subsection{Localization by a change of metric}\label{sec:compact-detection}

Let $(X,h)$ be a smooth compact connected manifold with boundary and let $U\subset X$ be a good set with $P_U=\Per_h(U)>0$. Write $\omega=W_{\mathrm{good}}(U;h)$ and let $\eps(U)>0$ be the constant from Proposition~\ref{prop:non-escape} for $(X,h)$. The sweepout estimates of Sections~\ref{ch:preliminaries}--\ref{ch:no-escape-to-infinity} apply on $X$. All fillings are compactly supported, and sublevels below the minimum or above the maximum of a Morse function give the empty or full filling. In particular,
\[
 10P_U\leq\omega\leq W_\partial(U;h)+P_U .
\]

Fix a smooth function $0\leq\psi\leq1$ equal to one on $\overline U$, and fix $0<a<1/4$. For any metric $b$ on $X$ set $b_s=(1+s\psi)^{2/n}b$ for $0\leq s\leq a$. This change of metric multiplies every $n$-dimensional area element by $1+s\psi$.

Choose $0<\eta<a\eps(U)/4$ and a good sweepout $\Phi_0$ of $U$ of $h$-height at most $\omega+\eta$. Here $\Phi_0(t)$ denotes the filling at time $t$. Use the following relative class $\Pi$ of $\Phi_0$ for the parameter pair $([0,1],\{0,1\})$. An element of $\Pi$ is a sequence of paths $\{\Phi_i\}$ of finite-perimeter sets. Each path is continuous in the topology of \ref{sw:continuity}, namely $L^1$ convergence of the fillings and varifold convergence of their interior boundaries. The homotopies through fillings to $\Phi_0$ are continuous in $L^1$, and, at each endpoint, the entire homotopy track converges uniformly in this stronger topology to the prescribed filling as $i\to\infty$. On compact $X$ this topology is independent of the smooth metric. The width of this fixed class for the metric $b$ is
\begin{equation}\label{eq:fixed-class-width}
 \mathbf L(\Pi;b)=
 \inf_{\{\Phi_i\}\in\Pi}\ \limsup_{i\to\infty}\ \max_{t\in[0,1]}\Per_b(\Phi_i(t)).
\end{equation}
In \eqref{eq:fixed-class-width} the competitors stay fixed as $b$ varies. In the definition of $\omega$ the metric is $h$ and the competitors range over all good sweepouts of $U$.

\begin{lemma}\label{lem:metric-width-gap}
For $0\leq s\leq a$,
\[
 \omega+s\eps(U)\leq\mathbf L(\Pi;h_s)\leq(1+s)(\omega+\eta).
\]
In particular $\mathbf L(\Pi;h_a)>\mathbf L(\Pi;h)$, and $\mathbf L(\Pi;h_s)$ exceeds both endpoint perimeters in the metric $h_s$ for every $s\in[0,a]$.
\end{lemma}
\begin{proof}
The constant sequence of paths $\Phi_0$ gives the upper bound. For the lower bound take any $\{\Phi_i\}\in\Pi$. Its two endpoint fillings converge to the corresponding endpoints of $\Phi_0$. By Lemma~\ref{lem:endpoint-connector} we can join them to those endpoints by paths of $h$-height at most $5P_U+o(1)$. Append these paths to $\Phi_i$ and insert constant intervals at the endpoints of $\Phi_0$. The resulting path is a good sweepout for $h$.

Proposition~\ref{prop:non-escape} gives a slice of this path of $h$-area at least $\omega$ with at least $\eps(U)$ of that area in $\overline U$. Since $5P_U<\omega$, for all large $i$ this slice comes from $\Phi_i$ itself. Its $h_s$-area is at least $\omega+s\eps(U)$, because $\psi=1$ on $\overline U$ and $\psi\geq0$ elsewhere. Taking the limsup and then the infimum in \eqref{eq:fixed-class-width} proves the lower bound. At $s=a$ it gives $\mathbf L(\Pi;h_a)\geq\omega+a\eps(U)>\omega+\eta\geq\mathbf L(\Pi;h)$. The $h_s$-perimeter of each prescribed endpoint is at most $(1+a)5P_U<\omega$.
\end{proof}

\begin{proposition}[Compact localization by perturbation]\label{prop:compact-detection}
Arbitrarily close to $h$ there are smooth metrics $b$ such that, for some $s\in[0,a]$, the metric $b_s=(1+s\psi)^{2/n}b$ admits a connected, properly embedded free boundary minimal hypersurface meeting $\operatorname{spt}\psi$. Its index is at most one and its $b_s$-area is at most $(1+a)(\omega+\eta)+o(1)$ as $b\to h$.
\end{proposition}
\begin{proof}
We vary the metric locally, as in Wang~\cite[Theorem~1.2]{WangFB22}. Uniform comparison of the area elements of two metrics gives the same multiplicative comparison of the widths of $\Pi$, by taking first the supremum on a path and then the defining infimum. Consequently $\mathbf L(\Pi;b_s)$ is continuous in $s$ and converges uniformly to $\mathbf L(\Pi;h_s)$ as $b\to h$. The strict endpoint gap and the strict inequality $\mathbf L(\Pi;b_a)>\mathbf L(\Pi;b)$ therefore persist for sufficiently close $b$.

Let $D\subset[0,a]$ be countable and dense and contain $0,a$. For each $s\in D$ the operation $b\mapsto b_s$ is a homeomorphism of the space of smooth metrics on $X$. Intersect the inverse images of the residual set in Theorem~\ref{thm:prescribed-realization} over $s\in D$. This intersection is dense, so we can take $b$ in it as close to $h$ as needed for both strict gaps. For each $s\in D$ the theorem gives a realization of $\mathbf L(\Pi;b_s)$ by a finite sum of component areas with positive integer multiplicities and total support index at most one.

Suppose each chosen collection misses $\operatorname{spt}\psi$. Then $b_s=b$ near every component of that collection, preserving its area, minimality, boundary condition and index. Choose $H$ larger than the uniform upper bound on $\mathbf L(\Pi;b_s)$. All the widths for $s\in D$ belong to the closed countable set $S_H$ for $b$ in Theorem~\ref{thm:prescribed-realization}. By continuity the whole image of $[0,a]$ lies in $S_H$. A connected countable subset of $\mathbb R$ is a singleton, contradicting $\mathbf L(\Pi;b_a)>\mathbf L(\Pi;b)$. An intersecting component therefore exists. Its area is at most $\mathbf L(\Pi;b_s)\le (1+a)(\omega+\eta)+o(1)$ and its index is at most one.
\end{proof}

\subsection{Passage to the complete manifold}\label{sec:main-proof}

\begin{lemma}[Locality of the relative width]\label{lem:relative-local}
Two ambient manifolds that agree isometrically on a neighborhood of $\overline U$, including the physical boundary there, give the same $W_\partial(U)$.
\end{lemma}
\begin{proof}
Take a defining Morse function from either ambient manifold in general position. Extend its restriction near $\overline U$ to the other manifold, agreeing on a smaller neighborhood: apply a cutoff to join it to a proper, bounded-below exhaustion, then perturb off that neighborhood to make it Morse on both strata. Choose endpoints strictly outside the range of the function on $\overline U$, regular on both strata. Moving the endpoints this way adds no area inside $U$ since the original sweepout starts outside $U$ and ends containing $U$. The restricted levels and their areas are identical. Applying this operation in both directions and taking infima proves the lemma.
\end{proof}

On the compact models, Proposition~\ref{prop:compact-detection} gives
hypersurfaces meeting successively smaller neighborhoods of $\overline U$.
To pass to $M$, we need the limit of these intersection points to lie
on the limiting hypersurface.

For the next lemma, let $(M^{n+1},g)$ be complete with smooth boundary,
$2\le n\le6$. Let $O_j\subset M$ be relatively open, with each compact
subset of $M$ contained in $O_j$ for all large $j$. Identify each $O_j$
with a relatively open subset of a smooth Riemannian manifold $(X_j,g_j)$
with boundary, so that the physical boundaries agree on $O_j$.
Assume $g_j\to g$ smoothly on compact subsets of $M$, up to the boundary.

\begin{lemma}[Compactness on an exhaustion]\label{lem:local-compactness}
Let $S_j\subset (X_j,g_j)$ be compact, properly embedded free boundary
minimal hypersurfaces satisfying
\[
  \limsup_{j\to\infty}\mathcal H^n_{g_j}(S_j)\le H<\infty,
  \qquad \operatorname{index}_{g_j}(S_j)\le1 .
\]
Suppose $x_j\in S_j\cap O_j$ converges to $x\in M$.
Then, after passing to a subsequence, $S_j\cap O_j$ converges locally
as varifolds in $M$ to a varifold $V$ stationary with free boundary.

The support of $V$ is a smooth, almost properly embedded free boundary
minimal hypersurface containing $x$. Its connected component through $x$
is complete and has $g$-area at most $H$. Away from at most one point
of the support, the convergence is smooth and graphical with positive
integer multiplicity.
\end{lemma}

\begin{proof}
\emph{The limit contains $x$.}
Fix relatively compact open sets $K\Subset K'$ in $M$. For large $j$,
$O_j$ contains $\overline{K'}$. Cover $\overline K$ by finitely many
coordinate balls in $K'$, using half-balls along $\partial M$. In these
charts smooth convergence gives uniform ellipticity and uniform bounds
on all derivatives of $g_j$. The area bound gives weak compactness of
the varifolds on each compact set. A diagonal subsequence thus converges
locally on $M$ to a varifold $V$. For any compactly supported vector
field tangent to $\partial M$, the tangential divergences and area factors
for $g_j$ converge uniformly over its support. Passing to the limit in
the first variation shows that $V$ is stationary with free boundary.

We use interior monotonicity at interior centers and the boundary
monotonicity theorem of Li--Zhou~\cite[Theorem~2.3]{LZ17} at wall centers.
To see why the constants are uniform on $K$, take normalized interior
coordinates or Fermi coordinates at the wall. The radial field $Y(y)=y$
has $n$-plane divergence $n+O(|y|)$,
and $\langle\nabla^P |y|,Y\rangle\le(1+C|y|)|y|$ for every $n$-plane
$P$, with tangential projection of $Y$ understood. At the wall $Y$ is
tangent to it. Write $\mu_j(A)=\mathcal H^n_{g_j}(S_j\cap A)$.
Testing with decreasing radial cutoffs on concentric coordinate balls gives
\[
 \frac{\mu_j(B_r)}{r^n}\le e^{C(R-r)}\frac{\mu_j(B_R)}{R^n},
 \qquad 0<r<R .
\]
For balls centered in the interior use this estimate up to the wall
distance. The chart radii and the comparison constants can be chosen
uniformly on $K$.

Fix a small $r>0$. At a point $x_j$ on the wall the density is $1/2$,
so boundary monotonicity gives a lower area bound of order $r^n$.
If $x_j$ is interior and its wall distance $d_j$ is at least $r/16$,
interior monotonicity on a ball of radius $r/32$ gives the same bound.
If $0<d_j<r/16$, the mass of the interior ball of radius $d_j/2$ is at
least $c d_j^n$. A ball of radius comparable to $d_j$ about a nearest wall
point contains it. Wall-centered monotonicity propagates this bound to a
fixed multiple of $r$. Taking the charts sufficiently small and $j$
large yields $\mu_j(\overline B_r^g(x))\ge c' r^n$ for every sufficiently
small fixed $r$. Weak convergence on compact closed balls gives
$\|V\|(\overline B_r^g(x))\ge\limsup_j\mu_j(\overline B_r^g(x))$.
Thus every neighborhood of $x$ has positive limiting mass.

The upper ratio bound also gives $\mu_j(B_r(y))\le C_K r^n$ uniformly at
centers $y\in K$. At an interior center near the wall, first bound the
ratio at its wall-distance scale by inclusion in a comparable wall ball,
then use interior monotonicity at smaller scales. At larger scales use
the wall ball directly. The upper bound passes to the limit on open balls.

\smallskip\noindent\emph{Graphical convergence away from at most one point.}
Pass to a further subsequence so that on each ball of a countable basis
the hypersurfaces are either eventually stable or eventually unstable.
If two distinct points had no eventually stable neighborhood, we could
choose disjoint eventually unstable balls about them. For all large $j$,
a negative variation in each ball would give two independent negative
directions on $S_j$, contrary to the index bound.

On the stable balls we use the local curvature estimates of
Guang--Wang--Zhou~\cite[Theorem~1.4 and proof of Theorem~4.1]{GWZ21}
and Ambrozio--Carlotto--Sharp, \emph{Compactness analysis for free boundary
minimal hypersurfaces}, \cite[Theorems~18--19]{ACS18}.
If curvature were unbounded on a smaller ball, the product of curvature
and distance to the relative boundary of the larger ball would tend to
infinity along a sequence of points. Point selection and dilation by the curvature there,
as in \cite[\S3]{GWZ21}, give metrics converging smoothly on bounded
sets to the Euclidean metric, with the wall absent or converging to a
plane. Monotonicity in the larger chart gives uniform Euclidean area
growth after dilation. The stable full-space or reflected half-space
limit is flat by the curvature argument in the cited proofs, contrary
to the normalized curvature one.

With bounded curvature the sheets
are graphs on interior disks or half-disks of uniform size. The area
bound controls their number. The minimal graph equation and its
orthogonality condition in Fermi coordinates have uniformly controlled
coefficients, giving smooth subsequential convergence on smaller disks.

The limiting support off the exceptional point is embedded.
A transverse crossing of two interior sheets would persist for large
$j$, and ordered tangent sheets agree by the maximum principle. At a
common true boundary the boundary point lemma gives the same conclusion
for ordered free boundary graphs. A true-boundary sheet cannot meet a
sheet tangent to the wall. In wall coordinates $z\ge0$ the latter is
a graph $z=u(y)$ with $u\ge0$ and $Du=0$ at contact. On the approximating
true-boundary sheet the difference $z-u_j(y)$ is nonpositive at the edge,
positive a fixed small distance inward and has strictly positive inward
derivative nearby. Its zero would be a transverse intersection of the
approximants. A sheet tangent to the wall is consequently a smooth
interior minimal sheet in a local extension of the metric.

\smallskip\noindent\emph{Regularity at the exceptional point.}
Suppose the exceptional point $p$ lies in the support. The upper mass
ratio bound excludes an atom there, so the punctured support accumulates
at $p$. In some punctured ball about $p$ the unweighted support is
stable for the full normal index form, with the free boundary term on
its true edge. Indeed, a compactly supported negative normal section
on one component lifts to all converging sheets by graphical projection.
Its quadratic form tends to the form on the component times its positive
sheet number. This works for normal bundles without choosing a global
unit normal. At a false contact the approximants have no true edge on a
smaller chart, since their tangent planes at an edge contain the wall
normal. At a true edge the free boundary index forms converge, including
the wall second fundamental form. Properness of the approximants makes
these variations admissible. Negative tests in arbitrarily small
punctured balls would give two with disjoint supports and hence two
negative variations of the same $S_j$.

Choose a small outer sphere transverse to the punctured support and its
true edge. If $p$ is interior, or no true edge accumulates at $p$, apply
\cite[Theorem~28]{ACS18} in the smooth local extension. Its finite-area
and first-eigenvalue hypotheses hold by the preceding paragraph, also
when $n=2$ (see also Sharp~\cite[Theorem~2.1 and Remark~2.2]{Sharp17}).

If true edges accumulate at $p\in\partial M$, use collar
coordinates $z\ge0$. Let $F$ be the relative closure in the wall of
these edges, together with $p$, on the working chart. Off $p$ an interior
contact is disjoint from $F$ by local embeddedness. Enlarge the chart
across the wall to $z\ge-b(y)$, with $b\ge0$ smooth, positive on the
complement of $F$ and flat on $F$. Such a function is a sum of bumps
supported in the complement with coefficients chosen for convergence in
every $C^k$. The punctured support is now proper relative to this wall.
The tangent space and second fundamental form of the wall are unchanged
along the true edge, so orthogonality and the index form are preserved.
Take a smaller transverse outer cut in the new half-chart. The finite
area bound, stability and accumulation of the true edge give the
hypotheses of \cite[Theorem~27]{ACS18}. It extends the support smoothly
across $p$, meeting the original wall orthogonally there. Both local
removal theorems concern the unweighted embedded hypersurface.
The punctured disk or half-disk is connected for $n\ge2$, so the
positive integer graphical multiplicity extends across $p$ as well.

For each relatively compact open $D\subset M$, lower semicontinuity
gives $\|V\|(D)\le\liminf_j\mu_j(D)\le H$. Exhaustion gives
$\|V\|(M)\le H$. The component through $x$ has area at most this mass.
It is closed in $M$ as a component of a closed support. An intrinsic
Cauchy sequence converges in the ambient complete metric to a point of
the component, and a smooth embedded disk or half-disk there gives
convergence in the induced length metric.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose compact domains exhausting $M$, cut out by successively larger values of a proper smooth exhaustion regular on $M$ and on $\partial M$. Take two copies of each domain and glue along the artificial level face only. A collar of this face generated by a transverse field tangent to $\partial M$ gives smooth charts for the double, including at its edge: doubling the collar parameter leaves a half-space chart with the physical boundary as its face. Make the metric a product in a smaller outer collar and reflect it across the seam. Taking the component containing $U$ yields smooth compact manifolds with boundary $(X_j,h_j)$ containing progressively larger relatively open regions of $(M,g)$ isometrically, with their physical boundary; for connected $M$ the components containing $U$ exhaust $M$. The collar and the gluing are outside these isometric regions. Discard initial terms so a fixed compact neighborhood of $\overline U$ is in every such region.

By Lemma~\ref{lem:relative-local}, $W_\partial(U;h_j)=W_\partial(U;g)$ and $\Per_{h_j}(U)=\Per_g(U)$, so $U$ is good in every $(X_j,h_j)$. By \eqref{eq:direct-good-upper} the good widths $\omega_j=W_{\mathrm{good}}(U;h_j)$ have the common upper bound $H=W_\partial(U;g)+\Per_g(U)$. Choose $0\leq\psi_j\leq1$ equal to one on $\overline U$ with compact support in $N_{1/j}(U)$, using the original metric on the fixed neighborhood. Choose $a_j\in(0,\min\{1/4,1/j\})$ so small that the factors $(1+s\psi_j)^{2/n}$ for $0\leq s\leq a_j$ approach one in $C^\infty$ on each compact set (for instance control the first $j$ derivatives by $1/j$). With $\varepsilon_j$ from Proposition~\ref{prop:non-escape} on $X_j$, choose $\eta_j<\min(1/j,a_j\varepsilon_j/4)$. No uniform lower bound for $\varepsilon_j$ is required.

Proposition~\ref{prop:compact-detection} now supplies metrics $\widetilde h_j$ and connected properly embedded free boundary minimal hypersurfaces $\Sigma_j$ in $(X_j,\widetilde h_j)$ such that
\[
\begin{gathered}
 \widetilde h_j\longrightarrow g\quad\text{smoothly on compact subsets of }M,\qquad
 \mathcal H^n_{\widetilde h_j}(\Sigma_j)\leq H+o(1),\\
 \operatorname{index}(\Sigma_j)\leq1,\qquad \Sigma_j\cap\operatorname{spt}\psi_j\ne\varnothing .
\end{gathered}
\]
Indeed the background perturbation $b$ in the proposition can be taken arbitrarily close to $h_j$ after all strict width gaps have been fixed. Choose $p_j$ in the displayed intersection. A subsequence converges to $p\in\overline U$.

Apply Lemma~\ref{lem:local-compactness} to the isometric cores with the restricted metrics $\widetilde h_j$ and the points $p_j\to p$. The component of the limiting support through $p$ is smooth, almost properly embedded and complete. It meets the physical boundary orthogonally along its own boundary and has area at most $H=W_\partial(U;g)+\Per_g(U)$. Since $p\in\overline U$, this proves all three assertions.
\end{proof}

\begin{corollary}\label{cor:sublinear-existence}
If $M$ is noncompact and has sublinear volume growth, it contains a complete, connected, smooth, finite-area, almost properly embedded free boundary minimal hypersurface. In particular this holds when $M$ has finite volume.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:main} to the good set supplied by Lemma~\ref{lem:good-set-existence}.
\end{proof}

\appendix
\section{Compact realization for prescribed endpoint fillings}\label{app:realization}

Throughout the appendix $X^{n+1}$ is a compact connected smooth manifold with nonempty smooth boundary, $2\le n\le6$. All relative cycles have coefficients in $\mathbb Z_2$. A path of fillings is strongly continuous when it satisfies~\ref{sw:continuity}. For an embedded free boundary minimal hypersurface the index is the number of negative directions of the second variation on sections of its normal line bundle, with the free boundary condition. The support index of a disjoint collection is the sum of the indices of its distinct components, each counted once.

\begin{theorem}\label{thm:prescribed-realization}
There is a residual set of smooth metrics on $X$ for which all compact embedded free boundary minimal hypersurfaces are proper and nondegenerate. Let $k$ belong to this set and let $\Pi$ be the class of a strongly continuous path with prescribed endpoint fillings $E_0,E_1$, as in~\eqref{eq:fixed-class-width}. If
\[
 \mathbf L(\Pi;k)>\max\{\Per_k(E_0),\Per_k(E_1)\},
\]
then there are pairwise disjoint compact, connected, smoothly and properly embedded free boundary minimal hypersurfaces $\Sigma_1,\ldots,\Sigma_\ell$ and integers $m_i\ge1$ such that
\[
 \mathbf L(\Pi;k)=\sum_{i=1}^{\ell} m_i\,\mathcal H^n_k(\Sigma_i),
 \qquad \sum_{i=1}^{\ell}\operatorname{index}_k(\Sigma_i)\le1.
\]
For every $H>0$, the set $S_H$ of all sums of this form at $k$ that are at most $H$, including the empty sum, is closed and countable.
\end{theorem}

\begin{proof}
\emph{Endpoint fillings.}
Fix the metric $k$. Write $P(E)=\Per_k(E)$, $|D|=\operatorname{Vol}_k(D)$,
and $q(E)=[\partial\llrr{E}]$ for a finite-perimeter filling $E$, taken
modulo volume zero. We use relative cycles with coefficients in $\mathbb Z_2$.
For such a cycle $T$, write $|T|$ for the varifold of the unique
representative with zero mass on $\partial X$. Thus $\mathbf M(q(E))=P(E)$.
The two descriptions of relative cycles, by integral representatives and
by rectifiable representatives, are isometric for the relative flat
distance $\mathcal F$ (decompositions in $X$, modulo wall chains) and the relative mass norm $\mathbf M$ by
Guang--Li--Wang--Zhou, \emph{Min-max theory for free boundary minimal
hypersurfaces II: general Morse index bounds and applications},
\cite[Proposition~3.2]{GLWZ20}. In particular the full
boundary $\partial\llrr E$ is an integral representative of $q(E)$ even
when its restriction to the interior has boundary of infinite mass.

The map $q$ is a two-sheeted covering of the flat component of zero when
fillings carry the $L^1$ topology. Indeed,
$\mathcal F(q(E)-q(F))\le |E\triangle F|$. A top-dimensional mod-two
integral chain in $X$ is a finite-perimeter set. If its boundary is
supported on $\partial X$, its indicator has distributional derivative zero in every interior chart by Proposition~\ref{prop:cacc-cycle}. The indicator is constant on the connected interior, so the chain is zero or $\llrr X$. Thus the two preimages of $q(E)$ are $E$ and
$X\setminus E$. By T.~Wang, \emph{Min-max theory for free boundary
$G$-invariant minimal hypersurfaces},
\cite[Lemma~3.9 and its proof]{WangEquiv},
there are $\epsilon_X,C_X>0$ such that two relative cycles $S,T$ with
$\mathcal F(S-T)<\epsilon_X$ have a top-dimensional filling $Q_{S,T}$
of their difference modulo $\partial X$, of mass at most
$C_X\mathcal F(S-T)$.

We explain the use of Wang's results when $X$ is nonorientable.
For orientable $X$ use the trivial action. Otherwise use the free deck
action on the connected orientation double
$\pi:\widehat X\to X$, as in \cite[\S2]{WangEquiv}.
Lifting in evenly covered charts identifies mod-two relative cycles
on $X$ with invariant ones upstairs, commutes with boundary and
restriction, and doubles mass. Lifting a relative flat decomposition
gives $\mathcal F(\widehat S-\widehat T)\le2\mathcal F(S-T)$.
Lemma~3.9 upstairs gives an invariant small filling; descending it
gives the asserted estimate on $X$. It also gives the reverse bound
$\mathcal F(S-T)\le (C_{\widehat X}/2)
\mathcal F(\widehat S-\widehat T)$ whenever the latter distance is
sufficiently small. Lifting varifolds is a weak homeomorphism onto
the invariant varifolds: tests upstairs are summed over the two lifts
of each plane, and the inverse is half the pushforward. On bounded mass
sets both directions are uniformly continuous for the varifold metrics.
Thus the convergence criteria below hold on $X$ as well.

Choose $2r<\epsilon_X$ and $4C_Xr<|X|$.
For $S,T$ in the flat $r$-ball about $T_0=q(E)$,
\[
 Q_{S,T_0}+Q_{T,T_0}=Q_{S,T}.
\]
The difference has relative boundary zero and mass less than $|X|$.
The local sections are therefore $E\triangle Q_{S,T_0}$ and its complement.
Each is $C_X$-Lipschitz into $L^1$, and the two lie in disjoint $L^1$
neighborhoods of $E$ and its complement. The image of $q$ is an open
subgroup of the cycle group and is closed since its other cosets are
open. It is path connected: choose increasing sublevels $D_s$ of one
$\partial$-transverse Morse function, reparametrized from empty to full.
Every $D_s$ has finite perimeter and every level has zero volume.
The path $s\mapsto E\cap D_s$ is $L^1$-continuous and has finite-perimeter
values by the perimeter inequality for intersections. Its projection
joins zero to $q(E)$. This proves the covering assertion.

In what follows, \emph{strong} convergence means $L^1$ convergence of
the fillings and varifold convergence of their relative boundaries.
Mass-continuous paths of cycles lift to strong paths of fillings:
the covering gives $L^1$ continuity, and convergence in relative mass
implies relative flat convergence and convergence of numerical masses.
These last two convergences imply convergence of the canonical
varifolds by \cite[Lemma~3.8]{WangEquiv}.

The width $L=\mathbf L(\Pi;k)$ in \eqref{eq:fixed-class-width} equals
the infimum of heights of strong paths with the exact ends $E_0,E_1$.
Indeed any such path $E(t)$ is flat homotopic to any other $F(t)$ with
these ends through the fillings
\[
       (E(t)\setminus D_s)\cup(F(t)\cap D_s).
\]
The lattice inequalities give finite perimeter, and the volume of the
symmetric difference at two parameters is bounded by the sum of the
three symmetric-difference volumes for $E$, $F$ and $D$. At $t=0,1$
the filling is independent of $s$. Conversely, append the connectors
of Lemma~\ref{lem:endpoint-connector} to each path in a sequence in
$\Pi$. At end $j=0,1$ their heights are at most $P(E_j)+o(1)$.
The limsup of the original heights is at least $\max_j P(E_j)$ by strong
endpoint convergence. Appending preserves this limsup. Put
$\gamma=L-\max_jP(E_j)>0$. For a minimizing sequence, the added pieces
have heights bounded away from $L$. Hence the limits of varifolds of
slices of mass tending to $L$ come from the original paths. We call the
set of these limits the \emph{critical set} of the sequence.

\smallskip\noindent\emph{Discretization with the two ends fixed.}
We first establish a local construction. Write $d_{\mathrm s}(E,F)$
for $|E\triangle F|+\mathbf F(|q(E)|,|q(F)|)$, using the varifold
distance on the compact Grassmann bundle of $X$. For every filling $E$
and $\eta>0$, two fillings sufficiently close to $E$ in $d_{\mathrm s}$
can be joined by a finite chain of relative cycles, starting and ending
at their projected cycles, of mass fineness less than $\eta$. The chain
has a mass-continuous interpolation whose lift joins the given fillings
and stays in the strong $\eta$-ball about $E$. Its height is at most
$P(E)+\eta$.

To prove this, suppose pairs $F_j,G_j\to E$ strongly violate the
assertion. Fix $\delta>0$ smaller than the interpolation threshold below.
The boundary measures of both samples converge weakly to
$\|q(E)\|$, which has no atoms since it is $n$-rectifiable and $n\ge2$.
For some $r_\delta>0$, all balls of radius $r_\delta$ have measure at
most $\delta/4$ for both samples, eventually. Otherwise shrinking balls
with convergent centers would give an atom of the limiting measure, by
the upper bound on closed sets. Put $T=q(E)$. After taking a subsequence,
the flat distances of both projected samples to $T$ are less than
$\epsilon_j<1/j$. Their masses are bounded by $2B$ with
$B>\mathbf M(T)$. Regard the pair as a map on the two vertices of
$\partial[0,1]$. Liokumovich--Marques--Neves, \emph{Weyl law for the
volume spectrum}, \cite[Appendix~A, Lemma~A.1]{LMN18}, applied with
parameter dimension $m=1$, gives on a subsequence a chain from each
vertex to $T$, entirely in its flat $\epsilon_j$-ball. Both chains
have mass fineness at most $\delta$, and all vertices have mass at most
\[
          \max\{P(F_j),P(G_j)\}+\frac{\delta}{n+1}.
\]
In cycle dimension $n$ the homological hypothesis of \cite[\S2.1]{LMN18} is $H_{n+1}(X,\partial X;\mathbb Z_2)=\mathbb Z_2$, which holds for a compact connected manifold by mod-two Poincar\'e--Lefschetz duality (Hatcher, \emph{Algebraic Topology}, \cite[Theorem~3.43]{Hatcher02}). Reverse the second chain
and concatenate. Apply \cite[Theorem~2.11]{LMN18} on each edge
separately, regarding its two vertices as the ends of a unit interval.
The resulting mass-continuous interpolations fix both vertices and
have mass diameter at most $C_0$ times their individual step size,
hence at most $C_0\delta$. Here $C_0\ge1$ and the positive interpolation
threshold depend only on $(X,k)$ for parameter dimension one.

Now take $\delta\downarrow0$, choosing on each resulting subsequence
an index $j$ larger than all previously chosen ones. For every choice
of points on the corresponding interpolated paths, their cycles $S_j$
satisfy $\mathcal F(S_j-T)\to0$ and
$\limsup\mathbf M(S_j)\le\mathbf M(T)$. Lower semicontinuity and
\cite[Lemmas~3.5 and~3.8]{WangEquiv} give
$\mathbf F(|S_j|,|T|)\to0$. The paths are eventually in one covering
ball about $T$ and the two samples lie on its section through $E$, by
$L^1$ convergence. The interpolations lift there, end at the specified
fillings and converge uniformly in $d_{\mathrm s}$ to $E$. Their heights
are at most $P(E)+o(1)$. This contradicts the choice of pairs and proves
the local construction.

For a fixed strong path cover its image by these input neighborhoods
centered at slices of the path. Their inverse images cover the interval.
A finite subdivision puts each subinterval in one of them. Join its
two endpoint samples by the construction at the corresponding slice.
The resulting chains and interpolations concatenate with exactly the
prescribed filling at each junction. Use a tolerance $\eta_i\downarrow0$
on path $i$, choosing its subdivision after fixing that path. This
gives a finite path of vertices with mass fineness $f_i\to0$.
Its height $H_i$ is at most the original height plus $\eta_i$, and each
vertex varifold is within $\eta_i$ of a slice varifold of that path.
The concatenation of the interpolated edges lifts to an exact-endpoint
competitor and on each edge has mass oscillation at most $C_0 f_i$ by
the separate edge interpolations above. A linear reparametrization on
each edge and repetitions of a vertex put the finite path on a triadic
interval if desired. Thus $L\le H_i+C_0f_i$.
For a minimizing sequence $H_i\to L$, and every mass-$L$ vertex limit
belongs to the critical set of that sequence.

\smallskip\noindent\emph{Almost minimization with prescribed ends.}
Start with \emph{any} minimizing sequence. Make its ends exact as above.
On the compact space of varifolds of mass at most $C>L$, apply the
flow constructed in the proof of Proposition~\ref{prop:pt-minimizing},
with the inactive set comprising the stationary varifolds and those
of mass at most $L-\gamma/2$. Discard finitely many paths to have
heights below $C$. The flow fixes both ends. Its mass loss is bounded
below away from the inactive set, and its diffeomorphisms tend to the
identity in $C^1$ as the inactive set is approached. Thus the new
mass-$L$ limits are stationary with free boundary and belong to the
initial critical set. Discretize these tightened paths as above. The
set $K$ of mass-$L$ vertex limits is nonempty and compact: it is the
intersection of the closed tail limit set of all vertex varifolds with
the mass-$L$ level, and $H_i\to L$. Each of its elements is stationary.

Suppose no $V\in K$ is $\mathbb Z_2$-almost minimizing in small annuli
with free boundary. Use extrinsic annuli about points of $X$ in a
fixed isometric embedding, intersected with $X$, as permitted by
\cite[Definition~4.17 and Remark~4.18]{WangEquiv}. For each $V$ there
is a center with arbitrarily small bad annuli. Choose there three pairs
$W_j\Subset O_j$, $1\le j\le3$, of concentric relative open annuli,
with $V$ failing almost minimization in $W_j$. Choose the pairs
successively smaller, leaving the inner radius of each $O_j$ greater
than four times the outer radius of $O_{j+1}$. The point orbits
downstairs and the two-point deck orbits upstairs are nonisolated on
both positive-dimensional strata. On the double, apply Wang's
implication to $\pi^{-1}(W_j)\Subset\pi^{-1}(O_j)$. Deformation chains
upstairs and downstairs correspond, with supports related by inverse
image, masses and mass steps doubled, and arbitrarily small flat steps
in either direction by the preceding flat estimates. More explicitly, given the upstairs tolerance $\epsilon$, use in (c) a base tolerance at most $\epsilon/2$, small enough that the lifted varifold is within $\epsilon$ of the lifted target. A base mass-step tolerance $\delta$ then gives an upstairs mass-step tolerance $2\delta$, since an invariant lowering would descend with half its drop and half its overshoot. For witnesses $(\epsilon_i,\delta_i,\widehat T_i)$ to (d) upstairs, write $T_i$ for the descended cycles. Use base drop tolerances
\[
 \max\{\epsilon_i/2,\,\mathbf F(|T_i|,V)\}+1/i
\]
and flat-step tolerances $\delta_i/2$. A lowering on the base would lift to a forbidden lowering upstairs, and these two tolerances tend to zero. This proves (c)$\Rightarrow$(d) on the base. The
contrapositive of \cite[Theorem~3.14(c)$\Rightarrow$(d)]{WangEquiv},
with \cite[Definitions~3.11--3.12]{WangEquiv}, gives $e_j>0$ such
that for \emph{every} $T$ with $\mathbf F(|T|,V)<e_j$ and \emph{every}
$\delta>0$ there is a finite chain $T+A_\ell$ with
\[
\begin{gathered}
 A_0=0,\qquad \spt A_\ell\subset O_j,\qquad
 \mathbf M(A_\ell-A_{\ell-1})\le\delta,\qquad
 \mathbf M(T+A_\ell)\le\mathbf M(T)+\delta,\\
 \mathbf M(T+A_{\rm last})<\mathbf M(T)-e_j .
\end{gathered}
\]
Here the support is that of a relative cycle, hence that of its
canonical representative \cite[Lemma~3.3]{WangEquiv}. Taking a finite
cover of $K$ by the varifold balls with radii $\min_j e_j$ gives a common
positive lower bound $e$ on all drops. For some
$0<\tau<\min(e,\gamma)/4$, all vertices of mass at least $L-\tau$ are
in the cover for all large $i$. Otherwise a subsequence of uncovered
vertices of mass tending to $L$ would have a limit in $K$ outside the
cover. Call the covered vertices of mass at least $L-\tau$ high; the
two endpoints are low.

At each high vertex choose a covering ball containing its varifold and
use its three candidate annuli. We can assign an annulus to each high
vertex so that adjacent assignments have disjoint closures. Among all
available choices at unassigned vertices take one of smallest outer
radius $R$, assign it, and delete choices whose closures meet it at
each unassigned neighbor. Every remaining candidate has outer radius
at least $R$. Two candidates at one neighbor have radial gap greater
than $3R$, while the assigned annulus has diameter at most $2R$.
Hence at most one choice is lost per neighbor, and every vertex has
at most two neighbors. This proves the assignment.

Take $\delta_i\downarrow0$ below the interpolation threshold. At each
high vertex choose a chain in its assigned annulus with step bound
$\delta_i$; a low vertex uses the zero chain of differences. Interpolate
the differences in mass by \cite[Theorem~2.11]{LMN18}. At a pair of
neighbors $T,U$ denote these paths of differences by $a(t),b(t)$,
with terminal values $A,B$. Let $p(t)$ be the old interpolated edge
from $T$ to $U$. Replace it by the concatenation
\[
        p(t)+A,\qquad U+A+b(t),\qquad U+a(1-t)+B,
        \qquad 0\le t\le1.
\]
For any difference $D$ put
$\Delta_U(D)=\mathbf M(U+D)-\mathbf M(U)$. The triangle inequality
gives $|\Delta_U(D)-\Delta_T(D)|\le2\mathbf M(T-U)$. For differences
$D,D'$ with disjoint supports,
$\Delta_U(D+D')=\Delta_U(D)+\Delta_U(D')$, by splitting the canonical
representatives over the two supports and their complement.
Apply additivity only at discrete chain values. Every intervening
interpolated value is within $C_0\delta_i$ in mass of a chain value.

On a high--high edge the first piece has mass at most
$H_i-e+C_0f_i$. On the second piece use
$\Delta_U(A)\le-e+2f_i$ and $\Delta_U(b_\ell)\le\delta_i$.
On the third use $\Delta_U(B)\le-e$ and
$\Delta_U(a_\ell)\le\delta_i+2f_i$. Both pieces thus have mass at most
$H_i-e+2f_i+(1+C_0)\delta_i$. If either end is low, both old masses
are at most $L-\tau+f_i$, and at most one difference chain is nonzero.
Its discrete mass increment, measured at either old end, is at most
$\delta_i+2f_i$. The three pieces are bounded by
$L-\tau+(3+C_0)f_i+(1+C_0)\delta_i$. These bounds give a new path of
height less than $L-\min(e,\tau)/2$ for large $i$.

At progress $s$ the concatenation
\[
   p(t)+a(s),\qquad U+a(s)+b(st),\qquad U+a(s(1-t))+b(s)
\]
is a mass-continuous homotopy from the old edge with pauses to its
replacement. Its two vertex tracks are $T+a(s)$ and $U+b(s)$, so
the homotopies agree at shared vertices. Both endpoint tracks of the
whole interval are constant. Lift this rectangle through $q$, starting
with the lift of the old path. The last path lifts to a strong path
with the prescribed fillings $E_0,E_1$, contradicting the definition of $L$.
Thus the critical set of \emph{each} initial minimizing sequence
contains a mass-$L$ varifold stationary with free boundary and
$\mathbb Z_2$-almost minimizing in small annuli. In $2\le n\le6$,
the regularity theorem \cite[Theorem~4.6]{GLWZ20} gives a finite sum
of smooth compact connected almost properly embedded free boundary
minimal components with positive integer multiplicities. These are components of a single locally embedded support: the interior and boundary regularity in the proof of that theorem gives one embedded germ at each support point, including the wall (Li--Zhou~\cite[Theorem~5.2, Step~4]{LZ17}). Distinct components are consequently disjoint.

\medskip
\noindent\emph{Generic metrics and the index bound.}
Write \(N=\partial X\) and let \(Y\) be the smooth closed double of \(X\).
Use arbitrary smooth metrics on \(Y\). Consider compact connected minimal
embeddings in \(Y\) whose source boundary lies on \(N\) and meets \(N\)
orthogonally. Their interiors may cross \(N\). For a residual set of
metrics on \(Y\) every such embedding with nonempty boundary has trivial
Jacobi kernel, by Guang--Wang--Zhou, \emph{Compactness and generic finiteness for free boundary minimal hypersurfaces, I},
\cite[Theorem~2.8 and Remark~2.9]{GWZ21}. For closed embeddings use
White, \emph{On the bumpy metrics theorem for minimal submanifolds}, \cite[Theorem~2.1]{White17}, with the trivial group. The Jacobi equation
is on sections of the normal line bundle, with the free boundary Robin
condition when the source has boundary.

We also require that any such embedding contained in \(X\) meet \(N\)
only along its source boundary. At a nondegenerate embedding the structure
theorem gives a unique local branch over an open metric neighborhood.
Indeed the metric projection is Fredholm of index zero with kernel the
Jacobi fields, by the structure theorem of Ambrozio--Carlotto--Sharp~\cite[Theorem~35]{ACS18} for proper embeddings. Its normal-graph charts at the true edge and the Robin linearization also apply when the interior crosses the constraint, as explained in \cite[Remark~2.9]{GWZ21}. For closed embeddings use
\cite[Theorem~2.3]{White17}. The branch condition that the image either
has a point outside \(X\) or is properly embedded in \(X\) is open.
For the latter assertion, orthogonality gives uniform transversality on
a collar of the source boundary and the remaining compact part lies
in the interior of \(X\).

This open condition is dense on each smooth metric branch. If the
embedded image \(S\subset X\) has interior contacts with \(N\), their
set is compact and disjoint from \(\partial S\) by the collar just
described and embeddedness. In a signed collar coordinate increasing
outwards, flow in the outward coordinate direction with a nonnegative
cutoff equal to one near the contacts and zero near \(\partial S\).
For this flow \(F_t\), the pair \((F_t^*g,F_t^{-1}S)\) still satisfies the
constrained equations. Its true boundary is fixed, each old interior
contact moves inside \(X\), and the inward inverse flow takes interior
points to interior points. Thus for all small \(t>0\) it belongs to the
same local branch and satisfies the condition. This is the perturbation
of \cite[Proposition~7.7]{GLWZ20}; it applies also when \(\partial S\)
is empty. For each source type the regular moduli space is second
countable, and the compact source types are countable
\cite[Theorem~35 and Remark~36]{ACS18}.
One may take countably many inverse-function charts in finite regularity
and restrict their metric domains to smooth metrics. Elliptic regularity
makes each solution there smooth. In each domain the exceptional set is
relatively closed nowhere dense, hence nowhere dense in the full metric
space. Intersecting these requirements with the preceding nondegeneracy
conditions gives a residual set containing a dense \(G_\delta\)
\(\bigcap_j G_j\) in the smooth metrics on \(Y\), where each \(G_j\)
is open dense.

The conclusion holds on a residual set \(\mathcal R\) of smooth metrics
on \(X\) itself. Indeed, metric restriction \(r\) is an open
surjection. Restriction of smooth symmetric tensors is a continuous
linear surjection of Fr\'echet spaces by extension in collars and a
partition of unity. It is open by Rudin's open mapping theorem (\emph{Functional Analysis}, \cite[Corollary~2.12(a)]{Rudin91}). Positive metrics form open subsets,
and a positive extension near \(X\) can be joined to any positive metric
off \(X\). Each fiber of \(r\) is Baire, being open in a closed affine
Fr\'echet subspace. For each member \(O\) of a countable basis upstairs,
\(r(O\cap G_j)\) is open dense in \(r(O)\). Intersect over \(O,j\) the
open dense sets
\[
 \bigl(\operatorname{Met}(X)\setminus\overline{r(O)}\bigr)
       \ \cup\ r(O\cap G_j).
\]
For each metric in the resulting \(\mathcal R\), every \(G_j\) is dense
on its fiber, so there is an extension in \(\bigcap_jG_j\). Every
almost properly embedded free boundary minimal hypersurface in \(X\)
is a constrained solution for this extension. It is therefore proper and
has trivial Jacobi kernel on its own normal bundle.

Now take the previously fixed metric \(k\) in \(\mathcal R\). There are at most
countably many connected embedded solutions for \(k\): each is isolated
modulo reparametrization in the fixed-metric fiber of the preceding
second-countable charts. Thus there are countably many finite
positive-integer weighted unions of them of mass \(L\), with no bound on
index needed for this count. This supplies directly the countability
used in \cite[Proposition~5.3]{GLWZ20}, which is stated for bumpy metrics.
For a disjoint union \(V=\sum_\alpha m_\alpha|S_\alpha|\), its support
index is \(\sum_\alpha\operatorname{index}(S_\alpha)\). If this exceeds
one, take two negative directions from the component negative
eigenspaces, choosing a negative definite two-dimensional subspace.
They extend to ambient vector fields tangent to \(N\): along a true
edge the normal line of \(S_\alpha\) is tangent to \(N\), and extension
can be made in boundary charts. Distinct components have disjoint
tubular neighborhoods. The Hessian of the mass of \(V\) on this
subspace is the direct sum of the component forms multiplied by their
positive weights and remains negative definite. Their flows give
two-instability in the sense of \cite[Definition~5.5 and Remark~5.6]{GLWZ20}.

Enumerate the weighted mass-\(L\) candidates of support index at least
two. Starting from a minimizing sequence apply
\cite[Theorem~5.8]{GLWZ20} successively with one interval parameter.
This theorem deforms a sequence away from a fixed ball about a
stationary two-unstable varifold of its limiting height, without
increasing that height, and retains avoidance of a previous closed set
at positive distance from the candidate and from each sufficiently late
path. Its proof uses maps \((F_{D_i(t)})_\#\) supported in an arbitrarily
small varifold neighborhood of the candidate, with homotopy given by
scaling the parameter \(D_i(t)\) to zero. Choose this neighborhood
disjoint from the late endpoints by the strict mass gap. The same
diffeomorphisms act on the fillings and their homotopy fixes both
individual endpoint fillings at every stage. The paths still belong
to the given class, so their limiting height remains \(L\).

After each deformation keep a smaller closed excluded ball whose
boundary contains no enumerated candidate. Skip centers already covered.
The finite union of earlier balls is closed and has positive distance
from the next center. The preceding deformation leaves every sufficiently
late path at positive distance from this union, as required for the
next application. Choose a diagonal sequence with heights \(\le L+1/j\)
and with its \(j\)-th path avoiding the balls covering the first \(j\)
centers, retaining the original endpoint convergence. Every center lies
in the interior of one retained ball and is therefore absent from the
diagonal critical set. The preceding annular argument applies to this
minimizing sequence and supplies a regular integral varifold in that
critical set. All its sheets are proper and its total support index is
at most one.

\medskip
\noindent\emph{The bounded area spectrum.}
For \(H>0\) let \(S_H\) consist of zero (the empty sum) and all numbers
\[
  \sum_{\alpha=1}^q m_\alpha\mathcal H^n_k(S_\alpha)\le H,\qquad
  m_\alpha\in\mathbb N,\qquad
  \sum_{\alpha=1}^q\operatorname{index}_k(S_\alpha)\le1,
\]
where \(S_\alpha\) are pairwise disjoint connected compact properly
embedded free boundary minimal hypersurfaces. Countability follows from
the fixed-metric count above. There is a common lower area bound
\(c_k>0\) for each nonempty sheet. If it has true boundary, use free
boundary monotonicity \cite[Theorem~2.3]{LZ17} at a boundary point at
a fixed small radius and the density \(1/2\) there. A closed sheet is stationary in the fixed
smooth extension, so ordinary interior monotonicity at fixed radius
applies there. These are the lower bounds used in
\cite[proof of Proposition~7.3]{GLWZ20}.

Consider a convergent sequence of nonzero sums, written as the masses
of \(V_j=\sum_\alpha m_{j,\alpha}|S_{j,\alpha}|\), and let \(T_j\) be
the same unions with every weight equal to one. The number of sheets
and all weights are bounded by \(H/c_k\). Each unweighted union is an
embedded free boundary minimal hypersurface of area \(\le H\) and index
\(\le1\), its index form being the direct sum over its components.
By \cite[Theorems~1.1 and 4.1]{GWZ21}, a subsequence converges smoothly
and graphically with finite multiplicity off at most one point to an
almost properly embedded support \(S\) of index at most one on its
proper subset. Each component of \(S\) is proper by the choice of \(k\),
so the bound is for the full support index. In particular distinct
components of this single limiting embedded support are disjoint.

For clarity, any varifold limit \(T\) of \(T_j\) has no additional mass
at an exceptional point \(p\). In a chart centered at \(p\), straightening
the wall when \(p\in N\), test stationarity with
\(Y_r(z)=\chi(|z|/r)z\), with \(\chi=1\) near zero and compactly
supported. This field is tangent to the straightened wall, its derivative
at zero is the identity, and its covariant derivatives are uniformly
bounded. The mass of the shrinking punctured balls tends to zero, giving
\(n\|T\|(\{p\})=0\). After further extraction \(V_j\to V\), with
\(T\le V\le (H/c_k)T\) as varifold measures. On every small connected
graphical patch in \(S^\circ\) off the exceptional point the limiting
weight of \(V\) is a positive integer: each approximating graph carries
a constant integer weight and their sums take only finitely many values.
On a connected component these local weights agree, since removal of
finitely many points from its interior leaves it connected for
\(n\ge2\). The true edge and the exceptional point have zero \(T\)-mass.
Thus \(V\) is a positive-integer weighted union of the components of
\(S\), including the sum of the weights of any coincident limiting
sheets. Testing against \(1\) on the compact Grassmann bundle gives
\(\|V\|(X)=\lim_j\|V_j\|(X)\le H\). This limit belongs to \(S_H\),
which proves closedness.

\end{proof}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{GLWZ21}

\bibitem[ACS18]{ACS18}
Lucas Ambrozio, Alessandro Carlotto, and Ben Sharp, \emph{Compactness analysis
  for free boundary minimal hypersurfaces}, Calc. Var. Partial Differential
  Equations \textbf{57} (2018), no.~1, 22.

\bibitem[Alm65]{Alm65}
Frederick~J. Almgren, \emph{The theory of varifolds: A variational calculus in
  the large}, Mimeographed notes, Princeton University, 1965.

\bibitem[CDL03]{CL03}
Tobias~H. Colding and Camillo De~Lellis, \emph{The min--max construction of
  minimal surfaces}, Surveys in Differential Geometry \textbf{8} (2003),
  75--107.

\bibitem[CL20]{CL20}
Gregory~R. Chambers and Yevgeny Liokumovich, \emph{Existence of minimal
  hypersurfaces in complete manifolds of finite volume}, Inventiones
  mathematicae \textbf{219} (2020), no.~1, 179--217.

\bibitem[DLT13]{DLT13}
Camillo De~Lellis and Dominik Tasnady, \emph{{The existence of embedded minimal
  hypersurfaces}}, Journal of Differential Geometry \textbf{95} (2013), no.~3,
  355 -- 388.

\bibitem[Fal80]{Fal80}
K.~J. Falconer, \emph{Continuity properties of k-plane integrals and
  besicovitch sets}, Mathematical Proceedings of the Cambridge Philosophical
  Society \textbf{87} (1980), no.~2, 221–226.

\bibitem[GLWZ21]{GLWZ20}
Qiang Guang, Martin Man-chun Li, Zhichao Wang, and Xin Zhou, \emph{Min-max
  theory for free boundary minimal hypersurfaces {II}: general {Morse} index
  bounds and applications}, Math. Ann. \textbf{379} (2021), 1395--1424.

\bibitem[GWZ21]{GWZ21}
Qiang Guang, Zhichao Wang, and Xin Zhou, \emph{Compactness and generic
  finiteness for free boundary minimal hypersurfaces ({I})}, Pacific J. Math.
  \textbf{310} (2021), no.~1, 85--114.

\bibitem[Hat02]{Hatcher02}
Allen Hatcher, \emph{Algebraic topology}, Cambridge University Press, 2002.

\bibitem[Hir76]{Hir76}
Morris~W. Hirsch, \emph{Differential topology}, Graduate Texts in Mathematics,
  vol.~33, Springer-Verlag, New York, 1976.

\bibitem[LMN18]{LMN18}
Yevgeny Liokumovich, Fernando~C. Marques, and André Neves, \emph{Weyl law for
  the volume spectrum}, Annals of Mathematics \textbf{187} (2018), no.~3,
  933--961.

\bibitem[LZ21]{LZ17}
Martin Man-chun Li and Xin Zhou, \emph{Min-max theory for free boundary minimal
  hypersurfaces {I}: {R}egularity theory}, J. Differential Geom. \textbf{118}
  (2021), no.~3, 487--553.

\bibitem[Mag12]{Mag12}
F.~Maggi, \emph{Sets of finite perimeter and geometric variational problems: An
  introduction to geometric measure theory}, Cambridge Studies in Advanced
  Mathematics, Cambridge University Press, 2012.

\bibitem[MN14]{MN14}
Fernando~C. Marques and André Neves, \emph{Min-max theory and the willmore
  conjecture}, Annals of Mathematics \textbf{179} (2014), no.~2, 683--782.

\bibitem[MN17]{MN17}
\bysame, \emph{Existence of infinitely many minimal hypersurfaces in positive
  ricci curvature}, Inventiones mathematicae \textbf{209} (2017), no.~2,
  577--616.

\bibitem[Nas56]{Nash56}
John Nash, \emph{The imbedding problem for riemannian manifolds}, Ann. of Math.
  (2) \textbf{63} (1956), 20--63.

\bibitem[Pit81]{Pit81}
Jon~T. Pitts, \emph{Existence and regularity of minimal surfaces on riemannian
  manifolds. (mn-27):}, Princeton University Press, 1981.

\bibitem[Rud91]{Rudin91}
Walter Rudin, \emph{Functional analysis}, second ed., McGraw-Hill, 1991.

\bibitem[Sha17]{Sharp17}
Ben Sharp, \emph{Compactness of minimal hypersurfaces with bounded index}, J.
  Differential Geom. \textbf{106} (2017), no.~2, 317--339.

\bibitem[Sim84]{Sim84}
L~Simon, \emph{Lectures on geometric measure theory}, Proceedings of the Centre
  for Mathematical Analysis, Centre for Mathematical Analysis, Australian
  National University, 1984.

\bibitem[Son23]{Song18}
Antoine Song, \emph{Existence of infinitely many minimal hypersurfaces in
  closed manifolds}, Annals of Mathematics \textbf{197} (2023), no.~3,
  859--895, arXiv:1806.08816.

\bibitem[SS81]{SS81}
Richard Schoen and Leon Simon, \emph{Regularity of stable minimal
  hypersurfaces}, Communications on Pure and Applied Mathematics \textbf{34}
  (1981), no.~6, 741--797.

\bibitem[Str23]{Stryker23}
Douglas Stryker, \emph{Localization of min-max minimal hypersurfaces},
  arXiv:2310.08363, 2023.

\bibitem[Wan22]{WangFB22}
Zhichao Wang, \emph{Existence of minimal hypersurfaces with non-empty free
  boundary for generic metrics}, Amer. J. Math. \textbf{144} (2022), no.~2,
  599--606.

\bibitem[Wan23]{WangEquiv}
Tongrui Wang, \emph{Min-max theory for free boundary {$G$}-invariant minimal
  hypersurfaces}, Adv. Math. \textbf{425} (2023), 109087, arXiv:2208.07187v2.

\bibitem[Whi17]{White17}
Brian White, \emph{On the bumpy metrics theorem for minimal submanifolds},
  Amer. J. Math. \textbf{139} (2017), no.~4, 1149--1155.

\end{thebibliography}
\end{document}